\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{bm}
\usepackage{microtype,enumitem,hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{placeins}
\usepackage{aliascnt}
\usepackage{titlesec}
\usepackage{etoolbox}
\usepackage[capitalise,nameinlink]{cleveref}
\makeatletter
\patchcmd{\l@section}{1.0em}{9.5pt}{}{\PackageError{paper}{Cannot set contents section spacing}{Check the article class contents definitions.}}
\patchcmd{\l@part}{2.25em}{18pt}{}{\PackageError{paper}{Cannot set contents part spacing}{Check the article class contents definitions.}}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{\phantomsection\refname}\addcontentsline{toc}{section}{\refname}}{}{\PackageError{paper}{Cannot add References to the contents}{Check the bibliography heading definition.}}
\makeatother

\titlespacing*{\section}{0pt}{2.5ex plus .8ex minus .2ex}{1.3ex plus .2ex}
\titlespacing*{\subsection}{0pt}{2ex plus .6ex minus .2ex}{1ex plus .2ex}
\titlespacing*{\subsubsection}{0pt}{1.8ex plus .5ex minus .2ex}{.8ex plus .2ex}
\titlespacing*{\paragraph}{0pt}{2ex plus .5ex minus .2ex}{1em}
\setlist[enumerate]{topsep=5pt,itemsep=3pt,parsep=0pt,partopsep=0pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{9pt plus 2pt minus 1pt}%
  \setlength{\belowdisplayskip}{9pt plus 2pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{0pt plus 3pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 2pt minus 1pt}%
  \setlength{\textfloatsep}{12pt plus 3pt minus 2pt}%
  \setlength{\intextsep}{10pt plus 2pt minus 1pt}%
}
\newtheoremstyle{paperplain}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{paperplain}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined{/Trapped null}\fi
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
  pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},
  pdfcreator={},pdfproducer={},pdfcreationdate={},pdfmoddate={},
  pdftrapped={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{parttheorem}{Theorem}[part]

\crefname{parttheorem}{Theorem}{Theorems}
\Crefname{parttheorem}{Theorem}{Theorems}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\newaliascnt{construction}{theorem}
\newtheorem{construction}[construction]{Construction}
\aliascntresetthe{construction}
\crefname{construction}{Construction}{Constructions}
\Crefname{construction}{Construction}{Constructions}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Pp}{\Pr}
\newcommand{\1}{\mathbf 1}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\eps}{\varepsilon}
\newcommand{\cps}{C_{\mathrm{PS}}}

\title{Sharp Sample Complexity and Polynomial-Time\\
Learning for Prophet Secretary}
\author{Andr\'es Cristi\thanks{EPFL, Switzerland,
  \textsf{\textnormal{\{}andres.cristi,jiechen.zhang\textnormal{\}}@epfl.ch}.}%
  \and
  Jiechen Zhang\footnotemark[1]%
}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In the prophet-secretary problem, $n$ independent nonnegative random variables arrive in uniformly random order. An online decision maker observes each variable's identity and value on arrival and must immediately accept or reject it. The goal is to maximize the expected value of a single selection, with reward zero if nothing is selected. Let $\cps$ be the optimal competitive ratio against the expected maximum when the distributions are known, uniformly over all $n$. Before the arrivals begin, the decision maker receives independent samples from each unknown distribution. We allow arbitrary distributions with positive, finite expected maximum. For $n\ge2$ and sufficiently small $\varepsilon>0$, the sharp sample complexity of achieving ratio $\cps-\varepsilon$ is $\Theta(\min\{n,1/\varepsilon\})$ per distribution. This improves the $O(\varepsilon^{-5})$ bound of Cristi and Ziliotto (STOC 2024). The learner runs in time polynomial in $n$ and its sample budget in the sampling and real-arithmetic model. The lower bound allows adaptive sampling. Even with zero error, the required budget is only $\Theta(n)$ per distribution. We also show that the optimal full-information ratio at horizon $n$ exceeds $\cps$ by $\Theta(1/n)$. The learner estimates continuation values by Monte Carlo and calibrates its expected stopping time on independent validation data. Random arrival times make the expected loss from threshold errors quadratic. At a fixed horizon, the number of variables still unseen early in the process tells the learner when to raise its thresholds. This adjustment helps it reach rare, large values that the samples may miss. For the lower bound, we construct two distributions that are hard to distinguish from samples and bound how much the learner can gain by reacting to the arrival times of additional rare values.
\end{abstract}

\clearpage
\tableofcontents
\clearpage
\section{Introduction}
\label{sec:introduction}
In the prophet-secretary problem, $n$ independent nonnegative random variables arrive in uniformly random order. An online decision maker observes each variable's identity and value and must accept or reject it immediately, selecting at most one value. The reward is the selected value, or zero if nothing is selected. A competitive ratio is a factor of the expected maximum that a stopping policy guarantees in expected reward on every instance. Let $\cps$ denote the optimal competitive ratio when the distributions are known, uniformly over every finite $n$ and every choice of distributions. Here the distributions are unknown; before the online arrivals begin, the decision maker receives samples from each distribution, independent of one another and of the online values.

The sample complexity depends on the horizon. A budget proportional to $1/\varepsilon$ per distribution suffices to approach $\cps$ within $\varepsilon$ for every $n$. At a fixed horizon, this growth stops at order $n$. With a linear budget the learner can already guarantee $\cps$ itself.\footnote{We used AI tools in developing the analysis and algorithm. The \hyperref[sec:ai-use]{Declaration of AI use} gives details.}

The samples may miss precisely the values that matter most. For $0<p<1$, a variable equal to $1/p$ with probability $p$ and zero otherwise has mean one, yet $k$ samples are likely to be all zero when $kp\ll1$. Such unseen values can make a substantial contribution to the expected maximum. Cristi and Ziliotto~\cite{CZ2024} show that $O(\varepsilon^{-5})$ samples per distribution suffice for a $(\cps-\varepsilon)$ guarantee, independently of the number of variables. We improve this bound to $O(1/\varepsilon)$ and prove a matching lower bound, even for adaptive~sample~requests.

A hard sample budget bounds the samples requested from each distribution on every training outcome, including when requests depend on earlier observations. The reward guarantee averages over training samples, online values, arrival order and internal randomness.

\begin{samepage}
\begin{theorem}[Sharp sample complexity]\label{thm:theta-main}
There are universal constants $0<a\le A<\infty$, $d<\infty$ and $\varepsilon_0>0$ such that, for every accuracy $0<\varepsilon<\varepsilon_0$, a single randomized learner achieves competitive ratio $\cps-\varepsilon$ on every finite number $n$ of independent nonnegative variables with positive, finite expected maximum, with a hard budget of at most $A/\varepsilon$ training samples per distribution. Its number of arithmetic operations, comparisons and internal random draws is at most $A(n+1/\varepsilon)^d$ on every outcome. Every learner with this competitive guarantee requires a hard budget of at least $a/\varepsilon$ samples per distribution in the worst case, even with adaptive training requests.
\end{theorem}
\end{samepage}

\Cref{upouter:theorem,thm:main} give the two sample bounds. The proof at the end of \Cref{sec:lower-completion} combines them to give \Cref{thm:theta-main}. For rationally encoded observations and accuracy, \Cref{app:finite-bit} gives a bit-complexity bound polynomial in $n$, $1/\varepsilon$ and the total encoding length.

The uniform guarantee leaves open how difficult it is to learn at a given horizon. Write $C_{\mathrm{PS},n}$ for the optimal full-information ratio restricted to $n$ variables. Throughout, the target for the learner is the same constant $\cps$ minus the allowed loss. Let $k_n(\varepsilon)$ be the smallest hard sample budget per distribution that guarantees this target for every instance of length $n$ with positive, finite expected maximum.

\begin{theorem}[Dependence on the horizon]\label{thm:fixed}
There are universal constants $0<a\le A<\infty$ and $\varepsilon_0>0$ such that for $n\ge2$ and $0\le\varepsilon\le\varepsilon_0$,
\[
 a\min\{n,1/\varepsilon\}\le k_n(\varepsilon)\le A\min\{n,1/\varepsilon\},
 \qquad 1/0=\infty .
\]
The lower bound allows adaptive sampling. The upper bound is achieved in time polynomial in $n$ and the sample budget in the sampling and real-arithmetic model. Moreover,
\[
 a/n\le C_{\mathrm{PS},n}-\cps\le A/n .
\]
\end{theorem}

With one variable, accepting it always gives the maximum. For $n\ge2$, the margin above $\cps$ explains why a linear budget suffices. The learner preserves a positive fraction of this margin, and a matching lower bound shows that the dependence on $n$ cannot be improved even when the learner only aims for $\cps$. \Cref{sec:fixed-upper,sec:fixed-lower} prove \Cref{thm:fixed}.

\subsection{Technical highlights}
A policy can collect a rare large value only if it is still running when that variable arrives. The reduction of Cristi and Ziliotto~\cite{CZ2024} therefore asks the learner to guarantee both expected reward on a bounded instance and the probability of reaching each variable. Assign independent uniform arrival times in $[0,1]$ and take the stopping time to be $1$ if the policy selects nothing. The expected stopping time, which we call expected duration, is a lower bound on each reach probability for the optimal threshold policies used here. We obtain these policies by maximizing a weighted sum of reward and duration. Its benchmark assigns $\cps$ times the expected maximum to reward and $\cps$ to duration, with the same weights. We call the difference between the optimal value and this benchmark the \emph{gap}. The gap is nonnegative on bounded instances for all nonnegative weights.

To learn a threshold policy, we replace each distribution by the empirical distribution of its samples. An error in a threshold changes the decision only when the observed value lies between the true and estimated thresholds. In that case the advantage of the correct action is small. The true threshold falls with time, so an independent uniform arrival is also unlikely to land in the interval of disagreement. Multiplying the loss by the length of this interval gives a quadratic bound. The proof controls the loss from a candidate of value $x$ in proportion to $x$, so summing over candidates costs the sum of their means. When the gap is sufficiently small relative to the expected number of positive values, the sum of the means is bounded. Then $k$ samples per distribution give expected regret $O(1/k)$, uniformly over the choice of weight in a fixed interior interval.

Choosing the weight requires a separate argument. Increasing the coefficient on duration gives a family of policies that stop progressively later. We estimate a target duration from the same samples used to construct the policies, then compare the reported stopping times on a validation trajectory with an independent uniform time. The chance of waiting past that time equals the mean reported duration. An order statistic of the indices selects the grid policy. In the analysis, the rank gives an auxiliary duration estimate whose mean differs from the target by $O(1/k)$. Away from the endpoints, the estimate lies between the mean reported durations of adjacent policies, which differ by $O(1/k)$. The endpoints enter the reward and reach bounds separately. Longer expected duration helps reach, while duration above the target costs reward. The validation error is multiplied by a weight chosen on the same data, so its small mean alone does not control the product. A bound on the distance between weights with small gaps controls the covariance, and the gap absorbs the resulting error.

The algorithm needs continuation values only at the states it visits, but each such value depends on the set of unseen variables. Expanding the Bellman equation over all arrivals lets us reweight the recursion so that errors shrink by a fixed factor. A multilevel Monte Carlo estimator uses this contraction to approximate continuation values in time exponential in the sum of the empirical probabilities of positive values and polynomial in the other parameters. Discarding a small lower tail gives a logarithmic bound on the expected number of positive values with high probability. An empirical cutoff enforces a logarithmic bound on the planner input before every query.

For the lower bound, auxiliary variables convert a universal reward guarantee into one for a weighted sum of reward and duration. Starting from a nearly tight finite instance, we perturb its distribution by a small amount $t$ in either direction, changing the expected duration of the base optimal policy. We evaluate the two distributions at different duration coefficients. The same hidden sign controls both changes, so their product survives averaging and costs the base policy a term of order $t$. Scalar curvature bounds how much a nearly optimal policy can change its stopping time. Together with the information bound, this limits the expected gain from $k$ samples per distribution to $O(kt^2)$, up to a higher-order error. Taking $t$ of order $\varepsilon$ makes the loss exceed the improvement when $k$ is a sufficiently small multiple of $1/\varepsilon$.

At a fixed horizon, the number of arrivals carries useful information even when their values are zero. If many variables are still unseen at an early time, we are more likely to raise the subsequent thresholds. Each variable thus makes the policy a little more patient while that variable is still pending. Near a tight instance, a change of size $d$ in the duration coefficient gains order $d/\sqrt n$ in reach at a cost of order $d^2$ in weighted payoff. Choosing $d$ to be a small multiple of $1/\sqrt n$ leaves room to lower the target duration and improve reward. The lower bound must account for the same information. We show that a policy can exploit the clocks of the auxiliary variables only at a cost in weighted payoff, up to an error of order $1/n$.

\subsection{Proof overview}
\Cref{part:upper} opens with the sample upper bound. \Cref{upouter:section} reduces it to a bounded reward-and-reach guarantee, and \Cref{sec:upper-calibration} constructs the bounded learner. The empirical estimates in \Cref{upstat:section} and the gap estimates in \Cref{sec:small-gap-weights} supply the bounds that complete its proof in \Cref{sec:bounded-proof}. \Cref{sec:upper-planner} proves the continuation routine's accuracy and work bound, with the finite-bit implementation in \Cref{app:finite-bit}.

\Cref{part:lower} first proves the two-distribution comparison in \Cref{sec:lower-information}, then constructs finite instances that satisfy it in \Cref{sec:lower-experiments}. The construction and the upper bound on the distance between weights use the same perturbation lemma, \Cref{lem:nonzero}. It gives a duration response bounded away from zero along finite instances whose weighted benchmark becomes tight. For the fixed-horizon result, \Cref{sec:fixed-upper} modifies the calibrated learner, and \Cref{sec:fixed-lower} fits the experiment into $n$ variables by grouping small variables and controlling the effect of the added clocks.

\subsection{Related work}
\label{sec:related-work}
Esfandiari, Hajiaghayi, Liaghat and Monemizadeh~\cite{EHLM2017} introduced the prophet-secretary problem. Correa, Saona and Ziliotto~\cite{CSZ2021} develop blind strategies, which use thresholds determined by the distribution of the maximum. Chen, Huang, Li and Tang~\cite{CHLT2025} improve the competitive guarantee by also exploiting individual variables' identities, while Bubna and Chiplunkar~\cite{BC2023} give upper bounds even when the algorithm knows the arrival order in advance. The exact value of $\cps$ remains open. Our result determines the sample complexity of approaching this constant.

Azar, Kleinberg and Weinberg~\cite{AKW2014} initiated the study of prophet inequalities with sample access in place of known distributions. For prophet secretary, Correa, Cristi, Epstein and Soto~\cite{CCES2022} obtain a competitive ratio of $0.63518$ using one sample per distribution through their two-sided game of Googol. Cristi and Ziliotto~\cite{CZ2024} show that a number of samples independent of $n$ suffices to approach the optimal full-information ratio in the prophet-secretary, free-order and i.i.d. models. Their prophet-secretary bound is $O(\varepsilon^{-5})$ samples per distribution, with polynomial running time in $n$ for each fixed accuracy. We use their reward-and-reach reduction, replace the minimax policy selection by duration calibration, and achieve the sharp $\Theta(1/\varepsilon)$ sample bound with running time polynomial in both $n$ and $1/\varepsilon$. The matching lower bound applies to every learner approaching the optimal competitive ratio, including learners that request samples adaptively.

The arrival model and the relation between distributions affect this cost. In the fixed-order prophet inequality, Rubinstein, Wang and Weinberg~\cite{RWW2020} attain the optimal ratio $1/2$ with one sample per distribution. In the i.i.d. model, the optimal full-information competitive ratio is known~\cite{Kertz1986,CFHOV2021}. Correa, D\"utting, Fischer and Schewior~\cite{CDFS2019} study selection from an unknown common distribution and show that, for each fixed accuracy, $O(n^2)$ total samples suffice to approach this ratio. Rubinstein, Wang and Weinberg~\cite{RWW2020} reduce this dependence on $n$ to linear. Further work studies the guarantees achievable with a fixed linear sample budget~\cite{CDFSZ2021} and obtains an $O(n/\varepsilon)$ total-sample bound in the large-horizon i.i.d. setting~\cite{CCES2024}. These samples come from one common distribution. Here the distributions may all differ, and the sample bound holds uniformly over every finite number of variables.

Learning an instance-optimal policy gives a different statistical target. For independent values in $[0,1]$ arriving in a fixed order, Jin, Kesselheim, Ma and Singla~\cite{JKMS2024} study the sample complexity of learning optimal posted prices. At fixed confidence, their welfare guarantee requires $\Theta(\varepsilon^{-2})$ samples per distribution for additive $\varepsilon$ accuracy. Their benchmark is the optimal expected reward for the given instance. Our inverse-linear bound concerns approaching the optimal competitive ratio in random order.

Ezra~\cite{Ezra2026} studies a different sampling model: the samples are pooled, and the algorithm is not told which distribution produced each one. In that model, even many samples may fail to support the fixed-order $1/2$ guarantee. Feng, Jin, Wu and Xiang~\cite{FJWX2026} instead study policies given the exact expected maximum, without full distributional knowledge. Beyond single selection, Fu et al.~\cite{FLTWWZ2024} and Feldman, Svensson and Zenklusen~\cite{FSZ2026} study sample complexity for selecting a feasible set under matroid constraints.

\subsection{Organization}
\Cref{fig:reading-routes} gives the two routes from the shared model and structural results in \Cref{sec:preliminaries,sec:shared-structure}. For the uniform lower bound one can proceed directly from the shared setup to \Cref{sec:lower-start}. The fixed-horizon lower bound also uses the first-moment estimate in \Cref{upmom:theorem}. \Cref{app:structural-proofs} proves the shared results.

\begin{figure}[!htbp]
\centering
\begingroup
\definecolor{routeblue}{HTML}{315E76}
\definecolor{routeink}{HTML}{243443}
\hypersetup{linkcolor=routeblue}
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize,text=routeink,
  mechanism/.style={align=center,text width=7.0cm,inner sep=5pt,
    draw=routeblue!40,fill=routeblue!3,rounded corners=1mm,
    line width=.55pt},
  flow/.style={draw=routeblue!75,line width=.65pt,
    -{Stealth[length=3.4pt]}}]
  \node[mechanism,text width=14.9cm,minimum height=1.0cm] (shared) at (7.7,0)
    {\textbf{Reward and duration}};

  \node[mechanism,minimum height=1.5cm] (learn) at (3.7,-1.8)
    {\textbf{\Cref{part:upper}: reduce to bounded values}\\
     Reward and reach on bounded instances\\
     suffice for the original values.};
  \node[mechanism,minimum height=1.5cm] (cases) at (11.7,-1.8)
    {\textbf{\Cref{part:lower}: construct two hidden cases}\\
     Nearly tight instances with opposite tilts\\
     and hidden duration weights.};

  \node[mechanism,minimum height=1.3cm] (tails) at (3.7,-3.75)
    {\textbf{Learn and calibrate}\\
     Random arrival times give quadratic loss;\\
     scalar gaps control calibration.};
  \node[mechanism,minimum height=1.3cm] (compare) at (11.7,-3.75)
    {\textbf{Compare loss and statistical recovery}\\
     $\Omega(t)$ payoff loss versus $O(kt^2)$ recovery\\
     from $k$ samples per distribution.};

  \node[mechanism,minimum height=1.2cm] (upper) at (3.7,-5.55)
    {\textbf{Use the number still unseen}\\
     Gain order $1/n$ in reach.};
  \node[mechanism,minimum height=1.2cm] (lower) at (11.7,-5.55)
    {\textbf{Fit the experiment into $n$ variables}\\
     Group small variables and bound the gain\\
     from observing extra clocks.};

  \node[mechanism,text width=14.9cm,minimum height=1.0cm] (sharp) at (7.7,-7.15)
    {\textbf{Sharp sample complexity at horizon $n\ge2$: $\Theta(\min\{n,1/\eps\})$ per distribution}};

  \draw[flow] (shared.south) -- (7.7,-.75) -| (learn.north);
  \draw[flow] (7.7,-.75) -| (cases.north);
  \draw[flow] (learn.south) -- (tails.north);
  \draw[flow] (cases.south) -- (compare.north);
  \draw[flow] (tails.south) -- (upper.north);
  \draw[flow] (compare.south) -- (lower.north);
  \draw[routeblue!75,line width=.65pt] (upper.south) |- (7.7,-6.4);
  \draw[routeblue!75,line width=.65pt] (lower.south) |- (7.7,-6.4);
  \draw[flow] (7.7,-6.4) -- (sharp.north);
\end{tikzpicture}
\endgroup
\caption{Matching sample bounds.}
\label{fig:reading-routes}
\end{figure}
\FloatBarrier
\section{Preliminaries}
\label{sec:preliminaries}
We first specify the random variables, observations and sample budget. Weighted combinations of reward and stopping time connect the reward and reach guarantees in the upper bound and define the statistical experiment in the lower bound. The final subsection defines the distribution perturbations used by both arguments.

\subsection{Random variables, samples, and the competitive benchmark}

Write $[n]=\{1,\ldots,n\}$. An instance consists of independent nonnegative random variables $V_1,\ldots,V_n$, where $P_i$ is the distribution of $V_i$ and $P=\bigotimes_{i=1}^nP_i$ is their joint distribution. The arrival times $U_1,\ldots,U_n$ are independent uniforms on $[0,1]$, independent also of the values, training samples and policy randomness. Their order is a uniformly random permutation of $[n]$.

At each arrival, an online decision maker observes the variable's identity $i$, value $V_i$ and arrival time $U_i$. A stopping policy $\pi$ specifies the immediate accept or reject decision as a function of training information, revealed history and internal randomness. The history includes zero-valued arrivals. The decision maker may accept at most one value. Let $X_t$ be the value available at time $t$: at an arrival $t=U_i<1$, set $X_t=V_i$; at other times $t<1$, set $X_t=0$, and set $X_1=0$. The arrival times are distinct and lie in $(0,1)$ almost surely. The stopping time $\tau_\pi\in[0,1]$ under $\pi$ is the time of acceptance, or $1$ if no value is accepted. The selected value is $X_{\tau_\pi}$. We write $\tau$ when the policy is fixed.

A \emph{learner} uses independent samples from each distribution to choose a stopping policy before the online arrivals. The samples are independent of the online values and arrival times. A \emph{full training round} contains one fresh sample per distribution. A hard budget $k$ allows at most $k$ samples per distribution on every outcome, even with adaptive requests. Given $k\ge1$ samples per distribution, write $\widehat P_i$ for the empirical distribution assigning mass $1/k$ to each sample and $\widehat P=\bigotimes_i\widehat P_i$ for their product.

We write $\E_P$ and $\Pr_P$ for expectation and probability when the online values have distribution $P$, averaging also over training samples, arrival times and internal randomness unless these are explicitly held fixed. We omit the subscript when the underlying instance is clear. When $Q$ is an empirical distribution, $\E_Q$ and $\Pr_Q$ hold its training data fixed and use fresh online values drawn from $Q$; an outer expectation averages over those data. The notation $\E_{\mathrm{clocks}}$ averages only over arrival times. Write $X^*=\max_iV_i$. The competitive guarantee concerns $0<\E_P[X^*]<\infty$; bounded auxiliary instances may have $\E_P[X^*]=0$.

For a distribution $Q$ and an integrable function $f$, write $Qf=\int f\,dQ$. If $f$ is a fixed square-integrable function of a complete value vector, product empirical averaging satisfies
\begin{equation}\label{eq:product-empirical-variance}
 \E[\widehat P f]=Pf,\qquad
 \Var(\widehat P f)\le\Var_P(f)/k.
\end{equation}
Indeed, independently permute the $k$ samples of each variable and form $k$ profiles by matching positions. The profiles are independent with distribution $P$ conditional on the permutations. Each profile has distribution $\widehat P$ conditional on the training data. Thus $\widehat P f$ is the conditional mean of their sample average, and Jensen's inequality gives the variance bound. If some marginals are known, first integrate those coordinates of $f$ under their true distributions.

We measure running time in the sampling and real-arithmetic model, counting arithmetic operations, comparisons and internal random draws at unit cost. The latter include uniform draws on $[0,1]$ and sampling from explicitly known distributions with finite support. Requests to the unknown distributions are counted separately by the hard sample budget. For rationally encoded observations and accuracy parameter, \Cref{app:finite-bit} gives a bit-complexity bound polynomial in $n$, inverse accuracy and the total input encoding length. Both bounds hold for every realization of the training data, online values and internal randomness.

The optimal full-information competitive ratio is
\[
 \cps=\inf_{0<\E_P[X^*]<\infty}
       \frac{\sup_\pi\E_P[X_{\tau_\pi}]}{\E_P[X^*]},
\]
where the infimum ranges over every finite $n$ and all product distributions $P$ with $0<\E_P[X^*]<\infty$; the policy in the supremum may depend on $P$.

Restricting the infimum to instances of length $n$ gives $C_{\mathrm{PS},n}$. Thus $\cps=\inf_{n\ge1} C_{\mathrm{PS},n}$. In $k_n(\varepsilon)$, the learner knows $n$ and the target ratio is $\cps-\varepsilon$, including $\varepsilon=0$.

To implement a policy using these times in the random-order model, sort $n$ fresh uniform draws, independent of the values, training data, arrival permutation and original policy randomness, and assign them successively to arriving variables. The simulated policy receives only the times assigned to current and past variables. This reproduces the uniform-time model and preserves expected reward and every reach probability. Conversely, a policy observing arrival times can ignore their numerical values. All weighted objectives below use stopping time in this uniform-time representation.

The classical prophet inequality~\cite{SamuelCahn1984} gives $\cps\ge1/2$. The two-variable example in \eqref{eq:strict-competitive} gives $\cps<\sqrt3-1$, which suffices for our proofs. Bubna and Chiplunkar~\cite[Theorem 3]{BC2023} obtain the stronger bound $0.7254$ even when the arrival order is known in advance.

For a fixed policy, its reach probability at variable $i$ is
\[
 q_i(P,\pi)=\Pr_P(\text{no value is accepted before variable }i\text{ arrives}).
\]
We write $q_i$ when the instance and policy are clear. For a learned policy, this probability also averages over training unless training data are explicitly held fixed.

Two quantities recur in the bounded-instance arguments:
\[
 S(P)=\sum_i\E_P[V_i],\qquad
 L(P)=\sum_i\Pr_P(V_i>0).
\]
Thus $S$ is the total first moment and $L$ is the expected number of positive values. When the instance is clear, we omit $P$.

When several variables attain a positive maximum, let the prophet select the one with smallest index. This orders all pairs $(x,i)$ by value, with smaller index ranked higher at a tie.

\begin{lemma}\label{lem:top-rank-set}
Fix $d\ge0$ and $B>0$. Among pairs $(x,i)$ with $x>d$, there is a measurable upper segment $E$ in this order with expected count at most $B+1$. If the total expected count above $d$ is at most $B$, take all such pairs. Otherwise $E$ has expected count at least $B$. In either case the probability that the prophet's maximum exceeds $d$ and its winning pair lies outside $E$ is at most $e^{-B}$.
\end{lemma}
\begin{proof}
When the total exceeds $B$, choose a level $a>d$ so that the expected count strictly above $a$ is at most $B$ and the count at or above $a$ is at least $B$. Starting with all pairs above $a$, add pairs at $a$ in rank order until the expected count reaches $B$. Each added pair contributes probability at most one. If the winning pair lies outside $E$, no observation is in $E$. Independence bounds the probability of this event by $\prod_i(1-\Pr((V_i,i)\in E))\le e^{-B}$. When $E$ includes all pairs above $d$, a maximum above $d$ is in $E$.
\end{proof}

\subsection{Reward, duration, and continuation values}
To keep track of both reward and the time for which a policy remains active, assign coefficients $w,c\ge0$ to reward and stopping time. The weighted objective is $wX_\tau+c\tau$, and its optimal expected value is
\[
 V(P;w,c)=\sup_\pi\E_P[wX_{\tau_\pi}+c\tau_\pi].
\]
Normalized weights have the form $(\lambda,1-\lambda)$ for $\lambda\in[0,1]$. Define the \emph{scalar gap} above the competitive benchmark by
\[
 F_P(\lambda)=V(P;\lambda,1-\lambda)
       -\cps[\lambda\E_P[X^*]+1-\lambda].
\]
For $z\ge0$, we also use the objective $X_\tau+z\tau$, whose reward coefficient is $1$; dividing by $1+z$ gives normalized weights with $\lambda=1/(1+z)$. A policy's regret is the optimal value minus its expected weighted payoff. At normalized weights, its excess over the competitive benchmark is $F_P(\lambda)$ minus its regret. Normalizations such as $\E_P[X^*]=1$ are imposed only where stated.

In a state with unseen variable identities $A\subseteq[n]$ and remaining horizon $u\in(0,1]$, use a relative clock on $[0,u]$. The remaining arrival times are independent uniforms on this interval, $\tau$ is the additional stopping time, and $\tau=u$ if no value is selected. The same payoff-process convention gives selected value $X_\tau$, with $X_u=0$. Rescaling to $[0,1]$ gives the optimal \emph{additional} value
\[
 v_A^P(u;w,c)=V(P_A;w,cu),\qquad P_A=\bigotimes_{i\in A}P_i.
\]
For $A=\varnothing$ the value is $cu$. The same formula defines the reward-only value at $u=0$. This value does not include duration payoff already earned. We may suppress the superscript $P$ inside a proof when the distribution is fixed. The optimal Markov threshold policy accepts a candidate $x$ from variable $i\in A$ when $wx\ge v_{A\setminus\{i\}}^P(u;w,c)$, including ties. We use this tie convention throughout and refer to this rule as the optimal threshold policy. It depends on unseen identities, the current value and remaining time, and rejects zero when $w,c>0$ except for terminal decisions that do not affect reward or stopping time. Additional unseen options cannot lower continuation values.

In state calculations with $u>0$, $T=\E[\tau]/u$ denotes the normalized expected duration of an optimal continuation policy, with $\tau$ measured from the state's start. The state's value is therefore $w\E[X_\tau]+cuT$. At an arrival, the \emph{Bellman loss} of an action is the difference between the larger of the acceptance and continuation values and the value of the action taken.

The value also has a uniform lower slope in the remaining horizon when $w,c>0$. Conditional on the number $N_+$ of positive values in $A$, the first positive arrival on the unit horizon has mean $1/(1+N_+)$, with time $1$ if there is no positive arrival. Every zero-rejecting policy waits at least this long on average. Jensen's inequality bounds its normalized expected duration below by $1/(1+L(P_A))$. Rescale the optimal rule at horizon $u_1$ to horizon $u_2$. Its expected reward stays the same, so
\begin{equation}\label{eq:positive-count-slope}
 v_A^P(u_2;w,c)-v_A^P(u_1;w,c)
 \ge\frac{c(u_2-u_1)}{1+L(P_A)},\qquad 0\le u_1\le u_2.
\end{equation}
The case $u_1=0$ follows by continuity.

We use one Bellman comparison for both policy regret and changes of distribution. Start in state $(A,u)$ with $u>0$ and evaluate a fixed policy $\pi$ under another product distribution $Q=\bigotimes_i Q_i$, with the same arrival clocks. Assume that both distributions have integrable maxima. At a reached arrival of $i$, write $v_{\rm child}$ for the continuation under $P$ after rejection, and let $\ell_i^P$ be the Bellman loss at that arrival, computed with this continuation. Then
\begin{equation}\label{eq:bellman-comparison}
 v_A^P(u;w,c)-\E_Q[wX_{\tau_\pi}+c\tau_\pi]
 =\E_Q\left[\sum_{\text{reached }i}
    \left\{\ell_i^P+(P_i-Q_i)(wx-v_{\rm child})_+\right\}\right].
\end{equation}
Here the marginal difference integrates over $x$ at fixed arrival time and remaining state. To prove the identity, condition on the history before the next arrival. The Bellman equation under $P$ adds the elapsed duration payoff to the conditional mean of $\max\{wx,v_{\rm child}\}$. The next identity and its clock have the same distribution under $Q$. Replacing its value distribution by $Q_i$ changes that conditional mean by $(Q_i-P_i)(wx-v_{\rm child})_+$, since the continuation term cancels. Choosing an action subtracts its loss from the maximum. Iterate over the reached arrivals. Rejection carries the child value to the next step, acceptance ends the sum, and the empty state pays the remaining duration. This gives \eqref{eq:bellman-comparison}. In particular, with $Q=P$ the regret is the expected sum of Bellman losses.

\begin{samepage}
For the policy that waits to the end, every variable is reached and the loss at its arrival is $(wx-v_{\rm child})_+$. Taking $Q=P$ in \eqref{eq:bellman-comparison} gives
\begin{equation}\label{eq:waiting-premium}
 v_A^P(u;w,c)-cu
 =\E_{\mathrm{clocks}}\left[\sum_{i\in A} P_i(wx-v_{\rm child})_+\right].
\end{equation}
\end{samepage}

The same comparison bounds the difference of the two optimal continuation values. At fixed clocks, the reached arrivals form a prefix of the arrival order. Write $i_1,\ldots,i_{|A|}$ for this order, and $v_\ell$ for the continuation under $P$ after rejecting $i_\ell$. Then
\begin{equation}\label{eq:bellman-prefix-bound}
 |v_A^P(u;w,c)-v_A^Q(u;w,c)|
 \le \E_{\mathrm{clocks}}\left[\max_{0\le j\le |A|}
 \left|\sum_{\ell=1}^j(P_{i_\ell}-Q_{i_\ell})(wx-v_\ell)_+\right|\right].
\end{equation}
To see the upper bound on $v_A^P-v_A^Q$, use the $P$ optimizer in \eqref{eq:bellman-comparison}. Its action losses vanish, and its payoff under $Q$ is at most the $Q$ optimum. For the lower bound, use the $Q$ optimizer. Its payoff under $Q$ is the optimum, and its action losses computed under $P$ are nonnegative. For either optimizer, the absolute residual is bounded by the prefix maximum before averaging over the clocks.

\subsection{Perturbing the distributions}
Both sample bounds perturb probabilities or values. A \emph{likelihood tilt} replaces a marginal $P_i$ by $P_i^\theta=(1+\theta h_i)P_i$, where $P_i h_i=0$ and $h_i$ is bounded. Its \emph{score} $h_i$ is the derivative of the log likelihood at zero. The product score is $\sum_i h_i(V_i)$, summed over the complete vector of values, including variables that arrive after the policy stops. A \emph{perturbation of values} replaces $x$ by $x+h\phi(x)$.

For a fixed bounded payoff $U$, clocks and independent policy randomness may be averaged conditional on the values. Under a tilt $P^t$ with $|h_i|\le1$ and $|t|\le1/4$, the scores for a further change in $t$ are $s_i(x)=h_i(x)/(1+th_i(x))$. They are centered under $P_i^t$. Write $\ell_t=\sum_i s_i(V_i)$. Differentiating the finite product likelihood gives
\begin{equation}\label{eq:fixed-payoff-tilt}
 \frac{d}{dt}\E_{P^t}[U]=\E_{P^t}[U\ell_t],\qquad
 \frac{d^2}{dt^2}\E_{P^t}[U]
 =\E_{P^t}\left[U\left(\ell_t^2-\sum_i s_i(V_i)^2\right)\right].
\end{equation}
Independence gives $\E_{P^t}[\ell_t^2]=\sum_i P_i^t s_i^2\le(4/3)\sum_i P_i h_i^2$, so the absolute second derivative is at most $2\|U\|_\infty\E_{P^t}[\ell_t^2]$.

With weights $(1,1)$, take one variable $V_1$ that is $0$ or $1$ with equal probability. The optimal rule accepts $1$ at arrival and waits until time $1$ after $0$. \Cref{fig:score-duration-example} shows how the tilt changes its mean stopping time.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize]
  \definecolor{scoreblue}{RGB}{42,76,96}
  \node[align=center] at (1.0,2.80) {Outcome};
  \node[align=center] at (3.5,2.80) {Base score\\$h_1(V_1)$};
  \node[align=center] at (6.8,2.80) {Probability\\under $P^t$};
  \node[align=center] at (12.3,2.80)
    {Mean stopping time};
  \draw[black!30,line width=.45pt] (.2,2.35) -- (14.9,2.35);

  \node at (1.0,1.85) {$V_1=0$};
  \node at (3.5,1.85) {$+1/2$};
  \node at (6.8,1.85) {$1/2+t/4$};
  \node at (1.0,1.00) {$V_1=1$};
  \node at (3.5,1.00) {$-1/2$};
  \node at (6.8,1.00) {$1/2-t/4$};

  \draw[black!25,dashed,line width=.45pt] (12.3,.40) -- (12.3,2.12);
  \draw[black!25,dashed,line width=.45pt] (14.5,.40) -- (14.5,2.12);
  \draw[black!30,line width=.45pt] (10.1,1.85) -- (14.5,1.85);
  \draw[black!30,line width=.45pt] (10.1,1.00) -- (14.5,1.00);
  \filldraw[fill=scoreblue!22,draw=scoreblue,line width=.55pt]
    (10.1,1.72) rectangle (14.5,1.98);
  \filldraw[fill=scoreblue!22,draw=scoreblue,line width=.55pt]
    (10.1,.87) rectangle (12.3,1.13);
  \draw[black!55,line width=.45pt] (10.1,.40) -- (14.5,.40);
  \foreach \x/\tick in {10.1/0,12.3/{1/2},14.5/1}{
    \draw[black!55,line width=.45pt] (\x,.34) -- (\x,.46);
    \node at (\x,.08) {$\tick$};
  }
  \node at (7.55,-.55) {$\E_{P^t}[\tau]=3/4+t/8$};
\end{tikzpicture}
\caption{A tilt toward zero increases mean duration.}
\label{fig:score-duration-example}
\end{figure}

We use natural logarithms unless a base is displayed. Constants $K,K',K'',\ldots$ and $C_p$ may change from line to line, with dependence limited to the parameters in the enclosing statement. Constants with fixed roles have distinct symbols or subscripts.
\section{Structural properties of the stopping problem}
\label{sec:shared-structure}
Expected duration measures how long a policy leaves future variables available. It connects the upper bound's reach requirement to the lower bound's reward guarantee. We first establish this connection, then control changes of the optimal value and of nearly optimal policies. The common destination is a perturbation that changes the expected duration of an optimal policy on instances with small gaps. The proofs are in \Cref{app:structural-proofs}.

\subsection{Reward and reach}
The first result extends the competitive benchmark from reward to any nonnegative weighted combination of reward and duration. \Cref{app:reward-reach} proves the comparison by representing duration payoff through rare, large values. The same appendix section proves the reach inequalities below.

\begin{lemma}
\label{lem:robust}
\label{upmom:global}
For every finite bounded product distribution $P$ and all $w,c\ge0$,
\[
 V(P;w,c)\ge\cps[w\E_{P}[X^*]+c].
\]
Moreover,
\[
 \inf_{P,w,c\ge0:\,w\E_{P}[X^*]+c>0}
 \frac{V(P;w,c)}{w\E_{P}[X^*]+c}=\cps.
\]
\end{lemma}

The same comparison applies to a learner with a hard sample budget. Run its rule on an instance with appended zeros, then replace the zeros by rare values whose total expectation is fixed. The rule can collect a rare value only by staying active until its arrival. \Cref{app:reward-reach} proves this comparison first, then derives \Cref{lem:robust} from it.

\begin{lemma}\label{lem:jackpot-comparison}
Let $P$ be a bounded finite product distribution. Append $N\ge1$ independent variables, each equal to $\beta/(Np)$ with probability $p$ and zero otherwise, for $\beta>0$ and $0<p<1$. As $p\downarrow0$, the expected maximum of the augmented instance tends to $\E_P[X^*]+\beta$.

Consider a rule for the augmented instance with a hard budget of $k$ samples per distribution, allowing $k=0$. Define $\pi^0$ on $P$ by running the same rule with the appended variables set to zero, simulating their requests and arrival times, and waiting to time $1$ if the rule selects an appended zero. The rule's expected reward on the jackpot instance is at most
\[
 \E_P[X_{\tau_{\pi^0}}+\beta\tau_{\pi^0}]
   +K\beta N^{-1/2}+o(1),
\]
where $K$ is universal and the error tends to zero as $p\downarrow0$, uniformly over the rules for fixed cap, $N$, $\beta$ and $k$.
\end{lemma}

Temporarily keep one variable among the unseen variables and run the policy on all other arrivals. The probability that its independent uniform clock rings before the auxiliary stopping time equals the expected duration of that run. When deleting unseen variables cannot raise the thresholds, the original stopping time is at most the auxiliary stopping time, giving the lower bound on reach. This connects duration calibration to reach in the upper bound; the strict term below rules out a tight reward-only endpoint by \Cref{lem:boundary-slack}.

\begin{lemma}
\label{lem:monotone-reach}
Under a finite product distribution with independent uniform arrival times, let $q_i$ be the probability that a policy reaches variable $i$ and put $T=\E[\tau]$. Every online policy satisfies $q_i\le2T$. A Markov threshold policy whose threshold cannot decrease when unseen variables are added also satisfies $q_i\ge T$. For such a threshold rule, if every reached cap $h$ is accepted, then
\begin{equation}\label{upbound:strict-reach}
 q_i-T\ge\tfrac12\Pp(V_i=h)\,q_i^2.
\end{equation}
The comparison $q_i\ge T$ for an optimal threshold rule on a finite instance holds even when evaluated under another product distribution. On a remaining horizon $u>0$, use $T=\E[\tau]/u$ on the relative clock.
\end{lemma}

A policy that takes every reached cap collects the excess above the cap whenever it reaches the corresponding variable. The relations below, proved in \Cref{app:clipping}, give the accounting used in the normalization and the learner's outer reduction.

\begin{lemma}\label{upouter:lift}
For a finite instance $P$ with integrable maximum, write $P^h$ for the product distribution of $\min(V_i,h)$ for $h>0$. Run a policy for $P^h$ on the original values by capping the observations. Suppose it accepts every reached cap. With its common stopping time $\tau$ and reach probabilities $q_i$, the expectations satisfy
\[
 \E_P[X_\tau]=\E_{P^h}[X_\tau]+\sum_i q_i\E_P[(V_i-h)_+],
 \qquad
 \E_P[X^*]\le\E_{P^h}[X^*]+\sum_i\E_P[(V_i-h)_+].
\]
The first identity also holds for a randomized policy chosen from independent training data.
\end{lemma}

The example with two independent variables in \Cref{fig:cap-excess-example} shows why tail recovery is weighted by reach.

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize,
                    line cap=round,line join=round]
  \node at (3.2,2.95) {Positive outcomes};
  \draw[black!45,line width=0.45pt] (0.9,0) -- (5.5,0);
  \filldraw[fill=black!12,draw=black!55,line width=0.45pt]
    (1.35,0) rectangle (2.25,1.15);
  \filldraw[fill=blue!20,draw=blue!65!black,line width=0.45pt]
    (1.35,1.15) rectangle (2.25,2.30);
  \filldraw[fill=black!12,draw=black!55,line width=0.45pt]
    (3.95,0) rectangle (4.85,1.15);
  \filldraw[fill=orange!25,draw=orange!65!black,line width=0.45pt]
    (3.95,1.15) rectangle (4.85,1.725);
  \draw[densely dashed,black!60,line width=0.45pt]
    (0.9,1.15) -- (5.5,1.15);
  \node[anchor=west] at (5.55,1.15) {$h=4$};
  \node at (1.8,2.53) {$8$};
  \node at (4.4,1.96) {$6$};
  \node at (1.8,-0.30) {$V_1$};
  \node at (4.4,-0.30) {$V_2$};
  \node at (1.8,-0.75) {probability $1/4$};
  \node at (4.4,-0.75) {probability $1/2$};
  \node at (3.2,-1.22) {Each variable is zero otherwise.};

  \node at (11.4,2.95) {Expected reward on original values};
  \filldraw[fill=black!12,draw=black!55,line width=0.45pt]
    (7.1,1.30) rectangle (11.225,2.10);
  \filldraw[fill=blue!20,draw=blue!65!black,line width=0.45pt]
    (11.225,1.30) rectangle (12.4625,2.10);
  \filldraw[fill=orange!25,draw=orange!65!black,line width=0.45pt]
    (12.4625,1.30) rectangle (13.90625,2.10);
  \node at (9.1625,1.70) {$5/2$};
  \node at (11.84375,1.70) {$3/4$};
  \node at (13.184375,1.70) {$7/8$};
  \node[anchor=west] at (14.02,1.70) {$=33/8$};
  \node at (9.1625,0.95) {capped reward};
  \node at (12.565625,0.95) {recovered excess};
  \node at (11.4,0.30) {Reach: $q_1=3/4$, $q_2=7/8$};
  \node at (11.4,-0.35)
    {$\E[(V_1-4)_+]=\E[(V_2-4)_+]=1$};
\end{tikzpicture}
\caption{For the first-positive rule, reach weights each recovered excess.}
\label{fig:cap-excess-example}
\end{figure}

The lower bound needs nearly worst-case instances in a common bounded range, with both weights positive. The next lemma exchanges clipped tail reward for duration payoff. \Cref{app:clipping} proves the inequality and applies it at the reward endpoint.

\begin{lemma}
\label{lem:clipping}
Let $P$ be a finite instance with $0<\E_P[X^*]<\infty$ and let $w>0$, $c\ge0$. Set $h=V(P;w,c)/w$, let $P^h$ be the distribution of the capped values $\min(V_i,h)$, and put
\[
 c_h=c+w\sum_i\E[(V_i-h)_+].
\]
Then $V(P^h;w,c_h)\le V(P;w,c)$.
\end{lemma}

\subsection{Curvature and stability}
\label{sec:ps-scalar-curvature}
\label{sec:ps-policy-stability}
Increasing the duration coefficient delays acceptance. \Cref{app:scalar-curvature} proves the duration comparison, the half-interval bound and the outcome stability theorem. The next bound allows thresholds computed under one distribution and run under another, including thresholds clipped at a cap.

\begin{lemma}\label{lem:duration-lipschitz}
Let $P,Q$ be finite bounded product distributions on the same identities. Fix a reward coefficient $w>0$ and an optional cap $H_0\in(0,\infty]$. At duration coefficient $c>0$, use the threshold $\min\{v_A^Q(u;w,c)/w,H_0\}$ when rejection leaves state $(A,u)$, and accept ties. Write $T_P(c)$ for this policy's expected duration under $P$. Then for $c'\ge c>0$,
\[
 0\le T_P(c')-T_P(c)\le\log(c'/c).
\]
\end{lemma}

With the optimal thresholds under $P$, expected duration is the slope of the optimal value. The same bound therefore gives curvature.

\begin{theorem}\label{thm:scalar-curvature}
For a finite bounded product distribution $P$ and fixed $w>0$, the function $c\mapsto V(P;w,c)$ is continuously differentiable for $c>0$, with locally Lipschitz derivative. Its derivative is the expected duration of an optimal policy and
\begin{equation*}
 0\le \partial_c^2 V(P;w,c)\le 1/c
 \qquad\text{for almost every }c>0.
\end{equation*}
Equivalently, at normalized weights the second derivative in $\lambda$ is at most $1/[\lambda^2(1-\lambda)]$ almost everywhere on $(0,1)$.
\end{theorem}

\begin{proof}
Use \Cref{lem:duration-lipschitz} with $Q=P$ and no cap. Comparing the affine payoffs of the optimizers at $c$ and $c'$ gives
\[
 T_P(c)\le\frac{V(P;w,c')-V(P;w,c)}{c'-c}\le T_P(c')\qquad(c'>c).
\]
Continuity gives $\partial_c V(P;w,c)=T_P(c)$. The logarithmic bound makes this derivative locally Lipschitz and bounds its derivative between zero and $1/c$ almost everywhere. At normalized weights write $V(P;\lambda,1-\lambda)=\lambda V(P;1,z)$ with $z=(1-\lambda)/\lambda$. Its second derivative is $\lambda^{-3}$ times the duration curvature at $z$, giving the stated bound.
\end{proof}

A lower bound on the horizon slope will control the length of a threshold disagreement. In a state $(A,u)$ with $w,c,u>0$, let $T$ be the optimizer's normalized expected duration. By \Cref{lem:monotone-reach}, its expected reward is at most $2T S(P_A)$, since reaching a variable is independent of its value. Thus $v_A^P(u;w,c)\le T(2wS(P_A)+cu)$. The derivative in $u$ is $cT$ by \Cref{thm:scalar-curvature} and rescaling. Hence
\begin{equation}\label{eq:relative-horizon-slope}
 \partial_u v_A^P(u;w,c)\ge\frac{c\,v_A^P(u;w,c)}{2wS(P_A)+cu}.
\end{equation}

The following duration bound comes from postponing an optimal policy's first half. It is uniform in the number of variables.

\begin{lemma}\label{lem:half-interval-duration}
For a finite product instance with values in $[0,H]$ and weights $w,c>0$, an optimal policy on a horizon $u\in(0,1]$ satisfies
\[
 \E[\tau]\ge\frac{cu^2}{2(cu+2wH)},
\]
where $\tau$ is measured from the start of the horizon.
\end{lemma}

The lower bound compares the durations of nearly optimal policies. The next result controls their difference on the same arrival trajectory.

\begin{theorem}
\label{thm:outcome-stability}
Consider a finite independent instance with values in $[0,H]$, positive weights $w,c$, and independent uniform arrival times. Let $\pi^*$ be the optimal Markov threshold policy for $wX_\tau+c\tau$. A competing policy $\pi$ may use arbitrary independent auxiliary randomness and may observe every zero variable and its identity. Write
\[
  r=V(P;w,c)-\E_P[wX_{\tau_\pi}+c\tau_\pi].
\]
Run both policies on the same values and arrival times. Then $\E[|\tau_\pi-\tau_{\pi^*}|]\le\sqrt{8r/c}$.
\end{theorem}

\subsection{Perturbations near the competitive benchmark}
\label{sec:nondegeneracy}

The two bounds need a perturbation that changes expected duration close to the competitive benchmark. The proof in \Cref{app:nondegeneracy} starts from a separation between the expected maximum and the largest individual mean. It uses this separation to bound the prophet's response to a perturbation of the highest ranks, then passes from the prophet to online selection and from selection to duration.

\begin{lemma}\label{lem:nonzero}
Fix $H,\mu,\alpha>0$. There are constants $d_0,I,b_0>0$ such that the following holds. Let $P=\bigotimes_iP_i$ be a finite instance on $[0,H]$ with $\E_P[X^*]\ge\mu$, and let $w\in[\alpha,1-\alpha]$ satisfy $F_P(w)\le d_0$. If $\pi_*$ is the optimal threshold policy at $(w,1-w)$, there are marginal scores $h_i$ with
\[
 P_i h_i=0,\qquad |h_i|\le1,\qquad
 \sum_i P_i h_i^2\le I,
\]
such that $\E_P[\tau_{\pi_*}\sum_i h_i(V_i)]\ge b_0$.
\end{lemma}

Both the duration response and the first-moment bound in \Cref{upmom:theorem} use the same value comparison. On a bounded product instance $P$, display $(x-d_i(x))_+$ in place of $x$ at identity $i$, where the functions $d_i$ are bounded and measurable. Let $J_\pi$ be the identity selected by the optimal threshold policy on the shifted instance, and let $J_*$ be the original prophet's winning identity. Take the shift contribution to be zero if the policy selects nothing or the original maximum is zero, respectively. For weights $w,c>0$ with $w+c=1$,
\begin{equation}\label{eq:shift-comparison}
 w\E_P[d_{J_\pi}(V_{J_\pi})]
 \le F_P(w)+\cps w\E_P[d_{J_*}(V_{J_*})].
\end{equation}
The shifted optimizer rejects displayed zeros. Running it on the original observations adds exactly $d_i(x)$ to the reward when it selects $i$. The shifted maximum is at least the original maximum minus the shift at its winning identity. Apply \Cref{lem:robust} to the shifted instance and bound the lifted policy's payoff by $V(P;w,c)$ to obtain \eqref{eq:shift-comparison}.

In \Cref{updual:modulus}, opposite tilts at two weights cancel the reward response of a midpoint optimizer. The remaining term is the weight difference times the duration response in \Cref{lem:nonzero}. In \Cref{sec:lower-experiments}, the same response gives a nonzero derivative of the expected duration.

\part{The upper bound}
\label{part:upper}
We first give a single learner for all horizons. At the end of this part, \Cref{sec:fixed-upper} uses the number of unseen variables to improve the guarantee when the sample budget is proportional to $n$.

\begin{parttheorem}[Polynomial-time sample upper bound]
\label{upouter:theorem}
There is a universal constant $K_{\rm out}>0$ such that, for every integer $k\ge1$, a randomized learner using at most $k$ training samples per distribution satisfies
\[
 \E[X_\tau]\ge\left(\cps-\frac{K_{\rm out}}k\right)\E[X^*]
\]
for every finite number of independent nonnegative random variables with $0<\E[X^*]<\infty$. Its number of arithmetic operations, comparisons and internal random draws is polynomial in $n,k$ on every outcome. For rationally represented observations, its bit complexity is polynomial in $n,k$ and their representation length. Expectations include training and online randomness.
\end{parttheorem}

The proof begins in \Cref{upouter:section}, which reduces the problem to a bounded instance and shows that guarantees on both reward and reach suffice to recover the upper bound for the original values. \Cref{sec:upper-calibration} constructs the bounded learner from two independent sample blocks and calibrates its expected stopping time to control reach and reward. \Cref{upstat:section} bounds empirical regret and the bias in the calibration target. \Cref{sec:small-gap-weights} uses the scalar gap to control the sum of the means and the distance between coefficients, completing the bounded reward-and-reach proof in \Cref{sec:bounded-proof}. Finally, \Cref{sec:upper-planner} proves that the continuation values required by the learner can be computed with the stated accuracy in polynomial time.
\section{Reduction to bounded values}
\label{upouter:section}

In this section, we show that we can restrict attention to instances with bounded support by imposing additional requirements on the learner's online policy: it must accept every reached value at the cap, reject zero, and reach each variable with sufficiently high probability. In particular, the following bounded version implies \Cref{upouter:theorem}.

Here $m$ is the number of samples per distribution in each of two independent blocks. The bounded learner uses at most $2m$ samples per distribution and has reward and reach errors $O(1/m)$.

\begin{theorem}[Bounded reward and reach]\label{upbayes:theorem}
Fix $0<\mu_{\min}<1/64$. There is a constant $K$, depending only on $\mu_{\min}$, such that for every integer $m\ge1$ and every $n$, a randomized learner uses at most $2m$ independent samples per distribution and has the following guarantee. For every product distribution $P$ on $[0,1]^n$ satisfying
\[
 \mu_{\min}\le\E_P\left[\max_iV_i\right]\le1/64,
 \qquad \sum_i\Pp_P(V_i>0)\le2\log m,
\]
its online policy always accepts a cap $1$ when reached, always rejects $0$, and satisfies
\[
 \E_P[X_\tau]\ge \cps\E_P\left[\max_iV_i\right]-\frac{K}{m},
 \qquad q_i\ge \cps-\frac{K}{m}\quad(1\le i\le n).
\]
Here $q_i$ is the probability of reaching variable $i$ under the learned policy. The expectations and reach probabilities include training, arrival-order, and policy randomness. The learner runs in time polynomial in $n,m$ in the computational model of \Cref{sec:preliminaries}.
\end{theorem}

We now prove that \Cref{upbayes:theorem} implies \Cref{upouter:theorem}. We complete the proof of \Cref{upbayes:theorem} in \Cref{sec:bounded-proof} and analyze the continuation routine in \Cref{sec:upper-planner}.

A policy that accepts every reached cap collects the excess above that cap whenever it reaches the corresponding variable. Its reach guarantee therefore controls the expected reward from rare values above the cap. Discarded values are set to zero, which the policy rejects. A positive lower bound on the expected maximum converts additive reward error into competitive-ratio error. The upper bound ensures that the largest duration coefficient makes expected duration exceed the calibration target. The logarithmic bound on the expected number of positive values makes the continuation computation polynomial in the sample budget. The reduction below supplies these bounds by truncating and rescaling the observations.

From one block of sampled maxima, a low rank sets the cutoff and a high rank sets the scale for the cap. Capping and rescaling put the values in $[0,1]$. During online selection, the policy acts on these transformed values and collects the original selected value. Set $p_0=1/256$, so that the pilot bound $4p_0=1/64$ matches the bounded class. Take $K$ from \Cref{upbayes:theorem} with $\mu_{\min}=p_0^2$.

\begin{construction}\label{upouter:construction}
Fix an integer $m\ge1$. Give every training and online observation an independent uniform tie-breaker $A_i\in[0,1]$, independently of the arrival times. In each of $m$ full training rounds, take the maximum pair $(V_i,A_i)$ in lexicographic order. Let $T_{\rm cut}$ be the smallest of these maxima and let $B$ be the numerical value of the $\lceil p_0m\rceil$-th largest maximum in the same order. In all later rounds, set observations at or below $T_{\rm cut}$ to zero, giving
\[
 Y_i=V_i\mathbf1_{\{(V_i,A_i)>T_{\rm cut}\}}.
\]
If $B=0$, accept the first strictly positive value after applying the cutoff. Otherwise set $H=B/(2p_0)$, cap the values at $H$ and divide them by $H$. Train the bounded learner on $2m$ fresh transformed rounds. Apply the same transformations during the online phase and collect the original selected value. The construction uses at most $3m$ samples per distribution.
\end{construction}

The pilot block controls both the positive count after the cutoff and the scale used for capping.

\begin{lemma}\label{upouter:cutoff}\label{upouter:cap-pilot}
Under the assumptions of \Cref{upouter:theorem}, let $Y_i$ be the values after the cutoff in \Cref{upouter:construction}. They are independent conditional on the pilot block. The cutoff gives $\E[\max_iY_i\mid\text{pilot}]\le\E_P[X^*]$ and
\[
 \E[\max_iY_i]\ge\left(1-\frac1{m+1}\right)\E_P[X^*].
\]
For all sufficiently large $m$, with probability at least $1-2/m$ over the pilot, the conditional positive count is at most $2\log m$ and the following scale guarantees hold.
\begin{itemize}
\item If $B=0$, accepting the first positive value after the cutoff earns at least $(1-2p_0)\E[\max_iY_i\mid\text{pilot}]$ in conditional expected reward.
\item If $B>0$, set $H=B/(2p_0)$ and $\bar Y_i=\min(Y_i,H)$. Then
\begin{equation}\label{upouter:capmean}
 p_0^2\le\frac{\E[\max_i\bar Y_i\mid\text{pilot}]}{H}\le4p_0.
\end{equation}
\end{itemize}
\end{lemma}
\begin{proof}
The later draws are fresh, so their values and marks are independent conditional on the pilot. Also $Y_i\le V_i$. For the lower bound on the expected maximum, compare each of $m+1$ rounds with the cutoff from the other $m$. Only the round with the smallest tagged maximum loses its numerical maximum, so the total loss is the smallest numerical maximum across the rounds. By exchangeability the expected loss in the fresh round is at most $\E_P[X^*]/(m+1)$.

The CDF of a tagged maximum is $G(x,u)=\prod_i\{\Pp(V_i<x)+u\Pp(V_i=x)\}$, where $u$ is the tie-breaking coordinate. At each numerical atom, varying $u$ fills the jump interval of the numerical CDF. Thus the tagged maximum has a uniform probability transform. In particular $G(T_{\rm cut})$ is the minimum of $m$ independent uniforms and falls below $m^{-2}$ with probability at most $1/m$. Given the pilot, let $p_i=\Pp((V_i,A_i)>T_{\rm cut}\mid\text{pilot})$. Independence gives $\prod_i(1-p_i)=G(T_{\rm cut})$. The expected positive count is at most $\sum_i p_i\le-\log G(T_{\rm cut})$, giving the count bound.

Let $T_{\rm scale}$ be the tagged maximum whose numerical value is $B$. The tail probability $q=1-G(T_{\rm scale})$ is the $\lceil p_0m\rceil$-th smallest of $m$ uniforms. The probabilities of $q<p_0/2$ and $q>2p_0$ are binomial tails at these two parameters. Since $\lceil p_0m\rceil/m\to p_0$, Chernoff bounds~\cite[Section 2.2]{BLM2013} give $p_0/2\le q\le2p_0$ except with probability at most $1/m$ for sufficiently large $m$.

Fix a pilot with both bounds. A fresh tagged maximum above $T_{\rm scale}$ passes the cutoff, since $T_{\rm scale}\ge T_{\rm cut}$, and has numerical value at least $B$. Outside this event the numerical maximum is at most $B$. If $B>0$, the expected capped maximum is therefore between $Bq$ and $B+Hq$. Dividing by $H$ gives \eqref{upouter:capmean}. If $B=0$, the probability that any transformed value is positive is at most $q\le2p_0$. Thus the first-positive rule reaches each identity with probability at least $1-2p_0$. By independence of reach and that identity's value, its expected reward is at least $(1-2p_0)\sum_i\E[Y_i\mid\text{pilot}]$, which gives the claim.
\end{proof}

\begin{proof}[Proof of \Cref{upouter:theorem}]
Use \Cref{upouter:construction} with $m$ sufficiently large and set $\rho=\cps-K/(p_0^2m)\ge0$. Condition on the pilot, averaging over fresh online data and inner training. On the good event in \Cref{upouter:cap-pilot} with $B>0$, the cap estimate in \eqref{upouter:capmean} gives $\E[\max_i \bar Y_i]/H\in[p_0^2,4p_0]$. Capping and rescaling preserve the bound on the positive tail count. Apply \Cref{upbayes:theorem} to the distributions of $\bar Y_i/H$ and write $J_{\rm sel}$ for the selected identity, using $J_{\rm sel}=0$ and $Y_0=\bar Y_0=0$ if the policy accepts nothing. Since $H\le p_0^{-2}\E[\max_i \bar Y_i]$, the bounded learner gives both $\E[\bar Y_{J_{\rm sel}}]\ge\rho\E[\max_i\bar Y_i]$ and $q_i\ge\rho$. Collecting the excesses by \Cref{upouter:lift} gives
\[
 \E[Y_{J_{\rm sel}}]\ge\rho\E[\max_iY_i].
\]
The same bound holds on the good event with $B=0$, since $1-2p_0\ge\cps$.

On failure, nonnegative reward and $\E[\max_iY_i]\le \E_P[X^*]$ bound the expected loss by $2\cps\E_P[X^*]/m$. Averaging over the outer data and applying \Cref{upouter:cutoff} gives
\[
 \E[X_\tau]\ge \rho\E[\max_iY_i]-2\cps\E_P[X^*]/m
       \ge\left(\rho-\frac{3\cps}{m}\right)\E_P[X^*].
\]
The two inner blocks are independent of the pilot block, so they provide independent samples from the transformed distributions conditional on the pilot data. For sufficiently large $k$, taking $m=\lfloor k/3\rfloor$ uses at most $k$ samples per distribution and gives deficit $O(1/k)$. The outer reduction takes polynomial time in $n,m$, as does the bounded learner. For the remaining finitely many $k$, reject every value and increase $K_{\rm out}$. The rational-input implementation, including finite tie-breaking marks, is proved in \Cref{app:finite-bit}.
\end{proof}

\begin{remark}
\label{upouter:infinite}
For almost surely finite random variables with $\E_P[X^*]=\infty$, mix the policy with probability $1/k$ with acceptance of a uniformly chosen variable. Some variable has infinite mean since $n<\infty$, so the mixture has infinite expected reward. For finite $\E_P[X^*]$, it costs only $O(\E_P[X^*]/k)$ and no samples.
\end{remark}
\section{An explicit learner with reward and reach guarantees}
\label{sec:upper-calibration}
\label{sec:upper-bayes}

The bounded learner uses two independent blocks of $m$ samples per distribution. The first estimates a target duration and supplies a family of threshold policies. The second converts reported stopping times on fresh profiles into validation indices and uses their target quantile to select a policy.

\subsection{A target from the full-information problem}

For duration coefficients $0<z_-<z_+$, let $\Lambda=[(1+z_+)^{-1},(1+z_-)^{-1}]$ be the corresponding interval of reward weights. Define the full-information ratio
\begin{equation}\label{eq:calibration-ratio}
 \Gamma_{\Lambda}(P)=\min_{z\in[z_-,z_+]}\frac{V(P;1,z)}{\E_P[X^*]+z}.
\end{equation}
The minimum exists even if $\E_P[X^*]=0$, since the duration weight is positive. The scalar guarantee in \Cref{lem:robust} gives $\Gamma_{\Lambda}(P)\ge\cps$, and each ratio is at most one since $X_\tau\le X^*$ and $\tau\le1$. By homogeneity, this is also the minimum ratio at normalized weights $(\lambda,1-\lambda)$ with $\lambda\in \Lambda$. Suppose a minimizing coefficient lies in $(z_-,z_+)$. By \Cref{thm:scalar-curvature}, the derivative of $V(P;1,z)$ is the expected duration under the optimal threshold policy at $z$. At the minimizing coefficient, the derivative of the ratio vanishes, so
\[
 \E_P[\tau]=\frac{V(P;1,z)}{\E_P[X^*]+z}=\Gamma_{\Lambda}(P).
\]
Subtracting $z\E_P[\tau]$ from $V(P;1,z)$ gives $\E_P[X_\tau]=\Gamma_{\Lambda}(P)\E_P[X^*]$. The policy reaches each variable with probability at least $\Gamma_{\Lambda}(P)$ by \Cref{lem:monotone-reach}. Thus the same target delivers both guarantees at an interior minimum.

For any policy $\pi$ and coefficient $z\ge0$, the reward comparison has the exact form
\begin{equation}\label{eq:calibration-reward-identity}
\begin{aligned}
 \E_P[X_{\tau_\pi}]-\cps\E_P[X^*]
 &=(1+z)F_P((1+z)^{-1})\\
 &\quad-\bigl(V(P;1,z)-\E_P[X_{\tau_\pi}+z\tau_\pi]\bigr)
 -z\bigl(\E_P[\tau_\pi]-\cps\bigr).
\end{aligned}
\end{equation}
For an optimal threshold policy, expected duration lower-bounds each reach probability. In the reward comparison, duration above $\cps$ uses up part of the scalar gap. Validation estimates duration and selects the coefficient on the same data, so the coefficient and the duration error can be correlated. The bound on the distance between weights with small gaps controls that product and the analogous term from estimating the target.

\subsection{The two-block rule}

Continuation thresholds are nondecreasing in the duration coefficient, which orders the stopping times on a shared trajectory. On a finite grid of coefficients, each validation trajectory gives one index by comparing its reported stopping times with an independent uniform draw.

The coefficient interval uses a positive gap at the reward-only endpoint. Its proof is a clipping comparison in \Cref{app:clipping}.

\begin{lemma}\label{lem:boundary-slack}
Fix a cap $H>0$ and a positive lower bound $\mu_{\min}>0$ on the expected maximum. Every finite independent instance on $[0,H]$ with $\E_{P}[X^*]\ge\mu_{\min}$ satisfies
\[
 V(P;1,0)-\cps \E_{P}[X^*]\ge\frac{\mu_{\min}^2}{2^{17}H}.
\]
\end{lemma}

Fix the bounded class
\begin{equation*}
 \mu_{\min}\le \E_P[X^*]\le1/64,\qquad L(P)\le2\log m.
\end{equation*}
Write $S=S(P)$ and $L=L(P)$. At $m=1$ the class is empty. Define the procedure in that case to take the first positive value without training. For $m\ge2$, let $\mu_0$ be the largest power of two at most $\mu_{\min}$. Set $d_0=\mu_0^2/2^{17}$, $z_-=\mu_0d_0/4$, and $z_+=1/4$. The choice of $z_-$ leaves enough boundary gap for the reward comparison in \Cref{sec:reward-comparison}. The reward weights range over $\Lambda=[(1+z_+)^{-1},b]$ with $b=(1+z_-)^{-1}$. By \Cref{lem:boundary-slack}, $F_P(1)\ge d_0$. Each policy payoff and the benchmark are one-Lipschitz in the reward weight, so $F_P$ is two-Lipschitz. Since $1-b\le z_-$, this gives $F_P(b)\ge d_0/2$ and $z_-\le(\mu_{\min}/2)F_P(b)$.

The learner computes continuation values at the states it encounters. The following guarantee bounds the cost of each query.

\begin{theorem}[Scalar planning]\label{thm:scalar-planner}
Let $Q=\bigotimes_{i=1}^nQ_i$, where each $Q_i$ is an empirical distribution on $[0,1]$ represented by at most $m$ observations. Given $A\subseteq[n]$, $u\in[0,1]$, $z\in[0,4]$, an error tolerance $0<h<1$ and a failure probability $0<p<1/2$, a randomized procedure returns $\widehat v$ satisfying
\[
 \Pp\bigl(|\widehat v-v_A^Q(u;1,z)|>h\bigr)\le p.
\]
Its number of arithmetic operations, comparisons, and internal random draws is at most
\begin{equation}\label{alg:planner-work}
 e^{O(L(Q))}\operatorname{poly}\bigl(n,m,h^{-1},\log(1/p)\bigr)
\end{equation}
on every outcome. For rational inputs, the same bound holds for bit operations, with an additional polynomial dependence on the input representation length.
\end{theorem}

The proof is in \Cref{sec:upper-planner}: \Cref{sec:planner-recursion} gives a contracting recursion and \Cref{sec:planner-estimator} analyzes its estimator; \Cref{app:finite-bit} proves the bit-complexity claim. The routine omits empirically zero identities and returns $zu$ exactly for an empty active set. At each adaptive query, the state is fixed before fresh query randomness is drawn, so the confidence bound applies conditionally on that state. In particular, when $L(Q)=O(\log m)$, inverse-polynomial tolerances cost polynomial time.

We analyze the arithmetic protocol and an ideal rounded-clock protocol together. Both use the arrival order of independent continuous uniform clocks. The ideal protocol rounds each timestamp down by at most $\delta$, and the arithmetic protocol takes $\delta=0$. Write $\tau$ for the stopping time on the underlying clocks and $\widehat\tau$ for its reported timestamp, both equal to $1$ if the policy selects nothing. Then $0\le\tau-\widehat\tau\le\delta$. In \Cref{app:finite-bit}, we choose $\delta\le h/m$ for the threshold-query tolerance $h$ below and bound the error when grid ties change the validation order.

A policy's mean reported duration is the probability that it waits at least until an independent uniform time. For each validation trajectory, one uniform time therefore gives an index in the ordered policy family. The learner uses an order statistic of these indices to match the target.

\begin{construction}\label{con:calibrated-learner}\normalfont
For $m\ge2$, take two independent blocks of $m$ samples per distribution. Let $\widehat P$ be the product empirical distribution from the first block. The second consists of $m$ complete vectors of sampled values for validation. Choose $J=\lceil m(z_+-z_-)\rceil$ equally spaced coefficients $z_-=z_0<\cdots<z_J=z_+$, so the mesh is at most $1/m$. Use this grid for the target and the policy family. Set the empirical cutoff
\[
 \bar L=4\lceil\log_2m\rceil.
\]

Use $Q=\widehat P$ if $L(\widehat P)\le\bar L$, and the product with every marginal concentrated at zero otherwise. Query the continuation routine at $([n],1,z_j)$ for every $j=0,\ldots,J$, with error tolerance $1/m$ and failure probability $1/[m^2(J+1)]$. If the returned values are $\widehat v_{[n]}(1;z_j)$, set
\begin{equation*}
 \widehat\rho=\operatorname{clip}_{[1/2,3/4]}
 \left(\min_{0\le j\le J}
   \frac{\widehat v_{[n]}(1;z_j)+1/m}{\E_Q[X^*]+z_j}\right).
\end{equation*}
Here $\operatorname{clip}_{[1/2,3/4]}$ projects its argument onto $[1/2,3/4]$. Compute $\E_Q[X^*]$ exactly by sorting the observed values and integrating the product of their empirical CDFs.

At an arrival with remaining horizon $u$ computed from the reported timestamp, let $A$ be the unseen identities with positive mass above zero under $Q$, excluding the candidate. Query all grid coefficients with fresh independent randomness, with error tolerance
\[
 h=\frac{z_-}{m(1+\bar L)^2}
\]
and failure probability $1/[m^2n(J+1)]$ per call. If the estimates of $v_A^Q(u;1,z_j)$ are $\widehat v_A(u;z_j)$, define
\begin{equation}\label{eq:calibration-thresholds}
 \widetilde v_j(A,u)=
 \max\left\{z_ju,\ \max_{0\le\ell\le j}\widehat v_A(u;z_\ell)\right\}.
\end{equation}
The grid policy $\widetilde\pi_j$ rejects zero, accepts every reached cap $1$, and accepts any other value $x$ exactly when $x\ge\widetilde v_j(A,u)$. The same rule tests positive values from identities absent from the empirical continuation set. For the all-zero product, the planner returns the empty continuation $zu$ exactly, giving $\widehat\rho=3/4$ and $\widetilde v_j(A,u)=z_ju$.

Give each validation profile independent clocks and query seeds indexed by arrival position and coefficient, all fresh after target computation. Simulate every grid policy on each profile, sharing the threshold vector at each arrival. Draw an independent uniform $U$ on $[0,1]$ for each profile. Record the first index $j$ whose reported stopping time is at least $U$, using $J+1$ if no such index exists. Set $r_{\rm val}=\lceil m\widehat\rho\rceil$. If $j$ is the $r_{\rm val}$-th smallest recorded index, output $\widetilde\pi_{\max\{0,j-1\}}$. Online clocks and continuation seeds are fresh and have the same distributions as in validation.
\end{construction}

The thresholds in \eqref{eq:calibration-thresholds} are nondecreasing in $j$ for every realization of the numerical estimates. Before two policies first differ they see the same state, so a larger coefficient cannot stop first. Their reported stopping times $\widehat\tau_0,\ldots,\widehat\tau_J$ are therefore ordered on each trajectory. \Cref{sec:bounded-proof} combines the estimates below to prove \Cref{upbayes:theorem}.

\subsection{Calibration and accuracy of the target and policies}

Let $\mathcal T$ be the information in the first sample block and the target-query randomness. Write $t_j=\E[\widehat\tau_{\widetilde\pi_j}\mid\mathcal T]$ for $0\le j\le J$, and set $t_{-1}=0$ and $t_{J+1}=1$. Conditional on $\mathcal T$, the probability that a recorded index is at most $j\le J$ is $t_j$. Indeed, the reported stopping times are ordered and the independent uniform is at most $\widehat\tau_{\widetilde\pi_j}$ with this probability.

For the analysis, draw a point uniformly from $[t_{j-1},t_j]$ for each recorded index $j$, independently given the indices. Since index $j$ has probability $t_j-t_{j-1}$, the points are independent uniforms on $[0,1]$ conditional on $\mathcal T$. Sorting the points also orders their indices almost surely. Thus the $r_{\rm val}$-th smallest point $\widetilde T$ lies in $[t_{j-1},t_j]$ for the selected index $j$ and has conditional distribution $\operatorname{Beta}(r_{\rm val},m+1-r_{\rm val})$.

\Cref{fig:calibration-rank-example} illustrates how a validation index selects the preceding policy.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize]
  \definecolor{calibrationblue}{RGB}{42,76,96}
  \tikzset{calibrationtime/.style={draw=black!35,line width=.55pt},
    calibrationguide/.style={draw=black!55,dashed,line width=.55pt}}

  \node at (3.45,3.40) {(a) One validation profile};
  \draw[calibrationtime] (1.0,2.10) -- (6.0,2.10);
  \draw[calibrationtime] (1.0,1.25) -- (6.0,1.25);
  \node[anchor=east] at (.80,2.10) {$\widetilde\pi_0$};
  \node[anchor=east] at (.80,1.25) {$\widetilde\pi_1$};
  \fill (2.50,2.10) circle (2.4pt);
  \fill[calibrationblue] (6.0,1.25) circle (2.8pt);
  \node at (2.50,2.48) {$\widehat\tau_0=.30$};
  \node[anchor=east] at (6.0,1.65) {$\widehat\tau_1=1$};
  \draw[calibrationguide] (4.50,.55) -- (4.50,2.70);
  \draw[calibrationtime] (1.0,.55) -- (6.0,.55);
  \draw (1.0,.49) -- (1.0,.61);
  \draw (6.0,.49) -- (6.0,.61);
  \node at (1.0,.22) {$0$};
  \node at (6.0,.22) {$1$};
  \node at (4.50,.14) {$U=.70$};
  \node[text=calibrationblue] at (3.45,-.40) {First qualifying index: $1$};

  \node at (11.30,3.40) {(b) Rank argument};
  \node at (11.30,2.94)
    {$m=4,\quad\widehat\rho=3/4,\quad r_{\rm val}=3$};
  \fill (8.60,2.10) circle (2.4pt);
  \fill (9.50,2.10) circle (2.4pt);
  \fill[calibrationblue] (11.10,2.10) circle (3.2pt);
  \fill (12.70,2.10) circle (2.4pt);
  \node[text=calibrationblue] at (11.10,2.48) {$\widetilde T$};
  \node[anchor=east] at (8.0,1.67) {Index};
  \node at (8.60,1.67) {$0$};
  \node at (9.50,1.67) {$0$};
  \node[text=calibrationblue] at (11.10,1.67) {$1$};
  \node at (12.70,1.67) {$1$};
  \draw[calibrationtime] (8.3,1.15) -- (8.3,1.03) -- (9.8,1.03) -- (9.8,1.15);
  \draw[draw=calibrationblue,line width=.7pt] (10.65,1.15) -- (10.65,1.03) -- (13.1,1.03) -- (13.1,1.15);
  \node at (9.05,.67) {$[0,t_0]$};
  \node[text=calibrationblue] at (11.88,.67) {$[t_0,t_1]$};
  \node at (11.30,-.20) {Output $\widetilde\pi_0$};
\end{tikzpicture}
\caption{Here $t_j$ is the mean reported duration of $\widetilde\pi_j$.}
\label{fig:calibration-rank-example}
\end{figure}

Put $e_T=\widetilde T-\widehat\rho$. The beta mean $r_{\rm val}/(m+1)$ differs from $\widehat\rho$ by at most $1/(m+1)$, and the variance is at most $1/[4(m+2)]$. Hence
\begin{equation}\label{eq:calibration-moments}
 |\E[e_T\mid\mathcal T]|\le\frac1{m+1},\qquad
 \E[e_T^2\mid\mathcal T]\le K/m.
\end{equation}
Write $Z$ for the coefficient of the output policy. For $1\le j\le J+1$, the output policy's expected reported time is $t_{j-1}\le\widetilde T$. At $j=0$, its expected reported time is $t_0\ge\widetilde T$.

Since $mL(\widehat P)$ counts the positive samples, $L(\widehat P)$ has mean $L(P)$ and variance at most $L(P)/m$. We have $L(P)\le2\log m$ and $\bar L-L(P)\ge2\log m$, so Chebyshev's inequality gives
\begin{equation}\label{eq:calibration-count-probability}
 \Pp(L(\widehat P)>\bar L)\le\frac{1}{2m\log m}\le\frac1m.
\end{equation}

Fix a minimizing coefficient $z^*\in[z_-,z_+]$ for the true ratio in \eqref{eq:calibration-ratio}. It is deterministic for $P$ and the fixed interval. The proof uses this reference to compare both the empirical target and the selected coefficient $Z$.

\begin{lemma}\label{lem:calibration-target}
The implemented target in \Cref{con:calibrated-learner} satisfies
\begin{equation}\label{eq:calibration-target-lower}
 \frac12\le\widehat\rho\le\frac34\quad\text{on every outcome},
 \qquad \E[\widehat\rho]\ge\cps-m^{-2}.
\end{equation}
There is a random variable $e_\rho$ determined by $\mathcal T$ such that
\begin{equation}\label{eq:calibration-target-error}
 \widehat\rho-\Gamma_{\Lambda}(P)\le e_\rho,
 \qquad
 \E[e_\rho]\le K\frac{1+S(1+S)}m,\qquad
 \E[e_\rho^2]\le\frac Km.
\end{equation}
\end{lemma}
\begin{proof}
First compare the numerical target with $\rho_0=\min(3/4,\Gamma_{\Lambda}(Q))$. On accurate target queries, the upward adjustment by $1/m$ makes every grid estimate at least its exact ratio. For the upper bound, take the grid coefficient immediately at or below a minimizer of the continuous ratio. Moving down to that grid point cannot increase the optimal value. It lowers the denominator by at most $1/m$, so the ratio increases by at most $1/(mz_-)$, using that the minimizing ratio is at most one. The adjusted estimates add at most $2/(mz_-)$, and clipping preserves the comparison to $\rho_0\in[1/2,3/4]$. Hence $\rho_0\le\widehat\rho\le\rho_0+3/(mz_-)$. In particular, $\widehat\rho\ge\cps$ except on a target query failure, which has probability at most $m^{-2}$. This gives \eqref{eq:calibration-target-lower}.

For a distribution $P'$ write $D_{P'}=\E_{P'}[X^*]+z^*$, which is at least $z_-$. Define the signed error of the first-block empirical ratio at this fixed coefficient by
\[
 W=\frac{V(\widehat P;1,z^*)}{D_{\widehat P}}-\Gamma_{\Lambda}(P).
\]
Let $E$ be the event that $L(\widehat P)>\bar L$ or a target query is inaccurate, with probability at most $1/m+m^{-2}$ by \eqref{eq:calibration-count-probability} and a union bound. On $E^c$ we have $Q=\widehat P$ and $\rho_0\le\Gamma_{\Lambda}(P)+W$. Since $\widehat\rho\le3/4$ and $\Gamma_{\Lambda}(P)+W$ is nonnegative, the variable $e_\rho=W+3/(mz_-)+\1_E$ bounds $\widehat\rho-\Gamma_{\Lambda}(P)$ on every outcome. It remains to bound the mean and second moment of $W$.

Write $\Delta$ for the empirical optimal payoff minus the true optimal payoff at weights $(1,z^*)$. The ratio identity is
\[
 D_{\widehat P}W=\Delta-\Gamma_{\Lambda}(P)(D_{\widehat P}-D_P).
\]
The value estimate \eqref{upstat:value-mse} bounds $\E[\Delta^2]$ by $K/m$. By \eqref{eq:product-empirical-variance}, $D_{\widehat P}-D_P$ is centered and its second moment is at most $1/m$. Thus $\E[W^2]\le K/m$ since $D_{\widehat P}\ge z_-$. Taking expectations in the identity and replacing $D_{\widehat P}$ on the left by $D_P$ costs at most $K/m$ by Cauchy--Schwarz. The optimism bound \eqref{upstat:optimism} then gives $\E[W]\le K[1+S(1+S)]/m$. These estimates and the probability of $E$ give \eqref{eq:calibration-target-error}.
\end{proof}

The cutoff also bounds the time slope of an empirical continuation from below. This makes small numerical errors harmless even for discrete value distributions.

\begin{lemma}\label{lem:calibration-coupling}
For each grid coefficient, use as a comparison the threshold rule for $Q$ on the underlying clocks with its continuation threshold clipped above at $1$. It rejects zero and accepts every reached cap. Conditional on $\mathcal T$, the numerical policy and this comparison policy can be coupled so that their actions differ with probability at most $3/m$. The estimate is uniform after validation selects the coefficient. In particular,
\begin{equation}\label{eq:calibration-reach-transfer}
 q_i(\widetilde\pi_j)\ge\E[\tau_{\widetilde\pi_j}]-6/m
 \qquad\text{for every }i,j.
\end{equation}
\end{lemma}
\begin{proof}
Since $L(Q_A)\le L(Q)\le\bar L$, \eqref{eq:positive-count-slope} gives
\begin{equation}\label{eq:calibration-time-slope}
 v_A^Q(u_2;1,z)-v_A^Q(u_1;1,z)
 \ge\frac{z(u_2-u_1)}{1+\bar L}
 \qquad(0\le u_1\le u_2\le1).
\end{equation}
Every actual query state is determined before its fresh random seeds are drawn. The pointwise confidence guarantee in \Cref{thm:scalar-planner} thus applies conditionally at each query. There are at most $n(J+1)$ calls on an online trajectory, so their total failure probability is at most $m^{-2}$. On accurate calls, \eqref{eq:calibration-thresholds} differs from the exact continuation at the reported horizon by at most $h$, since true continuations are nondecreasing in $z$ and at least $zu$. The value is $z$-Lipschitz in the horizon by the normalized-clock representation, so the error relative to the underlying horizon is at most $h+z_+\delta$.

The policies agree at zero and at the cap. For a candidate value in $(0,1)$, the exact continuation and its clipping at $1$ give the same decision. Thus on accurate queries a first different action can occur only within $h+z_+\delta$ of the exact continuation. Fix the candidate's value and all other underlying clocks. As its own clock increases, this continuation decreases at speed at least $z_-/(1+\bar L)$ between other arrivals, by \eqref{eq:calibration-time-slope}, and jumps only downward when an unseen identity is deleted. The time in the disagreement band has length at most $2(h+z_+\delta)(1+\bar L)/z_-$. Sum over the positive candidates under $P$, using $L(P)\le2\log m\le\bar L$. With the query failures included, the disagreement probability is at most
\[
 \frac{2(h+z_+\delta)(1+\bar L)L(P)}{z_-}+m^{-2}
 \le\frac2m+\frac{1+2z_+}{m^2}\le\frac3m.
\]
The comparison uses the conditional failure bounds for queries made along the actual trajectory.

If actions agree, reward, duration and each reach indicator agree. Each changes by at most one otherwise. Clipping at $1$ preserves threshold monotonicity under deletion of unseen variables. The comparison policy therefore has reach at least its duration by \Cref{lem:monotone-reach}. Comparing its reach and duration separately proves \eqref{eq:calibration-reach-transfer}. Online values, clocks and planner seeds are fresh after coefficient selection, so these bounds hold conditional on that selection as well.
\end{proof}

Given $\mathcal T$, the duration gap between adjacent comparison policies is at most $\log(z_{j+1}/z_j)$ by \Cref{lem:duration-lipschitz}. This is at most $1/(mz_-)$ by the grid spacing. The numerical comparison costs at most $3/m$ in expected duration at each endpoint, and each timestamp differs from the underlying stopping time by at most $\delta$. Thus the expected reported stopping times of adjacent numerical policies differ by at most $K/m$, uniformly after validation chooses the index.

Let $r$ be the selected output policy's true scalar regret at weights $(1,Z)$, conditional on $\mathcal T$ and $Z$. Then
\begin{equation}\label{eq:calibration-selected-regret}
 \E[r]\le K\frac{1+S(1+S)}m.
\end{equation}
To prove this, first use the exact optimizer for $\widehat P$ at the selected grid coefficient. The bound in \Cref{upstat:main} allows the coefficient to depend on the first block, validation and the target-query randomness. Clipping at $1$ can only improve the policy's expected scalar payoff under $P$. At the first cap where the two rules differ, the clipped rule takes $1$. The unclipped rule's conditional additional payoff from continuing is at most the true optimal continuation, which is bounded by $\E_P[X^*]+z_+<1$. This comparison holds with the training information and selected coefficient fixed.

The clipped optimizer for $\widehat P$ is the comparison policy for $Q$ whenever $L(\widehat P)\le\bar L$. The bounded scalar payoff and \eqref{eq:calibration-count-probability} give expected cost $O(1/m)$ for replacing the product. The numerical coupling in \Cref{lem:calibration-coupling} costs $O(1/m)$. Together these estimates give \eqref{eq:calibration-selected-regret}.

\subsection{The reward comparison}
\label{sec:reward-comparison}

The scalar regret $r$, validation error $e_T$ and target error $e_\rho$ enter the reward bound through one comparison. Put $\lambda=(1+Z)^{-1}\in \Lambda$ for the selected normalized weight.

The ratio definition gives
\[
 \begin{aligned}
 (1+Z)F_P(\lambda)-Z(\Gamma_{\Lambda}(P)-\cps)
 &\ge\frac{\E_P[X^*]}{\lambda\E_P[X^*]+1-\lambda}F_P(\lambda)\\
 &\ge\mu_{\min}F_P(\lambda).
 \end{aligned}
\]
For a positive selected index, the output policy's expected reported time is at most $\widehat\rho+e_T$, and its expected duration exceeds that reported time by at most $\delta$. For index $0$, its duration exceeds $\widehat\rho+e_T$ by at most one, which costs at most $z_-$ in \eqref{eq:calibration-reward-identity}. There $\lambda=b$ and $z_-\le(\mu_{\min}/2)F_P(b)$. Using \eqref{eq:calibration-target-error}, we obtain
\begin{equation}\label{eq:calibration-master}
 \E[X_\tau\mid\mathcal T,Z]-\cps\E_P[X^*]
 \ge\frac{\mu_{\min}}{2}F_P(\lambda)-r-Z(e_T+e_\rho)-z_+\delta.
\end{equation}
This bound holds for each validation outcome and auxiliary order statistic. The online expectation depends only on $\mathcal T,Z$ because the selected policy uses validation only through $Z$ and runs with fresh online randomness. The last term is $O(m^{-2})$ by the choice of clock precision.

It remains to prove that
\begin{equation}\label{eq:calibration-absorption}
 \E[r+Z(e_T+e_\rho)]\le\frac{\mu_{\min}}4\E[F_P(\lambda)]+\frac Km.
\end{equation}
Together with \eqref{eq:calibration-master}, it gives the required $O(1/m)$ reward loss. To prove it, split $Z(e_T+e_\rho)$ at the deterministic coefficient $z^*$. The mean error at $z^*$ is small; the distance from $Z$ to $z^*$ controls the remaining product. \Cref{upstat:section} bounds empirical regret and target error, and \Cref{sec:small-gap-weights} supplies the first-moment and distance bounds. \Cref{sec:bounded-proof} combines them to establish \eqref{eq:calibration-absorption} and completes the reach and work bounds.
\begin{samepage}
\section{Empirical scalar optimization with a selected weight}
\label{upstat:section}

Optimizing the weighted payoff $X_\tau+z\tau$ under the empirical distribution gives an inverse-linear regret bound under the true distribution, with a constant that depends on the sum of the individual means. The bound permits the same samples to determine both the coefficient $z$ and the empirical policy. For a fixed coefficient, the empirical optimal value also has upward bias of at most the same order.

\begin{theorem}\label{upstat:main}
Fix $0<z_-<z_+<\infty$ and a finite index set $A$ with independent distributions $P_i$ on $[0,1]$. Draw $k\ge1$ independent training samples per distribution, independently across variables and of the online values and arrival times. Let $\widehat P_i$ be their empirical distributions, let $\widehat\pi_z$ be the optimal empirical threshold policy of $X_\tau+z\tau$ for $z\in[z_-,z_+]$, and put $S=\sum_{i\in A}\E_P[V_i]$. There is $K<\infty$, depending only on $z_-,z_+$, for which the following holds. Let $Z\in[z_-,z_+]$ be any coefficient such that $Z$ and the training array are jointly independent of the online values and arrival times conditional on $P$. Then
\begin{equation}\label{upstat:selected}
 \E\left[
 v_{A}^{P}(1;1,Z)-X_{\tau_{\widehat\pi_Z}}-Z\tau_{\widehat\pi_Z}\right]
 \le \frac{K S(1+S)}k .
\end{equation}
For each fixed \(z\in[z_-,z_+]\),
\begin{equation}\label{upstat:value-mse}
 \E\bigl[(v_A^{\widehat P}(1;1,z)-v_A^P(1;1,z))^2\bigr]
 \le 4v_A^P(1;1,z)/k
\end{equation}
and
\begin{equation}\label{upstat:optimism}
 0\le \E[v_{A}^{\widehat P}(1;1,z)]-v_{A}^{P}(1;1,z)
 \le \frac{K S(1+S)}k .
\end{equation}
\end{theorem}
\end{samepage}

When a distribution is known, use it in place of its empirical distribution; that variable then contributes zero estimation error.

Fix a candidate value $x$ and the other arrival times. Where the true threshold decreases at speed at least $\kappa>0$ and its estimation error is at most $\delta$, the acceptance decisions can differ only when the true threshold is within $\delta$ of $x$. These times have total length $O(\delta/\kappa)$, and each disagreement costs at most $\delta$. Averaging over the candidate's uniform arrival time gives a local loss $O(\delta^2/\kappa)$; see \Cref{fig:threshold-loss}. At a fixed positive slope, errors of scale $k^{-1/2}$ thus suggest regret of order $k^{-1}$.
\begin{figure}[!bp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\normalsize,line cap=round,line join=round]
  \node at (3.3,4.3) {Thresholds};
  \fill[blue!18] (2.3,1.8) -- (4.7,1.8) -- (4.7,0.6) -- cycle;
  \draw[->,black!55,line width=0.45pt] (0.2,0) -- (6.2,0) node[right] {$t$};
  \draw[->,black!55,line width=0.45pt] (0.2,0) -- (0.2,3.9) node[above,text=black!60] {value};
  \draw[black!40,line width=0.45pt] (0.2,1.8) -- (6.1,1.8);
  \node[left] at (0.2,1.8) {$x$};
  \draw[line width=0.8pt] (0.7,2.6) -- (5.7,0.1) node[right,yshift=5pt] {True};
  \draw[line width=0.8pt,dashed,blue!45!black] (0.7,3.8) -- (5.7,1.3) node[right] {Estimate};
  \draw[densely dotted,black!45] (2.3,0) -- (2.3,1.8);
  \draw[densely dotted,black!45] (4.7,0) -- (4.7,1.8);
  \node[below] at (2.3,0) {$t_0$};
  \node[below] at (4.7,0) {$t_1$};
  \draw[<->,black!65,line width=0.45pt] (1.05,2.425) -- (1.05,3.625) node[midway,left] {$\delta$};
  \begin{scope}[xshift=7.9cm]
    \node at (3.3,4.3) {Rescaled loss};
    \fill[blue!4] (2.1,0) rectangle (4.5,2.4);
    \fill[blue!18] (2.1,0) -- (4.5,2.4) -- (4.5,0) -- cycle;
    \draw[black!45,line width=0.45pt] (2.1,0) rectangle (4.5,2.4);
    \draw[->,black!55,line width=0.45pt] (2.1,0) -- (5.7,0);
    \node[below] at (5.7,-0.12) {$\kappa(t-t_0)$};
    \draw[->,black!55,line width=0.45pt] (2.1,0) -- (2.1,3.0)
      node[left,text=black!60] {loss};
    \draw[blue!45!black,line width=0.8pt] (2.1,0) -- (4.5,2.4) -- (4.5,0);
    \node[text=blue!45!black] at (3.65,0.7) {$\delta^2/2$};
    \draw[densely dotted,black!45] (4.5,2.4) -- (4.9,2.4);
    \draw[<->,black!65,line width=0.45pt] (4.9,0) -- (4.9,2.4)
      node[midway,right] {$\delta$};
    \node[below left] at (2.1,0) {$0$};
    \draw[<->,black!65,line width=0.45pt] (2.1,-0.65) -- (4.5,-0.65)
      node[midway,below] {$\delta$};
  \end{scope}
\end{tikzpicture}
\caption{For parallel thresholds of slope $-\kappa$, the rescaled half-square gives time-integrated loss $\delta^2/(2\kappa)$.}
\label{fig:threshold-loss}
\end{figure}

\begin{proof}[Proof of \Cref{upstat:main}]
For a candidate of fixed value $x$, we bound the local Bellman loss averaged over the arrival clocks and training data by $K(1+S)x/k$. The factor $x$ lets us sum over candidates by their means, giving $KS(1+S)/k$. A uniform bound of order $1/k$ per candidate would sum to $O(|A|/k)$. For \eqref{upstat:selected} the loss comes from applying the empirical rule under the true distribution. For \eqref{upstat:optimism} we fix the coefficient and bound the loss from applying the true optimal rule under the empirical distribution.

To obtain the factor $x$, we bound the second moment of the continuation error in proportion to the true continuation value. The true Bellman equation bounds this error by sums of sample errors that are independent conditional on the arrival times. Near the threshold, the second moment controls the product of the disagreement interval's length and its cost per arrival. When the continuation value is much larger than $x$, the same moment bounds the probability of a large underestimate.

\subsection{Comparing true and empirical continuation values}

Fix a continuation state $(A,u)$ and its arrival clocks. Index the $N=|A|$ variables in arrival order, relabeling their marginals $P_i$ and $\widehat P_i$ accordingly. Write $A_i$ for the unseen variables just after arrival $i$ and $u_i$ for the remaining horizon. Define the sample errors $e_i(z)$ and their maximum absolute partial sum $M(z)$ by
\[
 f_i(x;z)=(x-v_{A_i}^P(u_i;1,z))_+,\qquad
 e_i(z)=(P_i-\widehat P_i)f_i(\cdot;z),\qquad
 M(z)=\max_{0\le j\le N}\left|\sum_{i\le j}e_i(z)\right|.
\]
The function $f_i$ is the acceptance excess above the true continuation threshold. These functions are fixed given the clocks. Conditional on the clocks, the sample contributions to the $e_i$ are independent and centered.

With the training data fixed, \eqref{eq:bellman-prefix-bound} gives
\begin{equation}\label{upstat:comparison}
 |v_A^P(u;1,z)-v_A^{\widehat P}(u;1,z)|
 \le \E_{\mathrm{clocks}}[M(z)].
\end{equation}

\subsection{Second moments along continuation paths}

Let $v=v_A^P(u;1,z)$ and $U(z)=\sum_i P_i f_i(\cdot;z)$. By \eqref{eq:waiting-premium},
\begin{equation}\label{upstat:premiummean}
 \E_{\mathrm{clocks}}[U(z)]=v-zu.
\end{equation}
Conditional on the clocks, the prefix sums are partial sums of independent centered variables. The sum of their variances is at most $U(z)/k$, since $0\le f_i\le1$. By Doob's maximal inequality~\cite[Section 4.4]{Durrett2019} and \eqref{upstat:premiummean},
\begin{equation}\label{upstat:localized}
 \E[M(z)^2]\le 4\E_{\mathrm{clocks}}[U(z)]/k\le 4v/k.
\end{equation}
In particular, \eqref{upstat:comparison} and Jensen's inequality bound the mean-square value error at a fixed state and coefficient by $4v/k$, proving \eqref{upstat:value-mse} at $u=1$.

For $z<z'$, the differences $f_i(\cdot;z)-f_i(\cdot;z')$ lie in $[0,u(z'-z)]$, since the continuation value is nondecreasing and $u_i$-Lipschitz in the coefficient. Their $P_i$-expectations sum to $U(z)-U(z')$. The same conditional variance bound and maximal inequality therefore give an $L^2$ bound of $2\sqrt{u(z'-z)\E_{\mathrm{clocks}}[U(z)-U(z')]/k}$ on the maximum difference of the prefix sums.

On an ordered grid, use Minkowski's inequality to add the successive $L^2$ bounds. Cauchy--Schwarz bounds their sum by $2\sqrt{u(z_+-z_-)\E_{\mathrm{clocks}}[U(z_-)]/k}$, since both the coefficient increments and the decreases in $U$ telescope. Adding the norm at $z_-$ from \eqref{upstat:localized} and taking dense grids by continuity gives $\E[\sup_z M(z)^2]\le K\E_{\mathrm{clocks}}[U(z_-)]/k$. This is at most $Ka/k$ if $v_A^P(u;1,z_+)\le a$.

At a later time, a prefix sum starting from the remaining variables is the difference of two prefixes of the original path, so its absolute value is at most $2M(z)$. Conditional on the training data and clocks seen so far, \eqref{upstat:comparison} therefore bounds the later value error by twice the conditional expectation of $\sup_z M(z)$ over the remaining clocks. Apply Doob's inequality to these conditional expectations on a countable dense set of times. For every coefficient the two continuation values are right-continuous along the clock path, so the resulting bound holds at every later time. Let $E_a$ be this nonnegative bound, uniform over later times and $z\in[z_-,z_+]$, from an initial true state with $v_A^P(u;1,z_+)\le a$. It satisfies
\begin{equation}\label{upstat:suffix}
 \E[E_a^2\mid\text{initial true state}]\le Ka/k.
\end{equation}
The initial state may be entered at a stopping time for the history of revealed clocks alone. At a deterministic time, the unseen clocks are conditionally independent uniforms on the remaining interval. The same holds at the entrance time by rounding it up to dyadic times and taking limits: the unseen set eventually agrees with the entrance set because there are finitely many clocks. The training data are independent of this clock history. Thus \eqref{upstat:suffix} applies conditional on the entrance history, averaging over the training data.

\subsection{Integrating the losses}

Fix a candidate variable and temporarily exclude it while following the other arrival times without stopping. Its independent uniform arrival time is the variable of integration; the other variables determine the continuation threshold it faces. Let $A_t$ be their unseen variable set, $u_t=1-t$, and $s_t=\sum_{j\in A_t}\E_P[V_j]$. Let \(\sigma_a\) be the first time with \(v_{A_t}^{P}(u_t;1,z_+)\le a\), and put \(B_a=s_{\sigma_a}+u_{\sigma_a}\). Since $v_{A_t}^P(u_t;1,z_+)\ge z_+u_t$, we have $\sigma_a\ge(1-a/z_+)_+$. Both $s_t$ and $u_t$ decrease with $t$. At the deterministic time $(1-a/z_+)_+$, the mean of $s_t$ is $u_t$ times the sum of the means of the other variables. Hence
\begin{equation}\label{upstat:entrance}
 \E[B_a]\le a(1+S)/z_+.
\end{equation}
The entrance uses true distributions and arrival times, so $B_a$ is measurable there and can multiply the conditional bounds in \eqref{upstat:suffix}. Both the remaining first moment and the remaining time are therefore small on average when the continuation value first becomes small.

Fix a candidate value $x$ and its path of the other arrivals. For a coefficient $z$, put $v_z(t)=v_{A_t}^{P}(u_t;1,z)$ and $v_z^{\widehat P}(t)=v_{A_t}^{\widehat P}(u_t;1,z)$. On a disagreement, the true loss of the empirical rule is $|x-v_z(t)|$ and the empirical loss of the true rule is $|x-v_z^{\widehat P}(t)|$. Both are at most $|v_z(t)-v_z^{\widehat P}(t)|$. We discard reach factors since they are at most one. Both thresholds are at least $z_-u_t$, so disagreements have zero loss at $x=0$ and otherwise can occur only in the last $x/z_-$ units of time.

For $x>0$, set $a=2z_+x/z_-$. At or after $\sigma_a$, a disagreement costs at most $E_a$. If $E_a<x/2$, disagreement requires $v_z(t)\in[x-E_a,x+E_a]$. On this interval \eqref{eq:relative-horizon-slope} bounds the magnitude of the time slope below by $x/(KB_a)$. The downward jumps when variables arrive only shorten the time spent in the interval. Thus the integral of either loss is at most $KB_aE_a^2/x$. If $E_a\ge x/2$, the same bound follows by multiplying $E_a$ by the remaining horizon, at most $B_a$. Averaging with \eqref{upstat:suffix} and \eqref{upstat:entrance} bounds the loss after entrance by $K(1+S)x/k$.

Before $\sigma_a$, fix a time and the other clocks. Comparing the payoffs of each policy at $z_-$ and $z_+$ gives $v_{z_-}(t)\ge (z_-/z_+)v_{z_+}(t)>2x$. Thus the true rule rejects at every coefficient, and the empirical rule can accept only if $v_{z_-}^{\widehat P}(t)\le x$ by monotonicity in the coefficient. This requires an underestimate of at least half the true continuation $v_{z_-}(t)$. The state is fixed independently of the training sample. The fixed-state second moment and Chebyshev's inequality bound this probability by $K/[k v_{z_-}(t)]$. On disagreement both losses are at most $v_{z_+}(t)\le(z_+/z_-)v_{z_-}(t)$. The expected loss per unit of time is therefore at most $K/k$. Integrating over the last $x/z_-$ units gives an expected integral at most $Kx/k$ before entrance.

Integrating the bounds for all regions against \(P_i\) and summing over candidates proves \eqref{upstat:selected}. The error envelopes depend only on the other variables' training data. Their uniformity in the scalar therefore permits the candidate's data to influence \(Z\) without changing the bound used to integrate its value.

Fix \(z\) independently of the training sample and let \(\pi_P\) be a true optimal policy. This policy is then fixed when the empirical distributions are drawn, so evaluating it under their product is unbiased: \(\E[\E_{\widehat P}[X_{\tau_{\pi_P}}+z\tau_{\pi_P}]]=\E_P[X_{\tau_{\pi_P}}+z\tau_{\pi_P}]=V(P;1,z)\). This identifies expected upward bias with the expected empirical regret of \(\pi_P\), which is nonnegative.

Bound empirical reach probabilities by one in that regret identity, and apply the preceding bounds from integration over arrival times to the empirical action loss. Each bound depends only on the candidate value and the other variables' training data. Averaging over the candidate's samples therefore replaces its empirical distribution by \(P_i\); integrating and summing proves \eqref{upstat:optimism}.
\end{proof}
\section{Scalar gaps and the bounded guarantee}
\label{sec:small-gap-weights}

The reward comparison uses the scalar gap twice. A small gap bounds the sum of the means, which controls empirical regret. When that sum is bounded, two weights with small gaps must be close, which controls the coefficient multiplying the calibration error. \Cref{sec:bounded-proof} uses these two facts to prove \eqref{eq:calibration-absorption} and complete \Cref{upbayes:theorem}.

\subsection{Bounding the sum of the means}
\label{upmom:section}

The empirical regret bound in \Cref{upstat:main} grows with the total first moment $S$. Bounded values and a bounded expected maximum do not control $S$. For example, $V_i\equiv1$ gives $\E[X^*]=1$ and $S=n$. A small scalar gap imposes a stronger restriction.

\begin{theorem}\label{upmom:theorem}
Fix $0<\delta\le1/2$. There are $\eta>0$ and $S_*<\infty$, depending only on $\cps,\delta$, such that every finite independent instance on $[0,1]$ with $w+c=1$, $w,c\ge\delta$ and $\ell=1+L(P)$ satisfies $S(P)\le S_*$ whenever
\begin{equation}\label{upmom:smallgap}
 F_P(w)\le\eta/\ell.
\end{equation}
\end{theorem}

\begin{proof}
We shift positive values down, with a larger shift outside the top ranks. When the optimal policy for the shifted instance runs on the original values, each selection recovers its shift. The original scalar gap limits how much it can recover. This bounds both its total probability of selection and its probability of selecting outside the top ranks.

Write $F=F_P(w)$, $S=S(P)$ and $L=L(P)$. Put $\rho=(1-\cps)/2$ and $a=\delta\rho^2/16$. Choose $B$ with $e^{-B}\le a\rho/4$. Use \Cref{lem:top-rank-set} with $d=0$ and this fixed $B$ to choose the top segment $E$. Put $h=1/\ell$ and $\eta=\delta a\rho/4$. Since $w\ge\delta$, \eqref{upmom:smallgap} implies
\[
 d_h:=F/(wh)\le a\rho/4.
\]
The tail probability and the gap error are both at most $a\rho/4$.

Subtract $ah$ from values in $E$ and $h$ from values outside $E$, clipping at zero. Write $\pi_h$ for the optimal threshold policy on the shifted product. Let $p$ be its probability of selecting a value and $p_{E^c}$ the probability of selecting an original pair outside $E$. Its expected shift contribution is $h[ap+(1-a)p_{E^c}]$. The original prophet selects a positive value outside $E$ with probability at most $e^{-B}$. The comparison \eqref{eq:shift-comparison} gives
\begin{equation}\label{upmom:selection-set}
 ap+(1-a)p_{E^c}\le\cps[a+(1-a)e^{-B}]+d_h.
\end{equation}

\paragraph{Selection under the shifted distribution.}
By \eqref{upmom:selection-set}, $p\le\cps+\rho/2$, so $\pi_h$ selects nothing with probability at least $\rho$.

Fix a candidate with shifted value $y>0$ and remaining horizon $u\le\delta\rho y/[2(1+S)]$. In the run that keeps this candidate pending, the stopping time is independent of its clock and value and is at least the stopping time in the ordinary run by threshold monotonicity. Thus the probability of reaching the candidate, conditional on its arrival time and value, is at least the probability $\rho$ of selecting nothing in the ordinary run. If $s_u$ is the sum of the shifted means of the other unseen variables, the continuation is at most $ws_u+cu$. We have $cu\le wy/2$ and $\E[s_u]\le uS$, so
\[
 \Pp(s_u>y/2)\le2uS/y\le\rho/2.
\]
The candidate is therefore reached and accepted with probability at least $\rho/2$ at each such horizon. Integrating over its clock gives selection probability at least $\delta\rho^2 y/[4(1+S)]=4ay/(1+S)$. An original value $x\ge2h$ outside $E$ has shifted value at least $x/2$, so
\begin{equation}\label{upmom:selection}
 \sum_i \E_P[V_i\1_{\{V_i\ge2h,\ (V_i,i)\notin E\}}]\le\frac{1+S}{2a}p_{E^c}.
\end{equation}

\paragraph{Bounding the first moment.}
Selecting outside $E$ implies selection, so $p_{E^c}\le p$. By \eqref{upmom:selection-set},
\[
 p_{E^c}\le ap+(1-a)p_{E^c}\le a(\cps+\rho/2)\le a.
\]
Values below $2h$ contribute at most $2hL\le2$, and pairs in $E$ contribute at most $B+1$. By \eqref{upmom:selection},
\[
 S\le B+3+\frac{1+S}{2}.
\]
Rearranging bounds $S$ by a constant depending only on $\cps,\delta$.
\end{proof}
\subsection{A quadratic comparison under likelihood tilts}
\label{upfish:section}

A tilt changes both the payoff of a fixed policy and the policy that attains the optimal value. The fixed-policy expansion comes from the product likelihood. We bound the additional payoff from reoptimizing by controlling how far the acceptance thresholds move.

\begin{theorem}\label{upfish:curvature}
Fix a cap $H$ and compact positive ranges for $w,c$. Let $P$ be a finite product distribution on $[0,H]^n$, let $\pi_0$ be its optimal threshold policy at weights $(w,c)$, and put $S=S(P)$. For centered scores $h_i$ with $|h_i|\le1$, tilt the marginals by $P_i^t=(1+th_i)P_i$ for $|t|\le1/4$. There is $K<\infty$, depending only on the cap and the coefficient ranges, such that
\begin{equation}\label{upfish:linebound}
 0\le V(P^t;w,c)-\E_{P^t}[wX_{\tau_{\pi_0}}+c\tau_{\pi_0}]
 \le KS(1+S)t^2.
\end{equation}
\end{theorem}

\begin{proof}
At each arrival put $f_i(x)=(wx-v_{\rm child})_+$ using the base continuation. Under the tilt, $|(P_i-P_i^t)f_i|\le |t|P_i f_i$. Bound each prefix by the sum over all arrivals in \eqref{eq:bellman-prefix-bound}, and use \eqref{eq:waiting-premium} to obtain
\[
 |v_A^{P^t}(u;w,c)-v_A^P(u;w,c)|
 \le |t|\E_{\mathrm{clocks}}\left[\sum_{i\in A}P_i f_i\right]
 = |t|\bigl(v_A^P(u;w,c)-cu\bigr).
\]
Fix a candidate value $x>0$ and the other clocks. If the base and tilted decisions differ, $wx$ lies between their thresholds, so the base continuation is within $O(|t|x)$ of $wx$ and is at least $wx/(1+|t|)$. The tilted Bellman loss is also $O(|t|x)$. By \eqref{eq:relative-horizon-slope} the base continuation decreases through this band at speed at least a constant times $x/(1+S)$. Downward jumps when other variables arrive only shorten the time in the band, so its length is $O((1+S)|t|)$.

By \eqref{eq:bellman-comparison} under $P^t$, the regret is the expected sum of the tilted Bellman losses at reached arrivals. Dropping the reach indicators and integrating each candidate's uniform clock bounds the contribution at value $x$ by $K(1+S)t^2x$. Zero candidates cause no disagreement. Summing over the candidates gives \eqref{upfish:linebound}, since $\sum_i \E_{P^t}[V_i]\le5S/4$.
\end{proof}
\subsection{A quadratic bound on the distance between weights}
\label{updual:section}

Convexity alone permits a nonnegative function to vanish on an interval. For the scalar gap, the next theorem shows that two weights with gaps at most $s\ge0$ are within $O(\sqrt{s})$ of each other, uniformly over the stated family of instances. In \Cref{sec:bounded-proof}, this proximity controls the correlation between a selected weight and its calibration error. We compare two weights by perturbing the distribution so that the expected duration of a fixed base-optimal policy changes, then use the quadratic comparison from \Cref{upfish:curvature}.

\begin{theorem}
\label{updual:modulus}
Fix \(H,S_0,\mu_{\min}>0\) and a compact interval \(\Lambda\subset(0,1)\). For some \(K<\infty\) depending only on these parameters and \(\cps\), every finite independent instance on \([0,H]\) with \(S(P)\le S_0\) and \(\E_{P}[X^*]\ge\mu_{\min}\) satisfies
\begin{equation}\label{updual:diameter}
 |\lambda-\nu|^2\le K\{F_P(\lambda)+F_P(\nu)\},
 \qquad \lambda,\nu\in \Lambda.
\end{equation}
\end{theorem}

\begin{proof}
We use reward coefficient one at both endpoints. Opposite tilts then cancel the first-order reward response of a midpoint policy, leaving its duration response times the difference of the duration coefficients.

Let $z_1<z_2$ correspond to two weights $\lambda_j=(1+z_j)^{-1}$ in $\Lambda$. Put $s=\sum_{j=1}^2(1+z_j)F_P(\lambda_j)$, the sum of their gaps at weights $(1,z_j)$. Since $1+z_j$ is bounded on $\Lambda$ and $|\lambda_1-\lambda_2|\le1$, it suffices to consider $s\le\min(2d_0,1/16)$. Here $d_0$ comes from \Cref{lem:nonzero} with $\mu=\mu_{\min}$ and $\alpha=\min(\min \Lambda,1-\max \Lambda)$.

Let $\pi$ be the optimal threshold policy at the midpoint duration coefficient $\bar z=(z_1+z_2)/2$. The optimal payoff is convex in $z$ and the benchmark is affine, so the gap at $(1,\bar z)$ is at most $s/2$. Its normalized gap is also at most $s/2$. Thus \Cref{lem:nonzero} supplies scores $h_i$ with bounded total variance and duration response $B=\E_P[\tau_\pi\sum_i h_i(V_i)]\ge b_0$. Use their product tilts $P^t$.

At either endpoint, evaluate its base optimizer under both $P^t$ and $P^{-t}$. The sum of its two benchmark excesses has no linear term in $t$ by \eqref{eq:fixed-payoff-tilt}. Reoptimization adds at most $KS(1+S)t^2$ on each side by \Cref{upfish:curvature}. The two optimal gaps at $(1,z_j)$ therefore sum to at most $2(1+z_j)F_P(\lambda_j)+Kt^2$. Each is nonnegative, so the same bound holds for either one.

Let $G(z,t)$ be the midpoint policy's benchmark excess at $(1,z)$ under $P^t$. At $t=0$, $G(z_1,0)+G(z_2,0)=2G(\bar z,0)\ge0$ by midpoint optimality and affinity in $z$. In $G(z_2,t)+G(z_1,-t)$, the first-order reward terms cancel, while the duration terms give $t(z_2-z_1)B$. Using the fixed-policy expansion for the lower bound and the optimal gaps for the upper bound gives
\[
 t(z_2-z_1)B-Kt^2\le G(z_2,t)+G(z_1,-t)\le 2s+Kt^2,
 \qquad 0<t\le1/4.
\]
Take $t=\sqrt s$ if $s>0$ and let $t\downarrow0$ if $s=0$. Since $B\ge b_0$ and $|\lambda_1-\lambda_2|\le z_2-z_1$, this proves \eqref{updual:diameter}.
\end{proof}
\subsection{Completing the bounded guarantee}
\label{sec:bounded-proof}

The reward comparison in \Cref{sec:reward-comparison} reduces the proof to \eqref{eq:calibration-absorption}. We first prove that estimate, using the small-gap bounds to control the product of the selected coefficient and its error. The validation rank then gives reach, and the planner bound gives polynomial work.

\begin{proof}[Proof of \Cref{upbayes:theorem}]
The class is empty at $m=1$, so take $m\ge2$. Use the learner in \Cref{con:calibrated-learner}, with the errors $r,e_T,e_\rho$ and selected weight $\lambda=(1+Z)^{-1}$ from \Cref{sec:upper-calibration}. Let $S_*$ and $\eta$ be the constants of \Cref{upmom:theorem} for $\Lambda$.

First suppose $S\le S_*$. The ratio-minimizing coefficient $z^*$ satisfies
\[
 F_P((1+z^*)^{-1})\le\Gamma_{\Lambda}(P)-\cps
 \le F_P(\lambda)/\mu_{\min}.
\]
Indeed, the normalized denominator $\lambda\E_P[X^*]+1-\lambda$ lies between $\mu_{\min}$ and $1$. Thus \Cref{updual:modulus} and the Lipschitz change from normalized weights to duration coefficients give $(Z-z^*)^2\le KF_P(\lambda)$. Splitting at $z^*$ and applying Young's inequality yields
\[
 Z(e_T+e_\rho)\le z^*(e_T+e_\rho)+\frac{\mu_{\min}}8F_P(\lambda)+K(e_T+e_\rho)^2.
\]
The signed means in \eqref{eq:calibration-moments} and \eqref{eq:calibration-target-error} bound the expected first term by $K/m$. Their second-moment bounds give $\E[(e_T+e_\rho)^2]\le K/m$, and \eqref{eq:calibration-selected-regret} bounds $\E[r]$ by $K/m$. These estimates prove \eqref{eq:calibration-absorption} in this case.

If $S>S_*$, then $F_P(\lambda)>\eta/(1+L)$ by \Cref{upmom:theorem}. The bounded coefficient interval therefore gives $(Z-z^*)^2\le K(1+L)F_P(\lambda)$. The same split and Young's inequality, with the same allowance $\mu_{\min}F_P(\lambda)/8$, now give
\[
 \E[r+Z(e_T+e_\rho)]
 \le\frac{\mu_{\min}}8\E[F_P(\lambda)]+K\frac{(1+L)^2}{m},
\]
since $S\le L$. For sufficiently large $m$, the bound $L\le2\log m$ makes the last term at most $\mu_{\min}\eta/[8(1+L)]$, hence at most $\mu_{\min}\E[F_P(\lambda)]/8$. For the finitely many smaller $m\ge2$, the same bound on $L$ makes the last term at most $K'/m$. This proves \eqref{eq:calibration-absorption} for all $m$. Taking expectations in \eqref{eq:calibration-master} now gives
\[
 \E[X_\tau]-\cps\E_P[X^*]
 \ge\frac{\mu_{\min}}4\E[F_P(\lambda)]-\frac Km
 \ge-\frac Km,
\]
where the timestamp error is $O(m^{-2})$.

For reach, the last policy in the numerical family satisfies
\[
 X_{\tau_{\widetilde\pi_J}}\ge z_+(1-\widehat\tau_{\widetilde\pi_J})
 \quad\text{pathwise},\qquad
 \E[\widehat\tau_{\widetilde\pi_J}\mid\mathcal T]
 \ge1-\E_P[X^*]/z_+\ge15/16.
\]
The first inequality uses the threshold floor, and the second uses reward at most the realized maximum. If the selected index is $J+1$, the reported-duration shortfall $\widetilde T-t_J$ is at most $1/16$. In this case $e_T=\widetilde T-\widehat\rho\ge3/16$, so the shortfall is at most $2e_T^2$. For index $0$ there is no shortfall, and for $1\le j\le J$ it is at most $K/m$ by the adjacent-policy bound. Since $\tau\ge\widehat\tau$, \eqref{eq:calibration-target-lower}, \eqref{eq:calibration-moments} and \eqref{eq:calibration-reach-transfer} give
\[
 q_i\ge\E[\widehat\tau]-6/m
 \ge\E[\widehat\rho]+\E[e_T]-K/m
 \ge\cps-K/m
\]
for every $i$.

The output policy prescribes rejecting zero and accepting every reached cap. The learner uses exactly $2m$ samples per distribution. There are $O(m)$ target queries and at most $n(J+1)$ continuation calls on each of $m$ validation trajectories and on the online trajectory, hence $O(nm^2)$ calls in total. Every invoked empirical distribution has $L(Q)\le\bar L=O(\log m)$, all inverse accuracies are polynomial in $m$, and logarithmic inverse failure probabilities are $O(\log n+\log m)$. The hard work bound in \Cref{thm:scalar-planner} is therefore polynomial in $n,m$ on every outcome. Sorting the validation indices and computing the empirical CDFs also take polynomial time. \Cref{app:finite-bit} proves the rational-input implementation with the same statistical order.
\end{proof}
\section{Computing the scalar policies}
\label{sec:upper-planner}

The calibrated learner queries continuation values at the states it encounters. Computing each value by enumerating all remaining subsets would take exponential time. We instead write the value as an expectation over smaller states and approximate that expectation recursively. A multiplicative weight makes this recursion contract by a fixed factor. Its size depends on the sum of the positive probabilities, which the learner bounds before making a query.

The proof of \Cref{thm:scalar-planner} has two steps. \Cref{sec:planner-recursion} rewrites the continuation value as a contracting recursion, and \Cref{sec:planner-estimator} proves the estimator's accuracy and arithmetic work bound. \Cref{app:finite-bit} supplies the bit-complexity bound.

\subsection{An all-arrivals recursion and a weighted contraction}
\label{sec:planner-recursion}

Fix the empirical distribution $Q$. Write
\[
 p_i=Q_i(V_i>0),\qquad
 g_i(y)=\E_{Q_i}\bigl[(V_i-y)_+\mid V_i>0\bigr].
\]
We omit empirically zero variables from continuation computations. Their clocks can be simulated independently, and any acceptance of a simulated zero can be replaced by waiting to the end. Conversely, a policy can ignore the zero arrivals. The online phase still tests a positive value from such an identity against the continuation threshold. Thus every active identity has $p_i>0$. For an empty active set, $v_\varnothing^Q(u;1,z)=zu$, which is computed directly. Each $g_i$ takes values in $[0,1]$ on nonnegative arguments and is one-Lipschitz. Its empirical average costs polynomial time.

Expanding the Bellman recursion through all arrivals gives the waiting payoff plus the expected excess above each future continuation value. In the next identity, for each $i,s$, the subset $B$ includes each identity in $A\setminus\{i\}$ independently with probability $s$:
\begin{equation}\label{alg:all-arrivals}
 v_A^Q(u;1,z)=zu+
 \sum_{i\in A}p_i\int_0^1
 \E_{B\sim\operatorname{Bern}(s)^{A\setminus\{i\}}}
       \bigl[g_i(v_B^Q(us;1,z))\bigr]\,ds.
\end{equation}
In \eqref{eq:waiting-premium}, the excess vanishes on a zero observation, so its marginal expectation is $p_i g_i$ evaluated at the continuation threshold. The remaining-time fraction $s$ at a given identity is uniform. Conditional on $s$, every other identity remains unseen independently with probability $s$. Integrating over $s$ gives \eqref{alg:all-arrivals}. At $u=0$, continuity in the duration coefficient gives the reward-only identity.

Errors in child values can add up in the unweighted recursion. Define a product weight and the corresponding weighted value by
\[
 \beta_A=\prod_{i\in A}(1+4p_i),\qquad
 \bar v_A(u;z)=v_A^Q(u;1,z)/\beta_A,
\]
with $\beta_\varnothing=1$. The resulting recursion uses a random transition $Y$ that is either a triple $(i,s,B)$ or a null outcome $\bot$. For a triple, set $f_Y(y)=g_i(\beta_B y_+)/\beta_B$ and $x_Y=(B,us,z)$. For the null outcome, set $f_\bot=0$ and use the empty state at horizon zero as its child. The positive part extends $f_Y$ to negative estimates while leaving its value at nonnegative arguments unchanged. Every $f_Y$ is one-Lipschitz and takes values in $[0,1]$.

\begin{lemma}\label{lem:planner-sampler}
For every active set $A$, one can sample a transition $Y$ from a probability distribution $K_A$ with $O(|A|)$ random draws and arithmetic operations. Its null outcome has probability $1/\beta_A$. For $B\subseteq A\setminus\{i\}$, its density for a triple is
\[
 K_A(i,ds,B)=\frac{4p_i\beta_B}{\beta_A}
             s^{|B|}(1-s)^{|A|-1-|B|}\,ds.
\]
\end{lemma}
\begin{proof}
Include each $j\in A$ in a set $D$ independently with probability $4p_j/(1+4p_j)$, and draw independent uniform keys $R_j$ for all $j\in A$. If $D$ is empty, return $\bot$. Otherwise let $i$ have the largest key in $D$, put $s=R_i$, and let $B$ contain all other identities with keys smaller than $s$. Break ties by index.

The empty set has probability $1/\beta_A$. For a triple $(i,s,B)$, identity $i$ must be in $D$ with key $s$. Each $j\in B$ has key below $s$ and can belong to $D$ or its complement. Each $j\in A\setminus(B\cup\{i\})$ has key above $s$ and must be outside $D$. The density is therefore
\[
 \frac{4p_i}{1+4p_i}\,
 s^{|B|}\prod_{j\in A\setminus(B\cup\{i\})}\frac{1-s}{1+4p_j},
\]
which is the stated expression.
\end{proof}

Dividing \eqref{alg:all-arrivals} by $\beta_A$ and using this density gives
\begin{equation}\label{alg:weighted-recursion}
 \bar v_A(u;z)=\frac{zu}{\beta_A}+\frac14
       \E_{Y\sim K_A}\bigl[f_Y(\bar v(x_Y))\bigr],
\end{equation}
where $\bar v(x_Y)$ is the weighted value at the child state. The null outcome contributes zero. The right side contracts in the supremum norm by at most $1/4$. Its solution lies in $[0,5]$, since $v_A^Q(u;1,z)\le1+z\le5$, and
\begin{equation}\label{alg:weight-size}
 1\le\beta_A\le e^{4L(Q)}.
\end{equation}
Thus the weight that produces a constant contraction costs only an exponential factor in $L(Q)$.

\subsection{Multilevel approximation}
\label{sec:planner-estimator}

A direct nested Monte Carlo computation would repeatedly pay for accurate child values. We use a recursive multilevel Monte Carlo estimator~\cite{Giles2015,BJKK2025}. Each level averages independent estimates from the preceding level and adds a paired correction. The average reduces variance, and the correction advances the Bellman update in expectation.

Write $x=(A,u,z)$ for a query state and $\bar v(x)=\bar v_A(u;z)$. Each transition $Y$ is drawn from $K_A$ with child state $x_Y$. Start with the weighted payoff of waiting, $W_0(x)=zu/\beta_A$, and set
\begin{equation*}
 W_1(x)=\frac{zu}{\beta_A}+\frac1{24}\sum_{j=1}^{6}f_{Y_j}(W_0(x_{Y_j})).
\end{equation*}
For integer recursion levels $r\ge2$, use
\begin{equation*}
\begin{aligned}
 W_r(x)&=\frac16\sum_{j=1}^{6}W_{r-1}^{(j)}(x)\\
 &\quad+\frac1{24}\sum_{j=1}^{6}
   \bigl[f_{Y_j}(W_{r-1}^{(j,+)}(x_{Y_j}))
        -f_{Y_j}(W_{r-2}^{(j,-)}(x_{Y_j}))\bigr].
\end{aligned}
\end{equation*}
The summands in both averages are mutually independent. Within a difference, the two estimates use the same transition and independent recursive draws conditional on that transition. A null transition contributes zero without a recursive call. An empty state returns $zu$ exactly at every level.

The analysis uses the same transition distribution in the estimator and the recursion. It also applies to the rounded transitions of \Cref{app:finite-bit}, with the rounded solution in place of $\bar v$. For the fixed empirical instance, define the worst-case mean-square error by
\[
 e_r^2=\sup_{A,u,z}\E\bigl[|W_r(A,u,z)-\bar v_A(u;z)|^2\bigr].
\]
In expectation the negative correction cancels the transition term from the preceding level. By induction from level one,
\[
 \E[W_r(x)]
       =\frac{zu}{\beta_A}+\frac14\E\bigl[f_Y(W_{r-1}(x_Y))\bigr].
\]
Comparison with \eqref{alg:weighted-recursion} and the Lipschitz bound give squared bias at most $e_{r-1}^2/16$. For $r\ge2$, the first average has variance at most $e_{r-1}^2/6$. In a paired difference, subtract and add $f_Y(\bar v(x_Y))$ to bound its second moment by $2(e_{r-1}^2+e_{r-2}^2)$. The variance of the correction is therefore at most $(e_{r-1}^2+e_{r-2}^2)/48$. With six copies, the leading coefficient is $1/16+1/6+1/48=1/4$. Thus
\begin{equation}\label{alg:mlmc-mse}
 e_r^2\le\frac14e_{r-1}^2+\frac1{48}e_{r-2}^2.
\end{equation}
The correction to waiting in \eqref{alg:weighted-recursion} is at most $1/4$, so $e_0^2\le1/16$. At level one, $e_1^2\le e_0^2/16+1/96\le1/48$. Since $3/4+9/48=15/16<1$, induction in \eqref{alg:mlmc-mse} gives
\begin{equation}\label{alg:mlmc-rate}
 e_r^2\le3^{-r}/16.
\end{equation}

Count calls and transitions in the tree before omitting any null transitions or empty-state calls. This count is at most $N_0=1$ and $N_1=13$ at the first two levels. At level $r\ge2$, there are six transitions, twelve calls at level $r-1$, and six at level $r-2$. Thus $N_r=7+12N_{r-1}+6N_{r-2}$ bounds the total count. Since $7+12\cdot13+6=13^2$, induction gives $N_r\le13^r$. The work per call or transition is polynomial in $n,m$.

Choose the smallest $r$ for which $3^{-r}\le h^2/(4\beta_A^2)$. By \eqref{alg:mlmc-rate}, the estimator $\beta_AW_r$ has mean-square error at most $h^2/64$. Since $3^r=O((\beta_A/h)^2)$ and $13^2<3^5$, its work is
\[
 \operatorname{poly}(n,m)\,O\bigl((\beta_A/h)^5\bigr).
\]
Its error exceeds $h$ with probability at most $1/64$. Take the median of an odd number $N_{\rm med}=O(\log(1/p))$ of independent copies. If the median is inaccurate, at least half the copies are inaccurate; the union bound over their subsets gives probability at most $2^{N_{\rm med}}(1/64)^{N_{\rm med}/2}\le4^{-N_{\rm med}}$. Choose $N_{\rm med}$ to make this at most $p$. Final clipping to $[0,5]$ can only improve the error. Together with \eqref{alg:weight-size}, these estimates prove \eqref{alg:planner-work}.
\section{A linear sample budget at a fixed horizon}
\label{sec:fixed-upper}

For fixed $n$, one can do slightly better than the universal ratio.
At a time $s$ early in the process, count how many variables remain unseen.
When more remain, the learner is more likely to raise its acceptance
thresholds for the rest of the process. Each variable thus helps prolong the search
while it is still unseen. We use this gain to reduce the target duration
in \Cref{con:calibrated-learner} by order $1/n$, leaving more reward
while still meeting every reach requirement.

\begin{theorem}\label{thm:fixed-upper}
There are absolute constants $a,A>0$ such that for all sufficiently
large $n$ a randomized learner using at most $An$ samples per
distribution achieves competitive ratio at least $\cps+a/n$.
Its work is polynomial in $n$ in the sampling and real-arithmetic model.
\end{theorem}

We first show that a small change of coefficient affects stopping
decisions even after time $s$. The count then yields a simultaneous gain
in reach. We finish the proof by quantifying the effect on calibration
and applying the reduction of \Cref{upouter:section}.

\subsection{Sensitivity after an initial interval}
We work on the bounded class of \Cref{upbayes:theorem}, with $\mu=\mu_{\min}$.
Use the interval $I=[z_-,z_+]$ of \Cref{con:calibrated-learner}, where
$z_+=1/4$. In both fixed-horizon arguments we use reward coefficient one and write
\[
 G_P(z)=V(P;1,z)-\cps(\E_P[X^*]+z)=(1+z)F_P((1+z)^{-1}),
 \qquad v_A(u;z)=v_A^P(u;1,z).
\]
On a compact positive interval the two gap conventions differ by a
bounded factor. Let $S_*$ be the bound from \Cref{upmom:theorem} for
the normalized weights corresponding to $I$.

\begin{lemma}\label{lem:late-duration-response}
Fix $0<z_-<z_+=1/4$, $\mu>0$ and $S_*<\infty$.
Suppose that $P$ is a product distribution on $[0,1]^n$ with
$\mu\le\E_P[X^*]\le1/64$ and $S(P)\le S_*$.
There are constants $s\in(0,1/4)$, $\kappa,c_0>0$ and
$0<d_0\le z_-/2$, depending only on these fixed parameters, with
the following property. For $z\in[z_-,z_+]$ and $0<d\le d_0$, let
$T_-$ and $T_+$ be the stopping times of the optimal threshold rules
at coefficients $z-d$ and $z+d$ on the same online trajectory. If
$G_P(z)\le\kappa d^2$, then
\[
 \E_P\!\left[(T_+-T_-)\1_{\{T_->2s\}}\right]\ge c_0d .
\]
\end{lemma}

\begin{proof}
Write $G=G_P$. \Cref{updual:modulus}, applied on the enlarged coefficient interval
$[z_-/2,2z_+]$, gives $G(z+d)+G(z-d)\ge a d^2$ for some $a>0$.
Indeed, the normalized weights $(1+z\pm d)^{-1}$ differ by at least
a constant times $d$. By convexity and the duration derivative formula,
\[
 \E_P[T_+-T_-]=G'(z+d)-G'(z-d)
 \ge \frac{G(z+d)+G(z-d)-2G(z)}{d}\ge ad/2
\]
when $\kappa\le a/4$. The two rules are ordered pathwise. To show that
most of this difference occurs after an initial interval, we first
bound the probability mass near the initial acceptance thresholds.

Put $b_i=v_{[n]\setminus\{i\}}(1;z)$ and, for $0<h<z_-/4$, let
$E_i=\{V_i\ge b_i-h\}$, $p_i=\Pr_P(E_i)$ and $A=\sum_i p_i$.
Since $b_i\ge z_-$, we have $A\le 2S_*/z_-$. We claim that $A$ can
be made arbitrarily small by first taking $h$ small and then requiring
$G(z)$ sufficiently small.

Subtract $h$ on each event $E_i$ and let $\pi$ be the optimal
threshold rule for the shifted variables, run on the original data
by applying this transformation. Write $T=\E_P[\tau_\pi]$ and let
$q_i$ be its reach probabilities. The shifted optimal value falls by
at most $h$: the original rule can be simulated by sampling the
original observation conditionally on each displayed value. Hence
$\pi$ has regret at most $h$ on $P$. Outcome stability and the
nonnegative gap with bounded curvature give
\[
 T\ge \cps-K\bigl(\sqrt h+\sqrt{G(z)}\bigr).
\]
Indeed, the true optimizer has mean duration $\cps+G'(z)$, and
$|G'(z)|\le K\sqrt{G(z)}$ for small gaps by evaluating the quadratic
upper bound at $z\pm\sqrt{G(z)}$ and using nonnegativity.
At gap zero the derivative vanishes.

For every subset of unseen identities and every coefficient in the
enlarged interval, the continuation has horizon derivative bounded
below by a constant $\gamma>0$ on $[1/2,1]$. This follows from the
slope bound in \eqref{eq:relative-horizon-slope}, using $v_A(u;z')\ge z'u$
and $S(P_A)\le S_*$. Deleting identities or shifting values down
cannot raise a continuation. Thus for $t_0=2h/\gamma\le1/2$,
every reached $E_i$ is accepted at every time $t\ge t_0$:
the displayed value is at least $b_i-2h$.

Keep identity $i$ pending and write $\sigma_i$ for the resulting
stopping time, with the usual value $1$ if nothing is taken.
Then $\E_P[\sigma_i]=q_i$ and $\sigma_i\ge\tau_\pi$. On $E_i$,
if $t_0<U_i<\sigma_i$, the actual rule stops at $U_i$.
Integrating the independent clock therefore gives
\[
 q_i-T\ge \tfrac12 p_i\,\E_P[(\sigma_i-t_0)_+^2]
 \ge \tfrac12 p_i(q_i-t_0)_+^2.
\]
For small $h$ and $G(z)$, this is at least $c_1p_i$ for a fixed
$c_1>0$. The probability of selecting one of the values lowered by $h$ is at
least $\sum_i p_i(q_i-t_0)$. The shift comparison \eqref{eq:shift-comparison} bounds it above by $\cps\Pr_P(\bigcup_i E_i)+G(z)/h$:
each such selection recovers $h$, and the prophet loses at most
$h$ on the union. Consequently
\[
 c_1\sum_i p_i^2+\cps\left(A-\Pr_P\Bigl(\bigcup_i E_i\Bigr)\right)
 \le (\cps-T+t_0)A+G(z)/h .
\]
The parenthesis on the left equals
$\sum_i p_i\Pr_P(\bigcup_{j<i}E_j)$, which by independence is at
least $(A^2-\sum_i p_i^2)/(2(1+A))$. Here we used
$1-e^{-x}\ge x/(1+x)$. Since $A$ is bounded, the left side controls $A^2$ up to a constant.
Solving the quadratic inequality gives
$A\le K(\sqrt h+\sqrt{G(z)}+\sqrt{G(z)/h})$, proving the claim.

Now take $2s<1/2$ with $2sz_+\le h/4$, and take $d\le h/4$.
If the two full rules first disagree at $i$ by time $2s$, then
$V_i\ge z_-/4$ and either $E_i$ occurs or
\[
 \sum_{j\ne i}\E_P[V_j]\1_{\{U_j\le2s\}}\ge h/2 .
\]
Indeed, reducing the coefficient by $d$ and the horizon by at most
$2s$ costs at most $d+2sz_+$ in continuation value. Removing other
variables costs at most the sum of their means, by replacing each
removed value by zero and simulating the original observations.
Conditional on the candidate value and all other clocks, the possible
times of disagreement by $2s$ have total length at most $2d/\gamma$.
The two thresholds differ by at most $2d$, and the lower one decreases
at speed at least $\gamma$ between downward jumps. The displayed
event involving the other clocks has probability at most $4sS_*/h$,
independently of $V_i$. Summing over candidates bounds the probability
of an early disagreement by
\[
 \frac{2d}{\gamma}\left(A+\frac{4sS_*}{h}\frac{4S_*}{z_-}\right).
\]
Choose $h$ sufficiently small, then $s$, and finally $d_0$, using
$G(z)\le\kappa d^2$ in the claim about $A$. This bound is at most
$ad/4$. If $T_-\le2s$ and $T_+>T_-$, such a disagreement occurred.
Since $T_+-T_-\le1$, the result follows with $c_0=a/4$.
\end{proof}

\subsection{Using the number of unseen variables}
A variable that arrives before $s$ reduces the unseen count by one.
To isolate this effect, we compare the rule with its execution in
which that variable stays pending. The difference between the two
counts changes the probability of the more patient branch by order
$1/\sqrt n$. The previous lemma supplies a difference of order $d$
between the mean durations of the two branches.

\begin{lemma}\label{lem:count-reach-gain}
Use the parameters and bounded class of
\Cref{lem:late-duration-response} and take $0<d\le d_0$. Let $Q$ be the product
empirical distribution from $m$ independent samples per distribution.
Let $Z\in[z_-,z_+]$ be any random coefficient such that $(Q,Z)$ is
independent of the online trajectory. Use the optimal thresholds for
$Q$ at coefficient $Z$ up to time $s$, then at $Z+d$ or $Z-d$
using a fresh uniform draw independent of all clocks and values. Clip every threshold above at $1$ and
reject zero. Let $N_s$ be the number of identities still unseen at
time $s$. The probability of the plus branch is
\[
 p(N_s)=\operatorname{clip}_{[1/4,3/4]}
 \left(\frac12+\frac{N_s-n(1-s)}{8M\sqrt n}\right),\qquad M\ge2.
\]
With simulated clocks the count is known at the first arrival after $s$,
including that arrival in the count. The rule can draw its coin before
deciding on this arrival. Write $\tau$ for the stopping time and $q_i$
for the reach probability.
For constants $K_1,K_2$ independent of $n,m,d,M,Z$,
\[
 q_i-\E_P[\tau]\ge
 \frac{s c_0d\,\Pr(G_P(Z)\le\kappa d^2)-K_1/\sqrt m-K_2d/M^2}
 {8M\sqrt n+4(1+s)}
 \qquad (1\le i\le n).
\]
In particular, if $\Pr(G_P(Z)\le\kappa d^2)\ge1/2$, then for a fixed
sufficiently large $M$ and sufficiently large $md^2$ the gain is at
least a constant times $d/\sqrt n$ for every identity.
Without any small-gap or first-moment condition, $q_i\ge\E_P[\tau]$.
\end{lemma}

\begin{proof}
Let $\tau_\pm$ be the two stopping times obtained by forcing the
respective branches after $s$, sharing the online trajectory.
Their difference $\Delta=\tau_+-\tau_-$ is nonnegative.
First compare these rules with the two empirical rules using $Z\pm d$
from the start, with stopping times $\widehat T_\pm$. If
$\widehat T_->s$, all rules agree through $s$, so
$\Delta=\widehat T_+-\widehat T_-$. Let $T_\pm$ be the corresponding
true optimal stopping times on this trajectory as in the preceding lemma.
Then
\[
 \Delta\ge (T_+-T_-)\1_{\{T_->2s\}}
   -|\widehat T_+-T_+|-(1+1/s)|\widehat T_--T_-|.
\]
In fact, if $T_->2s$ but $\widehat T_-\le s$, the last absolute
difference exceeds $s$.

\Cref{upstat:main} applies to $Z\pm d$
on the enlarged interval. Clipping the thresholds can only improve
their scalar payoffs under $P$, since the true optimal continuation
is at most $1/64+2z_+<1$. Outcome stability and Jensen's inequality
give $\E_P[|\widehat T_\pm-T_\pm|]\le K/\sqrt m$.
Conditioning the true rules on $Z$ and using the preceding lemma yields
\[
 \E_P[\Delta]\ge c_0d\,\Pr(G_P(Z)\le\kappa d^2)-K_s/\sqrt m.
\]

Fix $i$. Write $\sigma_\pm$ for the stopping times of the forced
branches with $i$ kept pending, ignoring its actual arrival throughout.
Both are independent of $U_i$. Monotonicity under deletion of unseen
variables gives $\sigma_\pm\ge\tau_\pm$, and
$\sigma_+\ge\sigma_-$. Set $p=p(N_s)$ and
$p'=p(N_s+\1_{\{U_i\le s\}})$, the actual and pending
probabilities of the plus branch. The pending count is independent
of $U_i$. Hence $q_i=\E_P[p'\sigma_++(1-p')\sigma_-]$. Subtracting
the actual duration gives
\[
 D_i:=q_i-\E_P[\tau]
 =\E_P\!\left[p'(\sigma_+-\tau_+)+(1-p')(\sigma_--\tau_-)
                  +(p'-p)\Delta\right].
\]
All three terms are nonnegative for any product distribution.
In particular, $\E_P[\sigma_\pm-\tau_\pm]\le4D_i$. Independence of
the pending runs from $U_i$ now implies
\[
 \begin{aligned}
 \E_P[\1_{\{U_i\le s\}}\Delta]
 &\ge s\E_P[\sigma_+-\sigma_-]-4D_i\\
 &\ge s\E_P[\Delta]-4(1+s)D_i .
 \end{aligned}
\]

On $|N_s-n(1-s)|\le M\sqrt n$, an arrival of $i$ by $s$ increases
the pending branch probability by $1/(8M\sqrt n)$. The complement
has probability at most $1/M^2$ by the binomial variance bound.
Given $(Q,Z)$ and the history through $s$, the two branches have
either already stopped together or face independent uniform clocks
on the remaining interval. \Cref{lem:duration-lipschitz}, which allows empirical thresholds evaluated under $P$,
therefore bounds the conditional mean of $\Delta$ by
$(1-s)\log((Z+d)/(Z-d))\le K_2d$.
Thus the exceptional counts cost at most $K_2d/M^2$ in expected
duration difference. Keeping the last term in the formula for $D_i$
gives
\[
 8M\sqrt n\,D_i\ge s\E_P[\Delta]-4(1+s)D_i-K_2d/M^2.
\]
Substitution proves the stated bound.
\end{proof}

\subsection{Slack in the empirical target}
For a nearly tight instance, \Cref{lem:count-reach-gain} lets us lower the target duration while preserving reach. Elsewhere the target itself exceeds $\cps$. We need to know how much of this excess survives estimation.

In this section $Q$ denotes the raw empirical product from the first block.
For the weights $\Lambda$ corresponding to $I$, recall \eqref{eq:calibration-ratio} and put
\[
 \Gamma_{\Lambda}(R)=\min_{z\in I}\frac{V(R;1,z)}{\E_R[X^*]+z},
 \qquad g=\Gamma_{\Lambda}(P)-\cps,\qquad
 \widehat\rho=\min\{3/4,\Gamma_{\Lambda}(Q)\}.
\]
We first analyze the rule with exact continuation values. \Cref{sec:fixed-implementation} accounts for their numerical approximation. Let $z^*$ be a deterministic minimizer for $P$. Since $\Gamma_{\Lambda}(P)$ is a minimum,
\begin{equation}\label{eq:gap-comparison}
 G_P(z^*)\le K g,\qquad G_P(z)\ge g(\E_P[X^*]+z)\quad(z\in I).
\end{equation}

\begin{lemma}\label{lem:target}
There are constants $c_1,K>0$ such that, uniformly on the bounded class for sufficiently large $m$,
\[
 \E[\widehat\rho]-\cps\ge c_1g-K/m.
\]
Also $\widehat\rho\ge\cps$, and there is a signed error $W$ such that
\[
 \widehat\rho\le\Gamma_{\Lambda}(P)+W,\qquad
 \E[W]\le K(1+S(P))^2/m,\qquad \E[W^2]\le K/m .
\]
\end{lemma}

\begin{proof}
Use $W=V(Q;1,z^*)/(\E_Q[X^*]+z^*)-\Gamma_{\Lambda}(P)$. The bounds on $W$ follow from the fixed-coefficient estimates in the proof of \Cref{lem:calibration-target}. Indeed, multiplying $W$ by the empirical denominator gives a value error minus $\Gamma_{\Lambda}(P)$ times a centered maximum error. Their second moments are $O(1/m)$ by \Cref{upstat:main} and product empirical averaging. The denominator is at least $z_-$. Replacing it by its mean in the expectation of this product costs $O(1/m)$ by Cauchy--Schwarz, and the expected value error is at most $KS(P)(1+S(P))/m$. The lower bound $\widehat\rho\ge\cps$ follows from the scalar guarantee and $\cps<3/4$.

For the sharper lower estimate take the smallest minimizer $z_Q$ of the ratio for $Q$. This choice is measurable since the minimum on each closed subinterval equals the infimum over a countable dense subset, by continuity. Let $\pi^*$ be a true optimizer at $z^*$, and put $T^*=\E_P[\tau_{\pi^*}]$. The derivative of the ratio at $z^*$ has the sign of $T^*-\Gamma_{\Lambda}(P)$. Thus $(z-z^*)(T^*-\Gamma_{\Lambda}(P))\ge0$ for $z\in I$, including when the minimum occurs at an endpoint. Evaluating this fixed policy at $z_Q$ under $Q$ yields
\begin{equation}\label{eq:target-support}
 G_Q(z_Q)\ge z_-g+B+(z_Q-z^*)D,
\end{equation}
where
\[
 B=(\E_Q-\E_P)[X_{\tau_{\pi^*}}+z^*\tau_{\pi^*}-\Gamma_{\Lambda}(P)X^*],
 \qquad D=(\E_Q-\E_P)[\tau_{\pi^*}].
\]
Both variables are centered and $\E[D^2]\le1/m$ by product empirical averaging.

Suppose $S(P)\le S_*$. Except on an event of probability $O(1/m)$, we have $S(Q)\le S_*+1$ and $\E_Q[X^*]\ge\mu/2$. Indeed $\operatorname{Var}(S(Q))\le S_*/m$ and $\operatorname{Var}(\E_Q[X^*])\le 1/m$. On this event of high probability, \Cref{updual:modulus} gives
\[
 |z_Q-z^*|^2\le K\bigl(G_Q(z_Q)+G_Q(z^*)\bigr)\le K'G_Q(z^*).
\]
The last comparison uses ratio optimality and the bounds on the denominators. On the exceptional event use the bounded length of $I$. By fixed-coefficient optimism and \eqref{eq:gap-comparison},
$\E[|z_Q-z^*|^2]\le K(g+1/m)$. Hence the last term of \eqref{eq:target-support} costs at most $K\sqrt{(g+1/m)/m}\le z_-g/2+K'/m$ in expectation.

If $S(P)>S_*$, \Cref{upmom:theorem} gives $g\ge c/(1+L(P))$ for a fixed $c>0$. Since $L(P)\le2\log m$, the crude $O(1/\sqrt m)$ bound for the same term is at most $z_-g/2$ for large $m$. Finally,
$\widehat\rho-\cps\ge c'G_Q(z_Q)$ for a fixed $c'>0$, since the denominator is bounded, $\Gamma_{\Lambda}(Q)\le1$ and $3/4-\cps>0$. This proves the result.
\end{proof}

\subsection{Calibration with a change of coefficient}

Let $m=\lceil A n\rceil$ and $d=\alpha/\sqrt n$. We choose the positive constants $A,\alpha,b$ and the mixing probability $p_{\rm mix}\in(0,1)$ in the proof of \Cref{prop:upper-finite}. For each $z\in I$ use the ordinary optimal empirical rule with probability $1-p_{\rm mix}$ and the rule of \Cref{lem:count-reach-gain} with probability $p_{\rm mix}$. Both rules clip thresholds at $1$ and reject zeros. The latter rule uses the same $s,M$ at every coefficient. The mixing probability is distinct from the count-dependent probability of choosing the plus branch.

Divide $I$ into $\lceil mn(z_+-z_-)\rceil$ equal subintervals. The grid includes both endpoints and its mesh is at most $1/(mn)$. On each of $m$ independent validation profiles, share all clocks and coins across the grid. The stopping times increase weakly with $z$ pathwise. This follows from threshold monotonicity, since the early count and hence the sign chosen are common to all policies still active at $s$. All coins are fresh across profiles and in online play. The target is
\[
 y=\widehat\rho-b/n.
\]
On each profile record the first index whose stopping time exceeds an independent uniform draw. Use the extra index $J+1$ if no policy qualifies, where $J$ is the last grid index. Select the policy immediately preceding the $\lceil my\rceil$-th smallest recorded index, using the first policy if the index is already first. For large $n$ the rank lies between $1$ and $m$.

Write $Z$ for the selected coefficient, $T$ for the conditional mean duration over a fresh run at $Z$ and $r$ for its conditional regret at $Z$, given the training data and selection. The following estimates use the order-statistic coupling of \Cref{sec:upper-calibration}. To see why the grid suffices, compare adjacent policies. A first disagreement before $s$ is also a disagreement of the two ordinary policies. After $s$, conditional on the common surviving prefix, a first disagreement is governed by the same shifted coefficient on both sides. For a fixed candidate and fixed other clocks, on each side of $s$ the branch is fixed as the candidate clock varies on that side. Increasing a coefficient $z'$ by $\Delta$ delays this candidate's acceptance boundary by at most $\Delta/z'$ by the time-rescaling argument of \Cref{lem:duration-lipschitz}. Summing over the two intervals and the $n$ candidates gives probability at most $Kn\Delta\le K/m$. Thus adjacent conditional means differ by at most $K/m$.

Given $Q$, let $t_j$ denote the conditional mean duration of grid policy $j$, with artificial endpoints $0,1$ outside the grid. Each recorded index has the distribution of the interval containing a uniform random variable in this partition. Consequently the selected interval contains a coupled order statistic $Y$ of $m$ uniforms at rank $\lceil my\rceil$. Write $e=Y-y$. Then
\[
 |\E[e\mid Q]|\le1/(m+1),\qquad \E[e^2]\le K/m.
\]
At an interior selection $Y-K/m\le T\le Y$. When the chosen rank gives the first index, $T\ge Y$ and $Z=z_-$. At $J+1$ we have $T\le Y$ and $Z=z_+$. In this case the shortfall $Y-T$ is at most $Ke^2$: the last policy's threshold is at least $(z_+-d)(1-t)$ at time $t$, giving $t_{\rm last}\ge1-(1/64)/(z_+-d)\ge7/8$ for large $n$, while $y\le3/4$. In particular,
\begin{equation}\label{eq:duration-lower}
 \E[T]\ge\E[\widehat\rho]-b/n-K/m .
\end{equation}

\begin{lemma}\label{lem:hybrid-regret}
The mixed rule satisfies
\[
 \E[r]\le K(1+S(P))^2/m+Kp_{\rm mix}d^2 .
\]
\end{lemma}
\begin{proof}
For the ordinary rule, apply \Cref{upstat:main}, allowing $Z$ to depend on all the training data. Clipping at $1$ can only improve this rule under $P$, since even at the enlarged coefficients the true continuation is bounded by $1/64+2z_+<1$. By \eqref{eq:bellman-comparison}, the same estimate bounds all Bellman losses through $s$ on the modified branch, since the two rules agree up to that time.

For the remaining losses, condition on the raw online clocks and values revealed through $s$, extending the trajectory past any early stop. Drop the survival indicator before taking this conditional expectation. Sum the nonnegative regrets of the two possible suffix rules. The remaining clocks are independent uniforms on $(s,1)$, and the prefix used for conditioning is independent of the training array. On the rescaled unit interval the relevant coefficients are $(1-s)(Z\pm d)$, still in a fixed compact positive range. \Cref{upstat:main} bounds each rule's expected regret at its own coefficient by $K(1+S(P))^2/m$.
For a fixed rule with regret $r'$ at a coefficient $z'$, its regret at $z''$ in this interval is at most
\[
 r'+K|z''-z'|\sqrt{r'}+K|z''-z'|^2\le 2r'+K'|z''-z'|^2 .
\]
Indeed, the optimal value has bounded curvature, the rule's payoff is affine, and its duration differs from the optimizer's by at most $K\sqrt{r'}$ by \Cref{thm:outcome-stability}. Apply this comparison at $(1-s)Z$ and multiply the additional cost by $p_{\rm mix}$.
\end{proof}

\subsection{Reward and reach after validation}

Write $S=S(P)$. Applying \eqref{eq:calibration-reward-identity} to the selected rule gives
\[
 \E[X_\tau\mid Q,Z]-\cps\E_P[X^*]=G_P(Z)-r-Z(T-\cps).
\]
Except at the first recorded index, $T\le Y\le \cps+g+W-b/n+e$. By
\eqref{eq:gap-comparison}, $G_P(Z)-Zg\ge \mu G_P(Z)$, since
$\E_P[X^*]+Z\le1$. The exception costs at most $z_-$, and the
endpoint estimate in \Cref{con:calibrated-learner} gives
$z_-\le(\mu/2)G_P(z_-)$. Thus
\[
 \E[X_\tau\mid Q,Z]-\cps\E_P[X^*]\ge \tfrac\mu2 G_P(Z)-r-Z(e+W)+z_-b/n.
\]
For $S\le S_*$, the diameter bound and \eqref{eq:gap-comparison} imply
$(Z-z^*)^2\le K G_P(Z)$. Splitting $Z(e+W)$ at $z^*$ and applying
Young's inequality gives
\[
 \E[Z(e+W)]\le \tfrac\mu8\E[G_P(Z)]+K/m .
\]
When $S>S_*$, the first-moment theorem gives $G_P(Z)\ge c/(1+L(P))$.
Use instead $(Z-z^*)^2\le K(1+L(P))G_P(Z)$. The same split, now
including the regret estimate, costs at most
\[
 \tfrac\mu8\E[G_P(Z)]+K(1+L(P))^2/m+Kp_{\rm mix}d^2 .
\]
Since $L(P)\le2\log m$, the middle term is at most
$(\mu/8)\E[G_P(Z)]$ for large $m$. Both cases yield
\begin{equation}\label{eq:fixed-reward}
 \E[X_\tau]-\cps\E_P[X^*]\ge \tfrac\mu4\E[G_P(Z)]+z_- b/n-K/m-Kp_{\rm mix}d^2 .
\end{equation}

We next show that a small minimum gap forces validation to select a
coefficient with small gap often enough. For $S\le S_*$,
\begin{equation}\label{eq:local-choice}
 \E[G_P(Z)]\le K\bigl(g+1/m+p_{\rm mix}d^2+b^2/n^2\bigr).
\end{equation}
To prove this, evaluate the selected policy at $z^*$. Its expected
payoff is affine in the coefficient with slope $T$, so
\[
 G_P(Z)\le G_P(z^*)+r+(Z-z^*)(T-\cps).
\]
If the chosen rank gives the first index or $J+1$,
$(Z-z^*)(T-Y)\le0$ by the endpoint signs. Otherwise $|T-Y|\le K/m$.
Use the diameter bound and Young's inequality to obtain
\[
 (Z-z^*)(T-\cps)\le \tfrac12 G_P(Z)+K(Y-\cps)^2+K/m .
\]
Now $0\le\widehat\rho-\cps\le g+W$ and $Y=\widehat\rho-b/n+e$, so
$\E[(Y-\cps)^2]\le K(g^2+1/m+b^2/n^2)$. \Cref{lem:hybrid-regret}
and \eqref{eq:gap-comparison} prove \eqref{eq:local-choice}.

\begin{proposition}\label{prop:upper-finite}
For absolute constants $A,a>0$ and all sufficiently large $n$, the
bounded learner with $m=\lceil An\rceil$ satisfies
\[
 \E[X_\tau]\ge \cps\E_P[X^*]+a/n,\qquad q_i\ge \cps+a/n\quad(1\le i\le n).
\]
\end{proposition}

\begin{proof}
For any selected coefficient, both branches give reach at least their
mean duration, by \Cref{lem:monotone-reach} and \Cref{lem:count-reach-gain}.
Since the online mixing coin is fresh, \eqref{eq:duration-lower} and
\Cref{lem:target} imply
\begin{equation}\label{eq:far-reach}
 q_i\ge \cps+c_1g-b/n-K/m .
\end{equation}

Fix the constants of the two response lemmas. Choose $M$ large
enough that \Cref{lem:count-reach-gain} gives a gain of at least
$c_2d/\sqrt n$ on the modified branch whenever
$\Pr(G_P(Z)\le\kappa d^2)\ge1/2$ and $md^2$ is sufficiently large.
There is a fixed $\theta>0$ such that if $g\le\theta d^2$, this
probability condition holds for sufficiently small $p_{\rm mix}$, sufficiently
large $A$ and then sufficiently large $n$. Indeed $S\le S_*$ in this
case by the first-moment theorem and $L(P)\le2\log m$. Divide
\eqref{eq:local-choice} by $d^2=\alpha^2/n$. Choose $\theta,p_{\rm mix}$
small enough that $K(\theta+p_{\rm mix})\le\kappa/4$ and take $A,n$ large
enough to bound the other terms by $\kappa/4$. Apply Markov's
inequality. In this case we may therefore add $c_2p_{\rm mix}d/\sqrt n$
to the right side of \eqref{eq:far-reach}.

We now choose the constants. Fix $M$
and $\theta$ as above. Let $K$ dominate the error constants in
\eqref{eq:fixed-reward} and \eqref{eq:far-reach}. Choose $\alpha>0$
small and then $p_{\rm mix}>0$ small enough for the preceding probability
bound and for
\[
 \frac{4Kp_{\rm mix}\alpha^2}{z_-}
 <\frac14\min\{c_1\theta\alpha^2,c_2p_{\rm mix}\alpha\}.
\]
The comparison with the second term requires only small $\alpha$,
and the comparison with the first requires only small $p_{\rm mix}$.
Fix $b$ strictly between the two sides. If $g>\theta d^2$ the
first term in the minimum pays for the target reduction. Otherwise
the second term pays for it. In either case \eqref{eq:fixed-reward}
leaves positive reward slack. Finally take $A$ large to meet the
conditions on $md^2$, to make $K/m$ smaller than half of each
remaining margin, and then take $n$ large. The margin constant can be kept fixed as $A$ increases, with the threshold
on $n$ allowed to depend on $A$.
\end{proof}

\subsection{Polynomial work and unbounded values}\label{sec:fixed-implementation}
\begin{proof}[Proof of \Cref{thm:fixed-upper}]

The preceding proof used the exact empirical value and a continuous
minimization over $I$. We give the implementation details to ensure
that the extra margin survives computation. Work in the sampling and
real-arithmetic model of \Cref{sec:preliminaries}. Use the numerical target of
\Cref{con:calibrated-learner} with the finer grid above, and use the all-zero
fallback when $L(Q)>4\lceil\log_2 m\rceil$. The probability of fallback
is $O(1/m)$ since $mL(Q)$ counts independent positive observations,
$\operatorname{Var}(L(Q))\le L(P)/m$, and $L(P)\le2\log m$. On its complement, with
probability at least $1-m^{-2}$ the target is between
$\widehat\rho$ and $\widehat\rho+K/m$. Indeed, use upward-adjusted
value estimates of accuracy $1/m$, then round a minimizing coefficient
down by at most $1/(mn)$. The numerator cannot increase before
numerical adjustment and the denominator is at least $z_-$. Clip to
$[1/2,3/4]$ before subtracting $b/n$. On fallback use $3/4$ before
subtraction. Thus all target estimates hold with $O(1/m)$ changes in
the mean and second-moment bounds. More explicitly, the lower bound
$\E[\widehat\rho]\ge \cps+c_1g-K/m$ still holds, the upper error $W$
may be increased by $K/m$ plus the bad-event indicator, and any
negative part below $\cps$ has second moment $O(1/m)$.

For each trajectory use the same mixing coin and the same uniform
draw for the branch choice at every coefficient. At each arrival
query the applicable ordered list of coefficients. Apply the running
maximum in grid order, the floor $z'(1-t)$ for the applicable
coefficient $z'$, and the cap $1$. This preserves the order of
stopping times. We spell out a choice of precision that permits
comparison with the exact empirical rules. Put $L_0=4\lceil\log_2 m\rceil$.
Use tolerance $h=z_-/[16mn(1+L_0)]$ and allocate a total failure
probability at most $1/m^2$ per trajectory across all its queries.
By \Cref{thm:scalar-planner}, all queries take polynomial work. On
success the threshold error is at most $h$. For each fixed policy
index, conditional on the first block and the target randomness,
the probability that any action differs from its exact counterpart
is $O(1/m)$. Indeed, for each candidate fix the other clocks and the
auxiliary coins. On each side of $s$ the coefficient is constant as
the candidate clock varies. The continuation falls at speed at least
$z_-/[2(1+L_0)]$ between downward jumps by \eqref{eq:positive-count-slope}.
Thus the probability of being within $h$ of the threshold on either
side is at most $8h(1+L_0)/z_-$. At zero and the cap the decisions
agree by construction. Sum over the $n$ candidates and add the query
failure probability.

Use the order-statistic coupling with the numerical policies, conditioning on the first block and the target-query randomness. On fallback the exact comparison uses the all-zero surrogate. For unconditional regret and reach, replacing it by the raw empirical distribution costs $O(1/m)$ by the fallback probability.
The adjacent means still differ by $O(1/m)$, by comparison with the
two exact indices conditional on the first block. The endpoint
duration bound follows from the floor. In online play use the same
running maximum over the ordered coefficient list as in validation. For the selected numerical
index, use the same index in the exact policy on a fresh online
trajectory. The error just proved is uniform in the chosen index,
so reward, reach and duration each change by $O(1/m)$ in expectation.
Consequently the regret and reach estimates above incur only
$O(1/m)$ extra error. In particular the count lemma applies to the
exact rule at the actual selected coefficient, which is independent
of the fresh online trajectory. Increasing $A$ absorbs these errors.
The grid has $O(mn)$ points, and there are $m$ validation profiles
and one online trajectory. These counts and the work per query are
polynomial in $n,m$. If only arithmetic and comparisons are available,
replace $\sqrt n$ in the rule by $\lceil\sqrt n\rceil$ throughout,
adjusting constants by at most a fixed factor.

Use the pilot in \Cref{upouter:construction} with a further $m$ samples
per distribution. Its cutoff loses at most $1/(m+1)$ of the original
expected maximum on average. With probability at least $1-2/m$ it
gives either the first-positive rule with a constant margin, or a
bounded instance satisfying the assumptions with $\mu=1/256^2$.
Conditional on the good pilot and in the second case, let $H$ be
the cap, $Y_i$ the variables after the cutoff, and
$P$ the distribution of the variables $\min(Y_i,H)/H$. Taking every
reached cap gives expected original reward at least
\[
 \cps H\E_P[X^*]+aH/n+(\cps+a/n)\sum_i\E[(Y_i-H)_+]
 \ge (\cps+a/n)\E[\max_i Y_i].
\]
The last inequality uses $\E_P[X^*]\le1$ and the cap comparison.
Decrease $a$ if necessary to cover the first-positive case.
Averaging the pilot and using nonnegative reward on failure gives a
ratio of at least $\cps+a/n-K/m$. With $A$ sufficiently large this is
at least $\cps+a/(2n)$ and the hard budget is $3\lceil An\rceil$ per
distribution. The sample budget and the work bound follow.
\end{proof}

\FloatBarrier
\part{The lower bound}
\label{part:lower}
A universal reward guarantee forces the learner to wait long enough to reach values its samples may miss. \Cref{sec:lower-start} uses this constraint to compare the loss from a hidden reward--duration weight with the gain from adapting to samples. \Cref{sec:lower-experiments} obtains the two distributions by perturbing a sequence of finite instances whose weighted benchmark becomes tight. At a fixed horizon, \Cref{sec:fixed-lower} compresses these instances and sharpens the comparison with the auxiliary variables.
\section{The sample lower bound}
\label{sec:lower-start}
\label{sec:lower-requirements}
\begin{theorem}[Sample lower bound]
\label{thm:main}
There are constants $a>0$ and $\eps_0>0$ such that, for $0<\eps<\eps_0$, any learner that uses an online policy with stopping time $\tau$ and guarantees
\[
 \E_P[X_\tau]\ge(\cps-\eps)\E_{P}[X^*]
\]
for every finite product distribution $P$ with $0<\E_{P}[X^*]<\infty$ requires a hard budget of at least $a/\eps$ samples per distribution in the worst case. The conclusion holds even for adaptive training requests; the reward expectation includes training and online randomness.
\end{theorem}

\Cref{sec:lower-information} proves a criterion for the lower bound, and \Cref{sec:lower-experiments} supplies the instances and completes the proof. The criterion uses \Cref{lem:jackpot-comparison} to convert a universal reward guarantee into one for a weighted sum of reward and duration. Changing the size of rare appended values changes the evaluation weight while the learner's observations come from the same zero-augmented experiment.

\subsection{The two-distribution experiment}
\label{sec:lower-information}

We use a sequence of base instances, indexed by $j$, whose weighted gaps will tend to zero. For each $j\ge1$, take a finite product distribution $P_j=\bigotimes_i P_{ji}$ with values in $[0,H]$. Give its marginals centered scores $h_{ji}$ with $|h_{ji}|\le1$ and $\sum_i P_{ji}h_{ji}^2\le I$ for a constant $I$ independent of $j$. For $|\theta|\le1/4$ put $P_{j,\theta}=\bigotimes_i(1+\theta h_{ji})P_{ji}$. Choose $w_j\in[\alpha,1-\alpha]$ for a fixed $\alpha>0$. Let $\pi_j$ be the optimal threshold policy at weights $(w_j,1-w_j)$ on $P_j$. A policy $\pi$ has base regret
\[
 r_j(\pi)=V(P_j;w_j,1-w_j)-\E_{P_j}[w_jX_{\tau_\pi}+(1-w_j)\tau_\pi].
\]

Fix $0<\gamma<\alpha$ and take a small $t>0$. Draw a fair sign $\sigma\in\{-1,1\}$. Training and online values come from $P_{j,\sigma t}$, with independent draws conditional on the sign. The learner chooses a policy from the training transcript and runs it on the online arrivals. The evaluator keeps reward coefficient $w_j$ and uses the hidden duration coefficient $c_\sigma=1-w_j-\sigma \gamma\in[\alpha-\gamma,1-\alpha+\gamma]$ in \Cref{fig:hidden-weight-experiment}. The sign is hidden as well.
\begin{figure}[!htbp]
\centering
\begingroup
\definecolor{caseblue}{HTML}{315E76}
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize,
  cell/.style={align=center,inner sep=3pt},
  heading/.style={cell,text=caseblue,font=\normalsize\bfseries}]
  \node[heading] at (1.1,.45) {Hidden sign};
  \node[heading] at (6.0,.45) {Samples and online values};
  \node[heading] at (12.0,.45) {Hidden duration weight};
  \draw[caseblue!70,line width=.65pt] (0,0) -- (15.4,0);

  \node[cell] at (1.1,-.5) {$\sigma=+1$};
  \node[cell] at (6.0,-.5) {$P_{j,t}$};
  \node[cell] at (12.0,-.5) {$c_{+1}=1-w_j-\gamma$};
  \draw[caseblue!25,line width=.45pt] (0,-1.0) -- (15.4,-1.0);
  \node[cell] at (1.1,-1.5) {$\sigma=-1$};
  \node[cell] at (6.0,-1.5) {$P_{j,-t}$};
  \node[cell] at (12.0,-1.5) {$c_{-1}=1-w_j+\gamma$};
  \draw[caseblue!70,line width=.65pt] (0,-2.0) -- (15.4,-2.0);
\end{tikzpicture}
\endgroup
\caption{The same learner faces both hidden cases.}
\label{fig:hidden-weight-experiment}
\end{figure}
\FloatBarrier

\begin{samepage}
For a fixed policy $\pi$, let $A_{j,\pi}(\theta)$ be its excess over the weighted benchmark at the base weights under $P_{j,\theta}$, and let $B_{j,\pi}(\theta)$ be the change in that excess per unit increase in the duration coefficient.
\begin{align*}
 A_{j,\pi}(\theta)
 &=w_j\E_{P_{j,\theta}}[X_{\tau_\pi}]+(1-w_j)\E_{P_{j,\theta}}[\tau_\pi]
   -\cps[w_j\E_{P_{j,\theta}}[X^*]+1-w_j],\\
 B_{j,\pi}(\theta)&=\E_{P_{j,\theta}}[\tau_\pi]-\cps.
\end{align*}
\end{samepage}
The evaluated excess is $A_{j,\pi}(\sigma t)-\sigma \gamma B_{j,\pi}(\sigma t)$. For a fixed policy, the terms with a single $\sigma$ cancel when we average over the two signs. The duration coefficient shift $-\sigma \gamma$ multiplies the first-order change $\sigma t B'_{j,\pi}(0)$, so both cases contribute $-\gamma t B'_{j,\pi}(0)$. A positive duration response at the base optimizer therefore causes a loss of order $t$. The next result bounds how much of that loss the learner can recover from its samples.

\begin{theorem}
\label{thm:bayes}
For these product tilts, suppose $\delta_j=A_{j,\pi_j}(0)\to0$. Assume $B'_{j,\pi_j}(0)\ge b$ uniformly in $j$ for some $b>0$. Then there are constants $a,\eps_0>0$ such that every learner guaranteeing expected reward at least $(\cps-\eps)\E_{P}[X^*]$ for every finite product distribution $P$ with positive finite $\E_{P}[X^*]$ requires a hard budget of at least $a/\eps$ samples per distribution for $0<\eps<\eps_0$, including adaptive training.
\end{theorem}
\begin{proof}
Fix an accuracy $\eps>0$ and a learner with hard budget $k$ per distribution that guarantees competitive ratio $\cps-\eps$ on every finite instance. First consider any procedure using at most $k$ samples per original distribution. It uses the same rule under both signs and independent auxiliary randomness.

Fix $j$ and a small $t>0$. We keep the dependence on the base gap and the policy's regret explicit for use in \Cref{sec:fixed-lower}. Run the two-sign experiment at this $j$. Generate all $k$ samples per original distribution in advance, using the next entry in its row to answer a request. This simulates adaptive requests with their original distributions. The array is independent of the online values and clocks conditional on the sign. For each fixed array, the procedure specifies a randomized policy $\pi$ by averaging over its independent internal randomness.

Write $p_+,p_-$ for the two array densities relative to the base array, and $\E_+,\E_-$ for their expectations. Let $\overline{\E}=(\E_++\E_-)/2$. The squared Hellinger distance, integrating against the base array, satisfies
\[
 d_H^2:=\int(\sqrt{p_+}-\sqrt{p_-})^2
 =2\left[1-\prod_i\bigl(P_{ji}\sqrt{1-t^2h_{ji}^2}\bigr)^k\right]
 \le 2kt^2 I.
\]
The equality uses independence. The bound follows by summing the deficits of the factors from one and using $1-\sqrt{1-y}\le y$. For an array function $f$ with $\overline{\E}[f^2]<\infty$, factoring $p_+-p_-$ and using $(\sqrt{p_+}+\sqrt{p_-})^2\le2(p_++p_-)$ gives
\[
 \left|\frac{\E_+[f]-\E_-[f]}2\right|\le d_H\sqrt{\overline{\E}[f^2]}
\]
by Cauchy--Schwarz.

For each array, the policy still responds to the online observations. The single-profile Taylor expansion from \eqref{eq:fixed-payoff-tilt} gives excess in case $\sigma$
\[
 \delta_j-r_j(\pi)-\sigma \gamma B_{j,\pi}(0)
 +\sigma t A'_{j,\pi}(0)-\gamma tB'_{j,\pi}(0)+O(t^2),
\]
uniformly over policies. The score second-moment bound $I$ gives $|A'_{j,\pi}(0)|\le K$ by Cauchy--Schwarz.

Write $r=r_j(\pi)$ and $\bar r=\overline{\E}[r]$. Run $\pi$ and $\pi_j$ on the same values and clocks under $P_j$. By \Cref{thm:outcome-stability}, the expected absolute difference of their stopping times is at most $K\sqrt r$, which also bounds $|B_{j,\pi}(0)-B_{j,\pi_j}(0)|$. The constant $B_{j,\pi_j}(0)$ cancels on averaging over signs. Combine the remaining signed terms as $\sigma f$, where
\[
 f=t A'_{j,\pi}(0)-\gamma\bigl(B_{j,\pi}(0)-B_{j,\pi_j}(0)\bigr).
\]
Since $\overline{\E}[f^2]\le K(t^2+\bar r)$, the two-distribution inequality and Young's inequality bound their contribution by $\bar r/2+K(t^2+d_H^2)$.

The score identity and Cauchy--Schwarz give $|B'_{j,\pi}(0)-B'_{j,\pi_j}(0)|\le\sqrt{I\E[|\tau_\pi-\tau_{\pi_j}|]}\le Kr^{1/4}$. Since $B'_{j,\pi_j}(0)\ge b$, Jensen's and Young's inequalities bound the mixed term by $-\gamma bt+Kt\bar r^{1/4}\le-\gamma bt+\bar r/4+Kt^{4/3}$. This leaves a quarter of the regret. Using $d_H^2\le2kt^2 I$ gives expected excess at most
\begin{equation}\label{eq:two-sign-regret}
 \delta_j-\bar r/4-\gamma bt+K_1kt^2+O(t^{4/3}),
\end{equation}
uniformly in $j$. This estimate uses only the score, cap, weight and response bounds for a single instance. The constants can be chosen uniformly for $0<\gamma\le1$ whenever both shifted duration coefficients are positive, since $\gamma$ enters the error terms only as a bounded multiplier. For the uniform lower bound choose $\gamma=\alpha/2$ and then $j$ with $\delta_j\le t^2$. Take $K_1>0$ and set $a=\min\{1,\gamma b/(4K_1)\}$. For sufficiently small $t$, the base gap $\delta_j\le t^2$ and the remainder together are at most $\gamma bt/4$. If $k\le a/t$, the statistical term $K_1kt^2$ is also at most $\gamma bt/4$. The expected excess is therefore at most $-\gamma bt/2$.

For an integer $N\ge1$, run the assumed learner in both cases of the experiment with the same $N$ appended deterministic-zero variables, and simulate their requests and arrivals as in \Cref{lem:jackpot-comparison}. If the learner selects an appended zero, wait to time $1$. This defines one procedure on the original indices for both signs. It uses at most $k$ samples per original distribution. Its requests for zeros can be reconstructed from the original requests, observed samples and training randomness. The simulated zero clocks are independent auxiliary randomness, so this is a procedure of the kind just analyzed.

For either sign, apply \Cref{lem:jackpot-comparison} to $P_{j,\sigma t}$ and the original learner with $\beta=c_\sigma/w_j$, using the same appended indices. Its reward guarantee applies to the jackpot instances for all sufficiently small $p>0$. Let $p\downarrow0$ with $j,t,k,N$ fixed and multiply by $w_j$. The simulated procedure satisfies
\[
 \E_{P_{j,\sigma t}}[w_j X_{\tau_\pi}+c_\sigma\tau_\pi]
 \ge (\cps-\eps)[w_j\E_{P_{j,\sigma t}}[X^*]+c_\sigma]
       -Kc_\sigma N^{-1/2}.
\]
The simulated procedure uses zeros for both signs, even though the jackpot values used for the two comparisons differ. Since $X^*\le H$ and $c_\sigma\le1$, there is a fixed $K_2>0$ such that its expected excess at either weight is at least $-K_2(\eps+N^{-1/2})$.

Choose
\[
 t=\frac{8K_2}{\gamma b}\eps,\qquad N=\lceil\eps^{-2}\rceil.
\]
For sufficiently small $\eps$, this $t$ satisfies the preceding small-tilt requirements. The statistical upper bound is uniform in $N$, since the simulated zeros use only independent auxiliary randomness and give no additional samples from $P_{j,\sigma t}$. The guaranteed excess is at least $-2K_2\eps$, whereas the statistical bound is at most $-\gamma bt/2=-4K_2\eps$ whenever $k\le a/t=\frac{a\gamma b}{8K_2}\eps^{-1}$. This contradiction proves the claimed inverse-linear sample lower bound.
\end{proof}
\FloatBarrier
\subsection{Constructing the perturbations}
\label{sec:lower-experiments}
\label{sec:lower-completion}
We construct the finite perturbations required by \Cref{thm:bayes}. Clipping gives a bounded sequence whose scalar gaps tend to zero. \Cref{lem:nonzero} gives perturbations whose duration responses stay positive.

\begin{proposition}\label{prop:critical-input}
There are bounded base distributions, product scores and interior weights satisfying the hypotheses of \Cref{thm:bayes}.
\end{proposition}

\begin{proof}[Proof of \Cref{prop:critical-input,thm:main}]
Choose a sequence of finite instances whose reward ratios tend to $\cps$, scaling each instance to have expected maximum one. Let $v_j$ be its optimal reward, so $v_j\to\cps$. Write $P_j$ for the distribution after capping at $v_j$ and $e_j$ for the total expected excess above the cap. By \Cref{lem:clipping}, $V(P_j;1,e_j)\le v_j$. Waiting gives $e_j\le v_j$, and \Cref{upouter:lift} gives $\E_{P_j}[X^*]+e_j\ge1$. Since the capped maximum is at most $v_j$, both $e_j$ and $\E_{P_j}[X^*]$ are at least $1-v_j$.

Normalize only the weights, setting $w_j=1/(1+e_j)$ and $1-w_j=e_j/(1+e_j)$. The cap is at most one, the expected maxima are bounded away from zero, and the weights stay in a compact interior interval for all sufficiently large $j$. By \Cref{lem:robust} and $\E_{P_j}[X^*]+e_j\ge1$,
\[
 0\le F_{P_j}(w_j)\le\frac{v_j-\cps}{1+e_j}\longrightarrow0.
\]

Discard an initial segment so that the interior weight, positive maximum and small-gap conditions of \Cref{lem:nonzero} hold. Use its scores to define the product tilts. The total score variances are uniformly bounded, and $B'_{j,\pi_j}(0)=\E_{P_j}[\tau_{\pi_j}\sum_i h_{ji}(V_i)]\ge b_0$ by the lemma, where $\pi_j$ is the base threshold optimizer. This completes the finite construction and the lower bound by \Cref{thm:bayes}.
\end{proof}

\begin{samepage}

\begin{proof}[Proof of \Cref{thm:theta-main}]
\Cref{thm:main} gives the lower bound, including adaptive training. Let $K_{\rm out}>0$ be the universal sample constant supplied by \Cref{upouter:theorem}. For accuracy $0<\varepsilon<1$, a budget $k=\lceil K_{\rm out}/\varepsilon\rceil$ samples per distribution gives competitive ratio at least $\cps-\varepsilon$. This budget is at most $(K_{\rm out}+1)/\varepsilon$, and the running time is polynomial in $n,1/\varepsilon$. The constants are uniform over all instance sizes and distributions.
\end{proof}
\end{samepage}
\section{The lower bound at a fixed horizon}
\label{sec:fixed-lower}
The preceding proof chooses a nearly tight instance and then adds
as many rare variables as needed. At horizon $n$, we have room for
only $n$ variables altogether. We use at most half for the nearly tight
instance and the rest for rare values. The first step compresses the
instance by taking maxima within groups. The second relates the
benefit of observing the extra clocks to the regret of the policy.

\subsection{Compressing a nearly tight instance}
\label{sec:fixed-horizon-compression}

As in \Cref{sec:fixed-upper}, write
$G_P(z)=V(P;1,z)-\cps(\E_P[X^*]+z)$ and $v_A(u;z)=v_A^P(u;1,z)$.
For this section fix a new compact interval $[z_-,z_+]\subset (0,\infty)$
for the duration coefficient $z$. The interval here is determined by clipping
nearly worst-case instances and may extend above $1/4$.
An instance with arbitrarily many variables and a small gap
can be replaced by one with at most $m$ variables at an additional cost
of order $1/m$. The key step is to merge variables whose means have a
small sum. Taking their maximum preserves the prophet's reward exactly.

\begin{lemma}\label{lem:fixed-horizon-merge}
Suppose $P$ is supported on $[0,1]^n$ and $S(P)=\sum_i\E_P[V_i]\le S_0$. Replace a nonempty group $D$
of variables by a single variable $Y=\max_{i\in D}V_i$ with a fresh
independent uniform arrival time. Write $Q$ for the resulting product
distribution and $d=\sum_{i\in D}\E_P[V_i]$. Then
\[
 V(Q;1,z)\le V(P;1,z)+K d^2,
\]
where $K$ depends only on $S_0,z_-,z_+$.
\end{lemma}

\begin{proof}
Let $A$ consist of the variables outside $D$. Start with the optimal
rule on $A$ alone and let $\tau_A$ denote its stopping time. At time
$t$, let $v(t)=v_{A_t}(1-t;z)$ be the continuation value on the
remaining outside variables $A_t$. Follow the outside rule and also
accept the first arrival from the group whose value exceeds $v(t)$,
provided the rule is still active. Use this rule both before and after
merging, and write $W_P,W_Q$ for its expected weighted payoffs.

Accepting a group value $x$ at time $t$ earns an expected increment
$x-v(t)$ over continuing with the outside rule. Indeed, conditional on
the history up to that arrival, the future outside variables have their
usual continuation distribution. With one merged arrival, this gives
\[
 W_Q-V(P_A;1,z)
 =\int_0^1\E\!\left[\1_{\{t<\tau_A\}}(Y-v(t))_+\right]\,dt
 \le \sum_{i\in D}
 \E\!\left[\1_{\{U_i<\tau_A\}}(V_i-v(U_i))_+\right].
\]
Here $U_i$ is the original clock of $i$. Before merging, the first
positive increment in arrival order contributes to $W_P-V(P_A;1,z)$.
An increment at $i$ can be lost only if another group variable $j$
has $V_j>z(1-U_j)$, since $v(t)\ge z(1-t)$. This event has probability
at most $\E[V_j]/z$ and is independent of $V_i$. Bounding each lost
increment by $V_i$ and summing over ordered pairs yields
\[
 W_Q\le W_P+d^2/z\le V(P;1,z)+d^2/z .
\]

It remains to bound the regret of this rule after merging. Its decision
at $Y$ is optimal, as are all decisions after rejecting $Y$. While $Y$
is pending, its presence raises any outside continuation value by at
most $\E[Y]\le d$. To see this, simulate $Y$ independently in the
outside problem and wait to the end whenever the simulated policy
selects it. The loss is at most the simulated value of $Y$.

Fix an outside candidate $i$ with value $x>0$. Run the other outside
clocks without stopping and put $b(t)=v_{A_t\setminus\{i\}}(1-t;z)$.
The Bellman loss at $i$ is at most $d$ and requires both that $Y$ is
pending and that $b(t)\in[x-d,x]$. We bound the expected length of
this time interval. It lies in the last $u_0=\min\{1,x/z\}$ units
of time, since $b(t)\ge z(1-t)$. For $x\le 2d$ its length is therefore
at most $2d/z$. For $x>2d$, let $s$ be the sum of the means of the other
outside variables still unseen at time $1-u_0$. While $b(t)$ is in
the interval, the slope bound \eqref{eq:relative-horizon-slope} gives
\[
 -b'(t)\ge \frac{zx}{2(2s+zu_0)}
\]
between arrivals. All jumps are downward. Thus the length is at most
$2d(2s+zu_0)/(zx)$, whose expectation is at most $K d$ because
$\E[s]\le u_0S_0$ and $u_0\le x/z$.

The clock of $Y$ is independent of this interval. At each time in it,
the probability that $Y$ is pending is $1-t\le x/z$. Integrating over
the independent clock of $i$ bounds its expected loss by $Kxd^2$.
At $x=0$ the loss is zero. Summing the Bellman losses gives
$V(Q;1,z)-W_Q\le K S_0d^2$, proving the claim.
\end{proof}

\begin{proposition}\label{prop:fixed-horizon-compression}
Suppose that for some $\mu>0$ there are finite product distributions on
$[0,1]$ with $\E_P[X^*]\ge\mu$ and arbitrarily small $G_P(z)$, allowing
$z$ to vary in $[z_-,z_+]$. For every sufficiently large integer $m$
there are such a coefficient $z$ and an instance $Q$ on at most $m$
variables with
\[
 \E_Q[X^*]\ge\mu/2,\qquad S(Q)\le K,\qquad G_Q(z)\le K/m .
\]
The constants are independent of $m$.
\end{proposition}

\begin{proof}
Choose $P,z$ with $G_P(z)\le 1/m$. Keep only the top segment of
positive value--identity pairs of expected count between $\log m$
and $\log m+1$, or all positive pairs if their expected count is
less than $\log m$. Set all other values to zero. Such a segment
exists by \Cref{lem:top-rank-set}. The expected maximum falls by at most
$1/m$, since the maximum is at most one and the probability that a
positive winning pair is discarded is at most $1/m$. The optimal
weighted payoff cannot increase, since an online rule can apply this
transformation as values arrive.

The resulting instance has $L\le 1+\log m$ and gap at most $2/m$.
At the normalized weight $w=1/(1+z)$ its scalar gap is at most
$2/[m(1+z)]$. For large $m$ this is below the threshold in \Cref{upmom:theorem}, namely $\eta/(1+L)$, uniformly over the coefficient interval.
Consequently its total first moment $S$ is bounded by a constant $S_0$.

Set aside every variable with mean at least $S/m$ as its own group.
Pack the remaining positive means into successive groups, closing a
group as soon as its sum reaches $S/m$. There are at most $m$ groups,
since all but a possible final group have sum at least $S/m$. Every
nonsingleton group has sum at most $2S/m$. Deterministic zeros can be
simulated independently and omitted.

Replace each group by its maximum. The total first moment never
increases, so \Cref{lem:fixed-horizon-merge} applies with the same
constant at each step. The total increase in optimal weighted payoff
is at most $K(2S/m)S$. The prophet's maximum is preserved in every
merge, which gives the claimed bounds.
\end{proof}

\subsection{The value of observing extra clocks}
\label{sec:fixed-clocks}
If the policy ignored the appended zero arrivals, the expected fraction
of those clocks seen before it stopped would equal its expected duration.
For a policy that uses these observations, the uniform concentration
bound in \Cref{lem:jackpot-comparison} costs $O(N^{-1/2})$. We need
an error of order $1/N$. A gain from responding to the clocks requires
changing a decision, and the weighted cost of that decision pays for
all but an $O(1/N)$ term.
\begin{lemma}\label{lem:fixed-horizon-jackpot}
Let $P$ be a finite product distribution of bounded nonnegative values.
In addition to the original arrivals, a policy observes $N\ge1$
independent uniform clocks, independent of the original instance. Each
extra clock reveals its identity when it rings and carries value zero.
The policy may use independent randomness and stops only at an original
arrival, or at time $1$ with reward zero. Write $F_N$ for the empirical
distribution function of the extra clocks and put
\[
 r=V(P;1,z)-\E_P[X_\tau+z\tau],
 \qquad D=\E_P[F_N(\tau)-\tau].
\]
For every $z_0,\rho>0$ there is a constant $K=K(z_0,\rho)$ such that,
for all $z\ge z_0$,
\[
 D\le \rho r+\frac{K(1+S(P))}{N}.
\]
\end{lemma}

\begin{proof}
The optimal threshold policy for $P$ ignores the extra clocks, so its
expected discrepancy is zero. We compare the two policies one decision
at a time. At an original arrival at time $t=1-u$, let $x$ be its value,
$A$ the other unseen original identities, and $m(u)$ the number of extra
clocks still to come. Define
\[
 e(u)=m(u)/N-u,\qquad v=v_A(u;z),\qquad
 T=T_A(u),
\]
where $T_A(u)$ is the expected additional time under the optimal
continuation, divided by $u$. Let $a$ be the policy's acceptance
indicator and $a^*=\1_{\{x\ge v\}}$.

At this arrival, stopping gives discrepancy $-e(u)$. Conditional on the
observed history, the remaining extra clocks are independent uniforms
on $(t,1)$ and independent of the future original arrivals. Hence
rejecting and then following the optimal continuation gives conditional
expected discrepancy
\[
 -e(u)+(m(u)/N-u)T=-e(u)(1-T).
\]
Replace the optimal decisions successively by the policy's decisions
in order of original arrivals, always using the optimal continuation
after the last replacement. Extra clocks require no decision. Summing
the changes in expected discrepancy and in weighted payoff gives
\[
 D=\E_P\sum_{\rm reached}(a^*-a)e(u)T,
 \qquad
 r=\E_P\sum_{\rm reached}|x-v|\,\1_{\{a\ne a^*\}},
\]
where both sums run over reached original arrivals. This comparison
uses only the extra clocks already revealed to the policy.

We bound the positive contributions to $D-\rho r$. For $0\le b\le1$
let $M_b=\sup_{0\le u\le b}|e(u)|$. We use
\[
 \E[M_b^2]\le K b/N .
\]
Indeed, reading the extra clocks in reverse time, $m(u)$ counts the
uniform points before $u$. For $b\le1/2$ the right-continuous version
of $e(u)/(1-u)$ is a martingale, since each point still unseen at $u$
is uniform on $(u,1)$. Doob's inequality bounds $\E[M_b^2]$ by
$4b/[N(1-b)]$. For $b>1/2$, apply the half-interval estimate from
both ends of the unit interval. Taking one-sided limits at clock
times gives the same bounds for the strict count.

First consider $u\le 2x/z$. Fix a candidate's value $x$, all other
original clocks and all extra clocks, and set $b=\min\{1,2x/z\}$.
The candidate's remaining horizon is uniform. At each such horizon the
positive contribution is at most
\[
 M_b T_A(u)\,\1_{\{|x-v_A(u;z)|\le M_b/\rho\}},
\]
even if we drop the reach requirement. As $u$ increases, the unseen set
$A=A(u)$ grows. The continuation value has only upward jumps and,
between jumps, derivative $zT_A(u)$ by horizon rescaling and \Cref{thm:scalar-curvature}. Its continuous increase while
inside the displayed band is at most the width of the band. Integration
over the candidate clock thus gives at most $2M_b^2/(\rho z)$.
Averaging over the extra clocks gives at most $Kx/N$.
Summing over candidates gives $KS(P)/N$.

Now suppose $u>2x/z$. Waiting gives $v\ge zu>2x$, so only an
acceptance can contribute, and there is at most one such acceptance
on the entire path. A positive contribution requires
$-e(u)T>\rho(v-x)\ge\rho zu/2$. With
$q=1-\min\{1/2,\rho z_0/2\}$, it is therefore bounded by
\[
 \sup\{u\in[0,1]:m(u)\le qNu\},
\]
since $-e(u)T\le u$. To bound its expectation, fix $1<d<1/q$
and set $b_j=d^j/N$ for integers $j\ge0$. If the inequality holds at
some $u\in[b_j,db_j]\cap[0,1]$, then $m(b_j)\le qdNb_j$.
For $b_j\le1$ this binomial lower tail has probability at most
$\exp(-cNb_j)$ for some $c>0$ depending only on $q,d$.
The expected supremum is at most
\[
 \frac1N+\sum_{j:\,b_j\le1}db_j\exp(-cNb_j)
 \le \frac1N\left(1+\sum_{j\ge0}d^{j+1}\exp(-cd^j)\right).
\]
Combining the two regions proves the claim.
\end{proof}

\subsection{Choosing the size of the experiment}
\label{sec:fixed-horizon-bayes}

\begin{proposition}\label{prop:fixed-horizon-lower}
There are universal constants $a,K,\varepsilon_0>0$ such that, for all
sufficiently large $n$ and $0<\varepsilon\le\varepsilon_0$,
\[
 0\le C_{\mathrm{PS},n}-\cps\le K/n,
 \qquad k_n(\varepsilon)\ge a\min\{n,1/\varepsilon\}.
\]
The sample bound targets $\cps-\varepsilon$ and allows adaptive requests.
\end{proposition}

\begin{proof}
Use the capped distributions $P_j$ and coefficients $e_j$ of
\Cref{sec:lower-experiments}. They satisfy $G_{P_j}(e_j)\to0$,
with $e_j$ in a fixed compact positive interval and the expected
maximum bounded away from zero.
Apply \Cref{prop:fixed-horizon-compression} with
$m=\lfloor n/2\rfloor$. We obtain a product $P$ on $\ell\le m$
identities, with values in $[0,1]$, and a coefficient $z$ such that
\[
 \E_P[X^*]\ge\mu,\qquad z_-\le z\le z_+,\qquad
 S(P)\le K,\qquad \delta:=G_P(z)\le K/n,
\]
for fixed $\mu,z_->0$ and $z_+<\infty$.
Set $N=n-\ell\ge n/2$.

\paragraph{Rare values and the full-information ratio.}
For any bounded product distribution $R$ on the $\ell$ original identities and any
$c>0$, append $N$ independent variables each equal to $c/(Np)$ with
probability $p$ and zero otherwise. As $p\downarrow0$ with $n$ fixed,
the expected maximum tends to $\E_R[X^*]+c$.
Run the same rule with the appended values and their samples set to
zero. If it accepts an appended zero, wait to time $1$ instead. Write
$\pi$ for the resulting simulated policy and $\tau$ for its stopping
time. The proof of \Cref{lem:jackpot-comparison} bounds the original expected reward, before estimating the empirical CDF, by
\begin{equation}\label{eq:fixed-jackpot-transfer}
 \E_R[X_\tau+cF_N(\tau)]+o(1).
\end{equation}
Indeed, when the appended training samples are zero, collecting a
jackpot requires a flagged clock by the zero run's stopping time.
The expected contribution of such flags is at most $c\E_R[F_N(\tau)]$.
The probability of an appended training flag is at most $Nkp$ for a
hard budget $k$, and the expected sum of online jackpots is $c$
independently of these flags. Thus the error vanishes uniformly in
the rule for fixed $n,k,c$ and a fixed cap on the original values.
For full information, fix the rule at each $p$, including its knowledge
of the distributions, and apply the same comparison with $k=0$.

Take $R=P$ and $c=z$. The quantity in \eqref{eq:fixed-jackpot-transfer}
apart from $o(1)$ is $V(P;1,z)-r+zD$, in the notation of
\Cref{lem:fixed-horizon-jackpot}. Taking $\rho=1/(2z_+)$ there
bounds it above by $V(P;1,z)+K/N$. Passing to the limit in the
full-information ratio yields
\[
 C_{\mathrm{PS},n}\le
 \frac{V(P;1,z)+K/N}{\E_P[X^*]+z}\le \cps+K'/n .
\]
The reverse inequality $C_{\mathrm{PS},n}\ge\cps$ follows by definition.

\paragraph{Two distributions and two hidden weights.}
Let $\pi_*$ be the optimal threshold policy for $P$ at coefficient $z$.
The normalized weight $1/(1+z)$ stays in a compact interior interval
and its normalized gap is $\delta/(1+z)$. For sufficiently large $n$,
\Cref{lem:nonzero} gives centered scores $h_i$ with
$|h_i|\le1$, $\sum_i P_ih_i^2\le I$ and
\[
 \E_P[\tau_{\pi_*}L]\ge b>0,\qquad L=\sum_i h_i(V_i),
\]
for constants $I,b$ independent of $n$. Put
$P^\theta=\bigotimes_i(1+\theta h_i)P_i$ for $|\theta|\le1/4$.
For a fair sign $\sigma\in\{-1,1\}$, use $R=P^{\sigma t}$ and
$c=c_\sigma=z-\sigma\gamma$, where $\gamma=z_-/2$ and $0<t\le1/4$.

Suppose a learner with budget $k$ guarantees ratio $\cps-\varepsilon$
on all instances of length $n$. Generate the entire array of $k$
samples per original identity in advance, answering each request
with the next entry in its row. Simulate the appended samples and
arrivals as zeros. Conditional on the array, this gives a single
randomized policy $\pi$ for both signs, using the $N$ extra clocks.
The extra clocks are revealed only at their arrivals. Any additional
simulated timestamps used by the learner are independent randomization.
In particular, the simulated rule does not depend on $p$.
For each fixed array let
\[
 A_\pi(\theta)=\E_{P^\theta}[X_\tau+z\tau]
        -\cps(\E_{P^\theta}[X^*]+z),\qquad
 B_\pi(\theta)=\E_{P^\theta}[\tau]-\cps,\qquad
 D_\pi(\theta)=\E_{P^\theta}[F_N(\tau)-\tau].
\]
Write $\E_\sigma$ for expectation over the array at sign $\sigma$,
and $\overline{\E}=(\E_++\E_-)/2$. By the learner's guarantee and
\eqref{eq:fixed-jackpot-transfer}, letting $p\downarrow0$ gives
\begin{equation}\label{eq:fixed-weight-excess}
 \E_\sigma\!\left[A_\pi(\sigma t)-\sigma\gamma B_\pi(\sigma t)
                  +c_\sigma D_\pi(\sigma t)\right]\ge-K\varepsilon .
\end{equation}

For the conditional policy put $r=V(P;1,z)-\E_P[X_\tau+z\tau]$
and $\bar r=\overline{\E}[r]$. The likelihood ratio of one online
profile under $P^{\sigma t}$ relative to $P$ has variance
$\prod_i(1+t^2P_i h_i^2)-1\le e^{It^2}-1$. The empirical CDF
estimate in \Cref{lem:fixed-horizon-jackpot} gives
$\E_P[(F_N(\tau)-\tau)^2]\le K/N$. By Cauchy--Schwarz and that
lemma with $\rho=1/[4(z_++\gamma)]$,
\[
 c_\sigma D_\pi(\sigma t)
 \le c_\sigma D_\pi(0)+Kt/\sqrt N
 \le r/4+K(1/N+t^2).
\]

\paragraph{The gain from the training array.}
Apply the two-distribution estimate \eqref{eq:two-sign-regret}
with reward coefficient one and duration coefficient $z$. To use its
normalized form, divide the payoff and both coefficients by $1+z$,
including the shift $\gamma$. In the normalized experiment the two base weights stay uniformly
positive, as does the duration weight after either shift. The calculation
through \eqref{eq:two-sign-regret} requires only these bounds and a
uniform upper bound on the shift. The bounds are uniform since
$z$ ranges over a compact positive interval and $\gamma=z_-/2$.
Multiplying back by $1+z$, the mean of the first two terms of
\eqref{eq:fixed-weight-excess} is at most
\[
 \delta-\bar r/4-\gamma bt+K(kt^2+t^{4/3}).
\]
The term $-\bar r/4$ pays for the discrepancy of the extra clocks.
Since $\delta\le K/n$ and $N\ge n/2$, averaging
\eqref{eq:fixed-weight-excess} gives
\[
 \gamma bt\le K(\varepsilon+1/n+kt^2+t^{4/3}).
\]
Choose $t=A(\varepsilon+1/n)$ with $A\ge4K/(\gamma b)$ fixed.
For sufficiently large $n$ and sufficiently small $\varepsilon$,
$t\le1/4$ and $Kt^{4/3}\le\gamma bt/4$. Consequently
$k\ge\gamma b/(2Kt)$, which gives the asserted bound.
\end{proof}

\begin{proof}[Proof of \Cref{thm:fixed}]
For sufficiently large $n$, \Cref{thm:fixed-upper} gives a ratio of at least $\cps+a'/n$ for a fixed $a'>0$ with $O(n)$ samples per distribution. A full-information policy can generate those samples, giving the lower estimate for $C_{\mathrm{PS},n}$. For $\varepsilon>0$, \Cref{upouter:theorem} also gives the stated target with $O(1/\varepsilon)$ samples. Use the smaller of these two budgets. If the linear budget is smaller, the work is polynomial in $n$. Otherwise $1/\varepsilon=O(n)$, so the same holds by \Cref{upouter:theorem}. \Cref{prop:fixed-horizon-lower} gives the two remaining inequalities for positive $\varepsilon$. At zero, use $k_n(0)\ge k_n(1/n)$ for all sufficiently large $n$.

For the remaining horizons, fix a large enough $n_0$ for these arguments to hold at every $n\ge n_0$. Pad a shorter instance with independent deterministic zeros to length $n_0$. The learner can generate their samples and simulate their clocks in random order together with the real observations. If it takes a simulated zero, it rejects all subsequent observations. The resulting policy has the same expected reward. This gives a constant sample budget and a positive margin above $\cps$ for every $n<n_0$. The upper estimate on $C_{\mathrm{PS},n}-\cps$ follows by increasing its constant.

It remains to exclude zero samples for $n\ge2$. First, $\cps\ge 1-e^{-1}$. To see this, choose a common threshold $x\ge0$ and randomize at ties so that the independent probabilities $p_i$ of meeting the threshold satisfy $\prod_i(1-p_i)=e^{-1}$. Such a choice follows by taking a quantile of the maximum and interpolating the acceptance probability at equality. Take the first qualifying observation. The probability of reaching $i$ is
\[
 \int_0^1\prod_{j\ne i}(1-tp_j)\,dt\ge\int_0^1 e^{-t}\,dt=1-e^{-1}
\]
by concavity of $\log(1-tp_j)$ in $t$. The expected reward is therefore at least
$(1-e^{-1})(x+\sum_i\E[(V_i-x)_+])\ge(1-e^{-1})\E[X^*]$.

Now consider a rule with no samples on two deterministic positive values. For $R>1$ let $a_j$ be its probability of taking the first arrival when that value is $R^j$, averaged over the two possible identities and the clocks. With $R^j,R^{j+1}$ assigned to the two identities in a uniformly random permutation, the probability of selecting the larger value is at most $(a_{j+1}+1-a_j)/2$. Some $0\le j<J$ has $a_{j+1}-a_j\le1/J$. Hence for at least one fixed assignment the expected ratio is at most $1/2+1/(2J)+1/R$. Sending $J,R$ to infinity bounds the worst-case ratio by $1/2$. Padding with zeros transfers this obstruction to every $n\ge2$. Decrease $\varepsilon_0$ so that $\cps-\varepsilon_0>1/2$. Then $k_n(\varepsilon)\ge1$ covers the finitely many short horizons after decreasing $a$. With one variable the rule always accepts it.
\end{proof}

\part*{Discussion and formalization}
\addcontentsline{toc}{part}{Discussion and formalization}
\vspace{-\baselineskip}
\section{Discussion}
\label{sec:discussion}
The optimal competitive ratio at horizon $n$ exceeds the uniform ratio by order $1/n$. A learner with $O(n)$ samples per distribution can spend part of this margin on estimation and still attain the uniform ratio. The distinction between the two benchmarks matters at high accuracy. If the target were $C_{\mathrm{PS},n}-\varepsilon$, the same margin would no longer be available. Determining the sample complexity for this target would clarify how closely a learner can follow the best guarantee at each horizon.

The inverse-linear sample bound rests on how estimation error enters a stopping decision. A threshold error changes the action only near indifference, where the loss from choosing the wrong action is small. Independent uniform arrival times supply a second averaging effect: for a fixed candidate value and fixed other arrival times, the moving threshold is close to that value for only a short time. Locally, a threshold error of size $\delta$ gives loss at most $\delta$ over a time interval of length $O(\delta/\kappa)$, where $\kappa$ is a lower bound on the threshold's rate of decrease. The integrated loss is therefore quadratic in the error. Random time supplies the averaging even when the value distribution has atoms.

With $k$ training samples per distribution, this mechanism explains how estimation errors of scale $k^{-1/2}$ can lead to expected decision regret of order $k^{-1}$. Its force depends on the threshold geometry and the error estimates. In our bounded scalar problem, a positive duration coefficient controls the threshold's motion; localized second-moment bounds along continuation paths and control of the remaining sum of means handle small slopes and large underestimates. The resulting loss for a candidate of value $x$ is $O((1+S)x/k)$, where $S$ is the sum of the individual means, so the total loss is controlled by the sum of the means. \Cref{upstat:main} gives regret $O(S(1+S)/k)$, uniformly over duration coefficients in a fixed positive compact interval, including coefficients selected from training data independently of the online values and clocks. A separate first-moment bound controls $S$ when the scalar gap is sufficiently small relative to the expected number of positive values. Thus a possible route to similar rates elsewhere is to seek a moving decision boundary and local moment bounds that make random time turn estimation error into quadratic loss.

Expected duration provides a second organizing idea: one calibration quantity can connect reward to the probability of reaching future values. Here duration means the stopping time on $[0,1]$, with time $1$ assigned when nothing is selected. Maximizing reward plus a positive multiple of duration produces an ordered family of threshold policies. Increasing that coefficient delays stopping, and expected duration is the derivative of the optimal scalar value with respect to that coefficient. It also lower-bounds every reach probability because the thresholds cannot increase when unseen variables are deleted. On the reward side, subtracting the duration term from the scalar payoff shows how duration above the calibration target reduces the reward guarantee by the coefficient times that excess. These two comparisons make duration the common quantity to calibrate, while the ordering makes calibration possible through validation ranks. \Cref{sec:upper-calibration,sec:bounded-proof} control the errors from estimating the target and choosing the coefficient, including their dependence.

This suggests a reusable approach to learning policies with several guarantees: look for a scalar objective whose optimizers form an ordered family, and a statistic that both accounts for the objective's tradeoff and bounds the other guarantees. Our result establishes this approach for the reward--duration objective and reach comparison above. Whether other selection problems admit such a statistic is an open structural question; both the comparison inequalities and the ordering need to be established in each setting.

There is also room to reduce the computation within our sample bound. A smaller family of threshold policies could reduce validation work, while a more efficient recursive estimator could lower the cost of continuation queries. For other undiscounted stopping problems, the planning method suggests investigating weighted Bellman recursions whose successive approximation differences can be sampled efficiently with low variance and whose recursion contracts.

Another direction is the sharp sample complexity of free-order selection, where the learner chooses the inspection order from its samples before seeing the online values. Cristi and Ziliotto~\cite{CZ2024} show that $O(\varepsilon^{-5})$ samples per distribution suffice to approach the optimal full-information competitive ratio within $\varepsilon$, independently of the number of variables. Determining the optimal dependence on accuracy would explain how control of the order changes the information needed for selection. Our use of random arrival times provides both the averaging behind quadratic loss and the recursion for continuation values. A corresponding approach for free order would need to account for errors in choosing the order as well as in estimating thresholds.
\section{Formalization}
\label{sec:formalization}
The Lean sources are in the \href{https://github.com/GO-EPFL/prophet-secretary-sample-complexity}{GitHub repository}. We use mathlib to formalize \Cref{thm:theta-main}, including its lower bound against adaptive sampling. For the upper bound, we verify the shared-pilot learner: one block sets the cutoff and scale, and two fresh blocks train and validate the policy. Its budget is at most $3m$ samples per distribution on every outcome; its reward guarantee averages over training samples, online inputs and internal randomness.

The development connects the statistical learner to real-arithmetic and finite-bit programs by proving correspondence of their decisions, complete input distributions and expected rewards. For arbitrary real observations, it bounds arithmetic operations, comparisons and fair random bits polynomially in $n,m$ on every outcome, including preparation and all online decisions. For rational observations and accuracy, the bit-operation bound additionally depends polynomially on their encoding length.

For \Cref{thm:fixed}, Lean verifies both sample bounds and the gap between the fixed-horizon and uniform competitive ratios. The implementation uses the number of unseen variables to adjust its thresholds. We verify that its decisions agree with those of the analyzed learner and that its work is polynomial on every outcome in the sampling and real-arithmetic model.
\section*{Declaration of AI use}
\phantomsection
\label{sec:ai-use}
Our early work supplied the ideas, arguments, and partial results for the sample-complexity analysis. We guided successive mathematical discussions with GPT-6 Astra Ultra, which helped us sharpen the bounds to the $\Theta(1/\varepsilon)$ rate. We supplied ideas for turning our minimax existence argument into an explicit learner. GPT-6 Pro developed those ideas into the polynomial-time construction through mathematical discussions with us. The learner uses duration calibration to choose a stopping policy and a weighted Bellman recursion with multilevel Monte Carlo to approximate continuation values. The learner and planner are described in \Cref{sec:upper-calibration,sec:upper-planner}, with the bit analysis in \Cref{app:finite-bit}. GPT-6 and Codex assisted with organizing, drafting, and revising the manuscript. Codex helped develop and check the fixed-horizon arguments in \Cref{sec:fixed-upper,sec:fixed-lower}. It also helped draw several figures and assisted with developing and checking the Lean formalization. We take responsibility for the correctness of this work.
\appendix
\crefalias{section}{appendix}
\crefalias{subsection}{appendix}
\section{Proofs of the structural results}
\label{app:structural-proofs}

These proofs connect reward and reach, compare policies as the duration coefficient changes, and construct a duration response near the competitive benchmark.
\subsection{Reward and reach}
\label{app:reward-reach}

\begin{proof}[Proof of \Cref{lem:jackpot-comparison}]
Fix a cap $H$ for $P$ and write $A=\beta/(Np)$ for the jackpot value. For small enough $p$, $A\ge H$. The prophet obtains $A$ if there is any jackpot and the original maximum otherwise. Since the probability of any jackpot is $1-(1-p)^N$, the expected maximum tends to $\E_P[X^*]+\beta$.

Couple the rule on the jackpot instance and the same rule with appended zeros. Share the samples from $P$, the arrival clocks and the rule's randomness. Give each appended variable a list of $k$ independent jackpot indicators for its training requests, independent of the online indicators. The two training histories agree if all these lists are zero. The probability of a disagreement is at most $Nkp$, even with adaptive requests.

Let $\tau_0$ be the stopping time on the augmented zero instance, and $F_N$ the empirical CDF of its appended clocks. When training agrees and there is no online jackpot, the two rewards agree. A nonjackpot payoff is always at most $H$, so its expected contribution is bounded by the zero-instance expected reward plus $H(Nkp+Np)$.

On training agreement, the runs coincide until the first online jackpot. Collecting any jackpot therefore requires a flagged clock at or before $\tau_0$. Given the zero-instance run and the training flags, the online flags are still independent Bernoulli variables, so the probability of such a clock is at most $NpF_N(\tau_0)$. The expected jackpot contribution on agreement is at most $\beta\E[F_N(\tau_0)]$. On training disagreement the jackpot contribution is at most $A(Nkp)(Np)$, by independence of the training and online flags. Adding the contributions gives an expected reward at most
\[
 \E[X_{\tau_0}]+\beta\E[F_N(\tau_0)]+o(1),
\]
with a uniform error for fixed $H,N,\beta,k$.

Integrating the Dvoretzky--Kiefer--Wolfowitz bound~\cite{Massart1990} for the appended uniform clocks gives
\[
 \E[F_N(\tau_0)]\le\E[\tau_0]+\E\left[\sup_{0\le t\le1}|F_N(t)-t|\right]
 \le\E[\tau_0]+K N^{-1/2}.
\]
The base policy $\pi^0$ simulates the appended zero arrivals causally, using independent clocks, and waits instead of selecting an appended zero. Its reward is unchanged and its duration is at least $\tau_0$ under the coupling. This gives the stated comparison.
\end{proof}

\begin{proof}[Proof of \Cref{lem:robust}]
Waiting proves the case $w=0$, and the definition of $\cps$ gives the bound when $c=0$. For $w,c>0$, apply \Cref{lem:jackpot-comparison} with $\beta=c/w$ to full-information policies. Each such policy is a fixed rule once the distributions are given and uses no samples. The error is uniform even when we choose a different rule for each $p$, so the augmented optimal reward is bounded above by
\[
 V(P;1,c/w)+K(c/w)N^{-1/2}+o(1).
\]
The definition of $\cps$ bounds it below by $\cps$ times the augmented expected maximum. Take $p\downarrow0$ with $N$ fixed, then let $N\to\infty$ and multiply by $w$ to obtain the scalar inequality. For sharpness, take $c=0$ and truncate all values at a common cap. A policy on the truncated instance can collect at least as much on the original instance by applying the truncation to its observations. The truncated expected maximum increases to the original one. Applying this truncation to instances whose ratios approach $\cps$ proves sharpness.
\end{proof}

For the strict numerical bound, take $V_1=1$ and let $V_2=3/2$ with probability $2/7$ and zero otherwise. Use weights $(1,1)$. The one-variable continuation values at horizon $u$ are $v_{\{1\}}(u;1,1)=1+u/2$ and $v_{\{2\}}(u;1,1)=3/7+6u/7$, since both positive values are always accepted. Conditional on the first identity, the remaining horizon has density $2u$ on $[0,1]$. The expected elapsed duration is $1/3$. The value $3/2$ can always be accepted, and the second continuation crosses $1$ at $u=2/3$. Thus
\[
 V(P;1,1)=\frac13+\int_0^1 u\left[\max\{1,3/7+6u/7\}
                  +3/7+\frac57(1+u/2)\right]\,du
 =\frac{296}{189}.
\]
Since $\E_P[X^*]+1=15/7$, \Cref{lem:robust} gives
\begin{equation}\label{eq:strict-competitive}
 \cps\le\frac{296}{405}<\sqrt3-1.
\end{equation}

\begin{proof}[Proof of \Cref{lem:monotone-reach}]
The upper bound needs a reach guarantee from an expected-duration bound. Threshold monotonicity provides this reverse comparison.

Fix a policy with stopping time $\tau$, expected duration $T=\E[\tau]$, and reach probability $q_i$ at variable $i$. Run the policy with $i$ kept pending in the unseen set, and let $\sigma$ be this run's stopping time, with $\sigma=1$ if it selects nothing. Then $\sigma$ is independent of $(U_i,V_i)$; the actual run reaches $i$ exactly when $U_i\le\sigma$ and stops no earlier than $\min(U_i,\sigma)$. Hence
\[
 q_i=\E[\sigma],\qquad
 T\ge\E[\min(U_i,\sigma)]
   =\E[\sigma-\sigma^2/2]\ge q_i/2.
\]
Under threshold monotonicity, $\tau\le\sigma$. After rejecting $i$, the actual run has no larger thresholds than the pending run, and selecting $i$ gives $\tau=U_i$. If every reached cap is accepted, then $\tau=U_i$ on $\{V_i=h,\ U_i\le\sigma\}$. Independence and Jensen's inequality give
\[
 q_i-T\ge \E[(\sigma-U_i)\1_{\{V_i=h,\ U_i\le\sigma\}}]
 =\tfrac12\Pp(V_i=h)\E[\sigma^2]
 \ge\tfrac12\Pp(V_i=h)q_i^2.
\]

Extra unseen options cannot lower optimal continuation values, giving the required threshold monotonicity. Rescaling time gives the remaining-horizon bounds.
\end{proof}
\subsection{Clipping and the reward endpoint}
\label{app:clipping}

\begin{proof}[Proof of \Cref{upouter:lift}]
On a reached value above the cap, the policy takes it and receives its excess. Reaching $i$ is independent of its value, so the expected excess is $q_i\E_P[(V_i-h)_+]$. The prophet's maximum is the capped maximum plus the largest excess, which is at most the sum of the excesses.
\end{proof}

\begin{proof}[Proof of \Cref{lem:clipping}]
The original optimal value is $wh$. Write $\mu_i=\E[(V_i-h)_+]$. For $d\ge0$, set $f(d)=V(P^h;w,d)$. Capping gives $f(0)\le wh$. If $f(c_h)>wh$, continuity gives $0\le d<c_h$ with $f(d)=wh$.

An optimal threshold policy $\pi_h$ for $f(d)$ accepts every reached cap, including ties: after any arrival, its additional continuation value is at most $f(d)=wh$, since both the unseen set and the remaining duration coefficient have decreased. Write $T=\E_{P^h}[\tau_{\pi_h}]$ and $q_i=q_i(P^h,\pi_h)$ for its duration and reach probabilities under the capped distribution. Run it on the original instance after capping observations. By \Cref{upouter:lift}, its expected reward is $\E_{P^h}[X_{\tau_{\pi_h}}]+\sum_iq_i \mu_i$. By \Cref{lem:monotone-reach}, its scalar payoff satisfies
\[
 w\E_{P^h}[X_{\tau_{\pi_h}}]+cT+w\sum_iq_i \mu_i
 \ge w\E_{P^h}[X_{\tau_{\pi_h}}]+c_hT
 =f(d)+(c_h-d)T>wh.
\]
The final inequality uses $T>0$, since the instance has finitely many uniform arrival times. This contradiction proves $V(P^h;w,c_h)\le wh$.
\end{proof}
\begin{proof}[Proof of \Cref{lem:boundary-slack}]
The class is empty if $H<\mu_{\min}$, so assume $H\ge\mu_{\min}>0$. Write $v=V(P;1,0)$ and $F=F_P(1)$. Put $e_0=\mu_{\min}/8$ and suppose $F\le e_0$. Clip the values at $v$ to obtain $P^v$. For the discarded excesses $Y_i=(V_i-v)_+$, put $\mu_i=\E_P[Y_i]$ and $e=\sum_i \mu_i$. By \Cref{lem:clipping}, $V(P^v;1,e)\le v$, so waiting gives $e\le v\le H$. Since $F\le\mu_{\min}/8$ and $\cps\le3/4$, we have $v\le7\E_P[X^*]/8$. Consequently $e\ge\E_P[X^*]-v\ge\E_P[X^*]/8$, so $e\ge e_0$ and $v\le7e$.

The overlap $\Delta=e-\E_P[\max_iY_i]$ measures the excess lost when several variables exceed the cap. Put $M_{-i}=\max_{j\ne i}Y_j$, with an empty maximum equal to zero. Pathwise,
\[
 \sum_i\min(Y_i,M_{-i})\le 2\left(\sum_iY_i-\max_iY_i\right).
\]
Each term except a maximizing term equals $Y_i$, and the maximizing term is at most the sum of the others. Removing $i$ cannot increase the difference between the sum and maximum, so $\E[M_{-i}]\ge e-\mu_i-\Delta$. Independence and $Y_i,M_{-i}\le H$ give $\mu_i\E[M_{-i}]\le H\E[\min(Y_i,M_{-i})]$. Summing yields $\sum_i \mu_i^2\ge e^2-(e+2H)\Delta\ge e^2-3H\Delta$.

Let $T$ be the expected duration of the capped optimizer at $(1,e)$. Its values are bounded by $v$, so \Cref{lem:half-interval-duration} gives $T\ge e/[2(e+2v)]\ge1/32$.

Every continuation at coefficients $(1,e)$ is at most $V(P^v;1,e)\le v$, so the capped optimizer accepts every reached cap, breaking ties in favor of acceptance. Write $q_i$ for its reach probabilities. Since $q_i\ge T$ and $\Pp_P(Y_i>0)\ge \mu_i/H$, \eqref{upbound:strict-reach} gives $q_i-T\ge \mu_iT^2/(2H)$ for every $i$. Applying this rule to the capped observations of the original instance gives expected reward
\[
 V(P^v;1,e)+\sum_i \mu_i(q_i-T)
 \ge \cps(\E_P[X^*]+\Delta)+\frac{T^2}{2H}\sum_i \mu_i^2
\]
by \Cref{upouter:lift} and the scalar guarantee, since $\E_{P^v}[X^*]+e=\E_P[X^*]+\Delta$. The left side is at most $v$. Since $T\ge1/32$, the overlap bound gives
\[
 F\ge\cps\Delta+\frac{\sum_i \mu_i^2}{2^{11}H}
  \ge\frac{e_0^2}{2^{11}H}+\left(\cps-\frac3{2^{11}}\right)\Delta
  \ge\frac{e_0^2}{2^{11}H}.
\]
Here $\Delta\ge0$ and $\cps\ge1/2$. Since $e_0\le H/8$, the bound also holds in the case $F>e_0$. Since $e_0=\mu_{\min}/8$, this proves the stated bound.
\end{proof}
\subsection{Duration and stability}
\label{app:scalar-curvature}
\label{app:outcome-stability}

\begin{proof}[Proof of \Cref{lem:duration-lipschitz}]
Fix $c'>c$ and couple the two policies on the same values and clocks under $P$. Each threshold is nondecreasing in the duration coefficient, so the policy at $c'$ cannot stop before the one at $c$.

For a candidate $i$ of value $x$, fix the other clocks and let $\sigma_i(x;c)$ be its first acceptable time, using $1$ if there is none. The threshold decreases as the remaining horizon and unseen set shrink. Set $\eta=1-c/c'$. Advancing the candidate's clock from $s$ to $s+\eta<1$ can only remove unseen variables and gives $c'(1-s-\eta)\le c(1-s)$. Thus a value acceptable at $s$ under $c$ is acceptable at $s+\eta$ under $c'$, also with the cap. Taking infima and using $\sigma_i(x;c')\le1$ gives
\[
 0\le \sigma_i(x;c')-\sigma_i(x;c)\le \eta.
\]

If the two policies first differ at candidate $i$ arriving at $s$, the policy at $c$ accepts and the one at $c'$ rejects, so $s$ lies between the two acceptance times. Write $\tau_i^{\rm pend}$ for the stopping time under the $c'$ rule with $i$ kept unseen throughout. This run depends only on the other values and clocks. After rejecting $i$, the actual $c'$ rule has no higher thresholds than the pending run, so its extra waiting time after $s$ is at most $(\tau_i^{\rm pend}-s)_+$. Integrate over the independent uniform candidate clock and drop the requirement that this is the first disagreement. The resulting contribution to $T_P(c')-T_P(c)$ is at most the expectation of
\[
 \int_{\sigma_i(x;c)}^{\sigma_i(x;c')}(\tau_i^{\rm pend}-s)_+\,ds
 \le \eta(\tau_i^{\rm pend}-\sigma_i(x;c'))_++\frac{\eta^2}{2}.
\]
Under the $c'$ rule, the candidate is selected exactly when it arrives after its acceptance time and before the pending stopping time, up to null clock endpoints. Thus, averaging the first term on the right over values and other clocks charges it to $\eta$ times the selection probability at $i$. Summing over the $n$ candidates gives
\[
 T_P(c')-T_P(c)\le\eta+\frac{n\eta^2}{2}.
\]
Take $M$ equal steps in $\log c$ between the two coefficients. Each step has $\eta=1-\exp[-\log(c'/c)/M]\le\log(c'/c)/M$. Summing the bounds and letting $M\to\infty$ gives $T_P(c')-T_P(c)\le\log(c'/c)$.
\end{proof}
\begin{proof}[Proof of \Cref{lem:half-interval-duration}]
Fix an optimal policy on horizon $u$. Ignore the first-half arrivals and run its first-half rule on the second half with clocks shifted back by $u/2$, starting with every identity unseen. If this rule selects nothing, wait to time $u$. Swapping the clock halves preserves the joint distribution of clocks and values, so the postponed rule earns $\E[X_\tau\1_{\{\tau\le u/2\}}]$ in expected reward and waits at least until $u/2$. Optimality and Markov's inequality give
\[
 \frac{cu}{2}\le c\E[\tau]+wH\Pp(\tau>u/2)
 \le\left(c+\frac{2wH}{u}\right)\E[\tau].
\]
Rearranging gives the stated bound.
\end{proof}

\begin{proof}[Proof of \Cref{thm:outcome-stability}]
Simulate both policies on the same arrivals. One new policy takes the first acceptance in either simulation. The other takes the second acceptance, or waits to time $1$ if either simulation selects nothing. Both rules are causal. If the simulations accept the same candidate, both rules take it. The two new stopped reward--duration pairs are the original pairs in increasing order of stopping time.

Fix $0<h\le c/2$. Evaluate the later policy at $c+h$ and the earlier one at $c-h$. Their payoffs at $c$ sum in expectation to $2V(P;w,c)-r$. Therefore
\[
 h\E[|\tau_\pi-\tau_{\pi^*}|]\le r+V(P;w,c+h)+V(P;w,c-h)-2V(P;w,c)
 \le r+(2/c)h^2
\]
by \Cref{thm:scalar-curvature}. For $0<r\le c/2$, take $h=\sqrt{cr/2}$ to get $\E[|\tau_\pi-\tau_{\pi^*}|]\le\sqrt{8r/c}$. For larger $r$ this bound follows from $|\tau_\pi-\tau_{\pi^*}|\le1$, and at $r=0$ let $h\downarrow0$.
\end{proof}
\subsection{Duration response near the competitive benchmark}
\label{app:nondegeneracy}

\begin{proof}[Proof of \Cref{lem:nonzero}]
Write $F=F_P(w)$ and $c=1-w$. First compare the expected maximum with the largest individual mean. Put $R=\sqrt3-1$ and choose an identity $j$ of largest mean. The policy that takes $V_j$ if it arrives in the final interval of length $R$ earns $R\E_P[V_j]$ and has expected duration $1-R^2/2=R$. Its scalar payoff gives
\[
 R\bigl(\E_P[X^*]-\E_P[V_j]\bigr)\ge g_0-F,
 \qquad g_0=(R-\cps)\min(\mu,1)>0.
\]

Choose $b\in(0,H)$ and $B>0$ with $b+He^{-B}\le g_0/(4R)$. Apply \Cref{lem:top-rank-set} at level $b$ and mass $B$. Call the pairs $(x,i)$ in the upper segment eligible, and write $E_i$ for the set of eligible values at $i$ and $p_i=P_i(E_i)$. Define
\[
 y_i(x)=\frac{x}{H}\1_{\{x\in E_i\}},\qquad h_i(x)=P_i y_i-y_i(x).
\]
The upper-segment property makes $y_i$ nondecreasing. The scores are centered and bounded by one. Since $0\le y_i\le\1_{E_i}$, their total variance is at most $\sum_i P_i y_i^2\le\sum_i p_i\le B+1$. Take $I=B+1$.

\paragraph{From the expected maximum to selection.}
Let $J$ be the prophet's winning index, with $J=0$ if $X^*=0$, and let $b_i(x)$ be the conditional probability that $J=i$ given $V_i=x$. The prophet selects an eligible value whenever one occurs. By \Cref{lem:top-rank-set}, the expected maximum contributed by the remaining outcomes is at most $b+He^{-B}$. Thus
\[
 \begin{aligned}
 -H\sum_iP_i[b_i h_i]
 &=\E_P[X^*\1_{\{\text{winner eligible}\}}]
   -\sum_i\Pp(J=i)\E_P[V_i\1_{\{V_i\in E_i\}}]\\
 &\ge\E_P[X^*]-\E_P[V_j]-b-He^{-B}.
 \end{aligned}
\]
When $F\le g_0/2$, the last expression is at least $g_0/(4R)$. In particular, $-\cps\sum_iP_i[b_i h_i]\ge\beta_0$, where $\beta_0=\cps g_0/(4RH)$.

For $0<h\le1$, replace each value $x$ at $i$ by $(x-hh_i(x))_+$. Write $Q_h$ for the resulting product. Run its optimal threshold policy $\pi_h$ on the original values by displaying the transformed observations. Let $a_i^h(x)$ be its probability of selecting $i$ given the original value $x$, and set $A_h=-\sum_iP_i[a_i^h h_i]$. Applying \eqref{eq:shift-comparison} with $d_i=hh_i$ gives $-A_h\le F/(wh)+\cps\sum_iP_i[b_i h_i]$, so
\[
 A_h\ge \beta_0-F/(wh).
\]

\paragraph{From selection to duration.}
To run the base optimizer on the shifted instance, apply the same transformation to its acceptance threshold and reject displayed zeros. If the base threshold exceeds $H$, reject all values in that state. For positive displayed values the decisions agree because the map before clipping, $x-hh_i(x)$, is strictly increasing. The first possible difference is an acceptance of an original value displayed as zero. Its reward is at most $h$, and rejecting it delays the stop. When decisions agree, the reward changes by at most $h$. Thus $V(Q_h;w,c)\ge V(P;w,c)-wh$, and the regret of $\pi_h$ on $P$ is at most $2wh$. Put $\ell_0=\sum_i h_i(V_i)$, $D=\E_P[\ell_0\tau_{\pi_*}]$ and $D_h=\E_P[\ell_0\tau_{\pi_h}]$. By \Cref{thm:outcome-stability} and Cauchy--Schwarz,
\[
 D_h\le D+\sqrt{I\E_P[|\tau_{\pi_h}-\tau_{\pi_*}|]}\le D+Kh^{1/4}.
\]

Resample $V_i$ independently, keeping all other values and clocks fixed. Write $\tau,\tau'$ and $\chi_i,\chi_i'$ for the two stopping times and selection indicators under $\pi_h$. Raising the original value can only advance the stop and increase the indicator of selecting $i$. The covariance identity with $\Delta_i=|y_i(V_i)-y_i(V_i')|$ gives
\[
 2D_h=\sum_i\E_P[\Delta_i|\tau-\tau'|],
 \qquad 2A_h=\sum_i\E_P[\Delta_i|\chi_i-\chi_i'|].
\]
On $\chi_i\ne \chi_i'$ the earlier stop is at $U_i$. Both the disagreement and $\Delta_i$ are determined by the history through this arrival and both values at $i$. Conditional on that information, if $U_i\le1-s$ for $s\in(0,1)$, the rejecting run follows its optimal continuation under $Q_h$ with mean delay at least $\kappa_s>0$ by \Cref{lem:half-interval-duration}, uniformly since its cap is at most $H+1$. The last $s$ units contribute at most $2s\sum_i p_i$ to $2A_h$, since $\Delta_i\le1$ and vanishes when both values are ineligible. It follows that
\[
 D\ge \kappa_s\bigl(\beta_0-F/(wh)-s(B+1)\bigr)-Kh^{1/4}.
\]
Choose $s$ so that $s(B+1)\le\beta_0/4$, then $h$ so that $Kh^{1/4}\le\kappa_s\beta_0/4$. Set $d_0=\min\{g_0/2,\alpha h\beta_0/4\}$ and $b_0=\kappa_s\beta_0/4$. If $F\le d_0$, then $F/(wh)\le\beta_0/4$ because $w\ge\alpha$. Each of the three error terms uses at most one quarter of $\kappa_s\beta_0$, leaving $D\ge b_0$.
\end{proof}
\begin{samepage}
\section{Finite-bit implementation}
\label{app:finite-bit}

We implement the planner and calibrated learner with bounded random-bit budgets. The main steps are to round the planner's transition uniforms, preserve arrival ranks when rounding clocks, and treat the outer tie-breaking marks separately. The last step lets the implementation error scale with the expected maximum even when the original values are unbounded.\par
\end{samepage}

\begin{proposition}\label{prop:finite-bit-learner}
For rationally represented observations, the bounded learner and its outer reduction have implementations with polynomial bit complexity in $n,m$ and the input representation length. They use a polynomial number of independent fair random bits on every outcome. The bounded implementation has $O(1/m)$ reward and reach deficits. The outer implementation has an $O(1/m)$ deficit in competitive ratio. The bounded learner uses at most two blocks of $m$ samples per distribution. Including the pilot block, the outer implementation uses at most $3m$ samples per distribution.
\end{proposition}

\begin{proof}[Proof of \Cref{prop:finite-bit-learner} and the bit-complexity claim of \Cref{thm:scalar-planner}]
For $m=1$, the bounded procedure takes the first positive value and makes no planner calls. The analysis below is for $m\ge2$. For the outer reduction at $m=1$, nonnegative reward suffices after increasing the constant in the deficit bound.

\subsection{Rounding the planner}

In the finite-bit tree, replace each sampler uniform by its downward rounding to $b$ bits. Put $h_b=2^{-b}$ and let $N$ be the initial number of active identities. Write $\bar v^{(b)}$ for the weighted value solving \eqref{alg:weighted-recursion} with the rounded transition distribution. It is defined by induction on the active set, since every non-null transition removes at least one identity. The weighted payoff of waiting differs from $\bar v^{(b)}$ by at most $1/4$. The mean-square proof in \Cref{sec:upper-planner} therefore applies to the rounded sampler and $\bar v^{(b)}$ with the same bound \eqref{alg:mlmc-rate}.

Couple one exact transition and one rounded transition with the same uniforms. Rounding changes membership in $D$ with probability at most $Nh_b$, and rounded keys collide with probability at most $\binom{N}{2}h_b$. Thus the discrete outcomes differ with probability at most $(N+1)^2h_b$. Otherwise both transitions are null or they select the same $i,B$, with remaining-time fractions differing by at most $h_b$.

Compare the fixed-point equations for $\bar v$ and $\bar v^{(b)}$. With $\bar v$ at both child states, the two transition terms differ by at most one on a discrete mismatch. On a match they differ by at most $4h_b$, since $f_Y$ is one-Lipschitz and the true weighted value is $z/\beta_B$-Lipschitz in the child horizon. Replacing $\bar v$ by $\bar v^{(b)}$ at the rounded child costs at most their supremum distance. Thus on states using subsets of the initial identities,
\[
 \|\bar v-\bar v^{(b)}\|_\infty
 \le \tfrac14\left(\|\bar v-\bar v^{(b)}\|_\infty+
                     [4+(N+1)^2]h_b\right).
\]

It follows that choosing the smallest $b\ge1$ with $2^b\ge\beta_A[4+(N+1)^2]/h$ makes the unweighted rounding bias at most $h/3$. This choice uses rational comparisons and $b=O(L(Q)+\log(N+1)+\log(1/h))$. Use the depth $r$ for accuracy $h/2$ in \Cref{sec:upper-planner}. The raw rounded estimate is within $h/2$ of the unweighted rounded value except with probability $1/64$. Together with the rounding bias, this puts the raw estimate within $h$ of the original value with the same confidence. Clipping to $[0,5]$ can only reduce the error against the original value. The median of $O(\log(1/p))$ copies gives the prescribed failure probability. The count of calls and transitions remains at most $13^r$ per copy.

Use reduced fractions after each arithmetic operation. One common denominator bounds their bit lengths at every node. In a triple transition, $f_Y(y)$ is the average of $(x/\beta_B-y_+)_+$ over the positive observations in row $i$. After the positive-part comparisons, the node estimate is affine in its child estimates. A common denominator $d$ for all such affine coefficients is the product of the input denominators, the numbers of positive observations in the active rows, the numerators of the factors $1+4p_i$, and $24\cdot2^{br}$. The factor $24$ covers the averaging weights, and $2^{br}$ covers the at most $r$ grid fractions in a horizon. The level-zero value has denominator dividing $d$, so induction gives a denominator dividing $d^{r+1}$ at the root. The recursion gives $|W_r|\le4+r/4$, so each numerator and denominator in reduced form has polynomial bit length. The products $\beta_A$ and the sampler probabilities have polynomial bit length in $n,\log m$, giving the bit-work bound.

The learner's other numerical tasks have the same property. The empirical expected maximum is computed from the sorted support values and the product of marginal cumulative distribution functions. Its value is a rational sum over those support intervals, with polynomially many terms and polynomial bit length. The coefficient grid and the target are rational, and the rank $r_{\rm val}$ is computed by exact comparisons.

\subsection{Clocks and online execution}

Use a power-of-two clock grid of size $Q_{\rm clk}$. Online, sort $n$ independent grid timestamps and assign them successively in exogenous arrival order. The simulated policy sees only the current and earlier timestamps. Couple these grid times to the downward roundings of sorted continuous uniforms, with the same arrival order even at equal timestamps. This gives the reporting convention of \Cref{sec:upper-calibration} with $\delta=Q_{\rm clk}^{-1}$. In the ideal validation protocol, use a fresh independent uniform permutation for each assignment, giving the same trajectory distribution as online.

For finite-bit validation, draw one independent grid timestamp per identity and sort the identities by their timestamps, breaking ties by index. Couple these timestamps to the downward roundings of independent continuous clocks labeled by identity. The continuous clocks have a uniform rank permutation independent of their sorted times, so using that permutation after rounding gives the ideal rounded-clock trajectory. The finite-bit trajectory agrees with it unless two grid timestamps coincide. Across the $m$ validation trajectories this event has probability at most $mn(n-1)/(2Q_{\rm clk})$. Outside the event the learned rule agrees with the ideal rule under the same remaining randomness. Normalized reward and each reach indicator are bounded by one, so this probability bounds the extra expected loss.

For each validation uniform $U$, draw independently from $\{1/Q_{\rm clk},\ldots,1\}$ using fair bits. Couple it to the upward rounding of a continuous $U$. A reported stopping time is on the clock grid, so the comparison $U\le\widehat\tau_j$ is equivalent to $\lceil Q_{\rm clk}U\rceil/Q_{\rm clk}\le\widehat\tau_j$. Thus the rounding of $U$ preserves the recorded indices exactly.

Choose the least power of two at least $\max\{m^3(n+1)^2,m/h\}$, where $h$ is the threshold-query tolerance in \Cref{con:calibrated-learner}. Then $\delta\le h/m$, so the proof of \Cref{upbayes:theorem} applies to the ideal protocol. The validation collision probability is $O(m^{-2})$, and the grid clocks and validation uniforms use polynomially many bits.

\subsection{Outer tie-breaking marks and unbounded values}

For bounded values, a small probability of a different action directly bounds the expected loss. For unbounded values, we use an exceptional event independent of the values so that its expected loss scales with the expected maximum. The independence of the tie-breaking marks supplies this property.

Reserve $N_{\rm out}=n(3m+1)$ independent outer marks, one for each allowed training observation and online candidate, including observations on unused branches. Round the marks downward to a power-of-two grid of size $Q_{\rm out}\ge m^2N_{\rm out}^2$. Let $E$ be the event that two reserved grid marks coincide. Then
\[
 \Pp(E)\le\frac{N_{\rm out}(N_{\rm out}-1)}{2Q_{\rm out}}
       \le\frac1{2m^2}.
\]
On $E^c$, the order of all marks is preserved. The two pilot ranks select the same observations, all later cutoff comparisons agree, and the entire algorithm agrees under the same remaining randomness. The event $E$ depends only on the marks and is independent of all sample and online values. Let $\pi^{\rm round}$ and $\pi^{\rm cont}$ be the policies using rounded and continuous outer marks, respectively, with the same remaining randomness. For original expected maximum $\E[X^*]<\infty$, their selected values satisfy
\[
 \E\bigl[|X_{\tau_{\pi^{\rm round}}}-X_{\tau_{\pi^{\rm cont}}}|\bigr]
 \le\E\bigl[\max_iV_i\,\1_E\bigr]
 =\E[X^*]\Pp(E)\le\frac{\E[X^*]}{2m^2}.
\]
Thus this error remains proportional to the benchmark before any bounded normalization.

For rational observations, the cap is a rational multiple of a pilot observation. Capping and dividing by this scale give rational observations in $[0,1]$ with polynomial representation length. The preceding implementation adds $O(1/m)$ to the bounded deficits and $O(\E[X^*]/m^2)$ for the outer marks. The lifting argument in \Cref{upouter:lift} therefore gives the same competitive-ratio order. The operation and random-bit counts are polynomial, and the rational representation lengths give the stated bit-work bound. This proves \Cref{prop:finite-bit-learner} and the bit-complexity claim of \Cref{thm:scalar-planner}.
\end{proof}

\bibliographystyle{plainlinks}
\bibliography{references}

\begin{thebibliography}{10}

\bibitem{AKW2014}
Pablo~D. Azar, Robert Kleinberg, and S.~Matthew Weinberg.
\newblock Prophet inequalities with limited information.
\newblock In {\em Proceedings of the Twenty-Fifth Annual ACM-SIAM Symposium on Discrete Algorithms}, pages 1358--1377. SIAM, 2014.

\bibitem{BJKK2025}
Christian Beck, Arnulf Jentzen, Konrad Kleinberg, and Thomas Kruse.
\newblock Nonlinear {Monte Carlo} methods with polynomial runtime for {Bellman} equations of discrete time high-dimensional stochastic optimal control problems.
\newblock {\em Applied Mathematics \& Optimization}, 91, 2025.
\newblock Article 26.
\newblock \url{https://link.springer.com/article/10.1007/s00245-024-10213-7}.

\bibitem{BLM2013}
St{\'e}phane Boucheron, G{\'a}bor Lugosi, and Pascal Massart.
\newblock {\em Concentration Inequalities: A Nonasymptotic Theory of Independence}.
\newblock Oxford University Press, 2013.

\bibitem{BC2023}
Archit Bubna and Ashish Chiplunkar.
\newblock Prophet inequality: Order selection beats random order.
\newblock In {\em Proceedings of the 24th ACM Conference on Economics and Computation}, pages 302--336. ACM, 2023.

\bibitem{CHLT2025}
Ziyun Chen, Zhiyi Huang, Dongchen Li, and Zhihao~Gavin Tang.
\newblock Prophet secretary and matching: the significance of the largest item.
\newblock In {\em Proceedings of the 2025 Annual ACM-SIAM Symposium on Discrete Algorithms}, pages 1371--1401. SIAM, 2025.

\bibitem{CCES2022}
Jos{\'e} Correa, Andr{\'e}s Cristi, Boris Epstein, and Jos{\'e} Soto.
\newblock The two-sided game of {Googol}.
\newblock {\em Journal of Machine Learning Research}, 23(113):1--37, 2022.
\newblock \url{https://jmlr.org/papers/v23/21-0630.html}.

\bibitem{CCES2024}
Jos{\'e} Correa, Andr{\'e}s Cristi, Boris Epstein, and Jos{\'e}~A. Soto.
\newblock Sample-driven optimal stopping: From the secretary problem to the {i.i.d.} prophet inequality.
\newblock {\em Mathematics of Operations Research}, 49(1):441--475, 2024.

\bibitem{CDFS2019}
Jos{\'e} Correa, Paul D{\"u}tting, Felix Fischer, and Kevin Schewior.
\newblock Prophet inequalities for {I.I.D.} random variables from an unknown distribution.
\newblock In {\em Proceedings of the 2019 ACM Conference on Economics and Computation}, pages 3--17. ACM, 2019.
\newblock \url{https://www.dii.uchile.cl/~jcorrea/papers/Conferences/CDFS2019.pdf}.

\bibitem{CDFSZ2021}
Jos{\'e} Correa, Paul D{\"u}tting, Felix Fischer, Kevin Schewior, and Bruno Ziliotto.
\newblock Unknown {I.I.D.} prophets: Better bounds, streaming algorithms, and a new impossibility (extended abstract).
\newblock In {\em 12th Innovations in Theoretical Computer Science Conference (ITCS 2021)}, volume 185 of {\em Leibniz International Proceedings in Informatics}, page 86:1. Schloss Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik, 2021.
\newblock \url{https://arxiv.org/abs/2007.06110}.

\bibitem{CFHOV2021}
Jos{\'e} Correa, Patricio Foncea, Ruben Hoeksma, Tim Oosterwijk, and Tjark Vredeveld.
\newblock Posted price mechanisms and optimal threshold strategies for random arrivals.
\newblock {\em Mathematics of Operations Research}, 46(4):1452--1478, 2021.

\bibitem{CSZ2021}
Jos{\'e} Correa, Raimundo Saona, and Bruno Ziliotto.
\newblock Prophet secretary through blind strategies.
\newblock {\em Mathematical Programming}, 190(1--2):483--521, 2021.

\bibitem{CZ2024}
Andr{\'e}s Cristi and Bruno Ziliotto.
\newblock Prophet inequalities require only a constant number of samples.
\newblock In {\em Proceedings of the 56th Annual ACM Symposium on Theory of Computing}, pages 491--502. ACM, 2024.

\bibitem{Durrett2019}
Rick Durrett.
\newblock {\em Probability: Theory and Examples}.
\newblock Cambridge University Press, fifth edition, 2019.

\bibitem{EHLM2017}
Hossein Esfandiari, MohammadTaghi Hajiaghayi, Vahid Liaghat, and Morteza Monemizadeh.
\newblock Prophet secretary.
\newblock {\em SIAM Journal on Discrete Mathematics}, 31(3):1685--1701, 2017.

\bibitem{Ezra2026}
Tomer Ezra.
\newblock Prophet inequality from samples: Is the more the merrier?
\newblock In {\em Proceedings of the 2026 Annual ACM-SIAM Symposium on Discrete Algorithms}, pages 2099--2112. SIAM, 2026.

\bibitem{FSZ2026}
Moran Feldman, Ola Svensson, and Rico Zenklusen.
\newblock Nearly tight sample complexity for matroid online contention resolution.
\newblock In {\em Proceedings of the 2026 Annual ACM-SIAM Symposium on Discrete Algorithms}, pages 4692--4711. SIAM, 2026.

\bibitem{FJWX2026}
Yilong Feng, Yaonan Jin, Xiaowei Wu, and Xinyue Xiang.
\newblock Mean-only prophet inequalities, 2026.
\newblock arXiv:2610.24711.
\newblock \url{https://arxiv.org/abs/2610.24711}.

\bibitem{FLTWWZ2024}
Hu~Fu, Pinyan Lu, Zhihao~Gavin Tang, Hongxun Wu, Jinzhao Wu, and Qianfan Zhang.
\newblock Sample-based matroid prophet inequalities.
\newblock In {\em Proceedings of the 25th ACM Conference on Economics and Computation}, page 781. ACM, 2024.
\newblock \url{https://arxiv.org/abs/2406.12799}.

\bibitem{Giles2015}
Michael~B. Giles.
\newblock Multilevel {Monte Carlo} methods.
\newblock {\em Acta Numerica}, 24:259--328, 2015.
\newblock \url{https://www.cambridge.org/core/journals/acta-numerica/article/abs/multilevel-monte-carlo-methods/C5AF9A57ED8FF8FDF08074C1071C5511}.

\bibitem{JKMS2024}
Billy Jin, Thomas Kesselheim, Will Ma, and Sahil Singla.
\newblock Sample complexity of posted pricing for a single item.
\newblock In {\em Advances in Neural Information Processing Systems}, volume~37, pages 82296--82317. Curran Associates, Inc., 2024.

\bibitem{Kertz1986}
Robert~P. Kertz.
\newblock Stop rule and supremum expectations of {i.i.d.} random variables: A complete comparison by conjugate duality.
\newblock {\em Journal of Multivariate Analysis}, 19(1):88--112, 1986.

\bibitem{Massart1990}
Pascal Massart.
\newblock The tight constant in the {Dvoretzky-Kiefer-Wolfowitz} inequality.
\newblock {\em The Annals of Probability}, 18(3):1269--1283, 1990.

\bibitem{RWW2020}
Aviad Rubinstein, Jack~Z. Wang, and S.~Matthew Weinberg.
\newblock Optimal single-choice prophet inequalities from samples.
\newblock In {\em 11th Innovations in Theoretical Computer Science Conference (ITCS 2020)}, volume 151 of {\em Leibniz International Proceedings in Informatics}, pages 60:1--60:10. Schloss Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik, 2020.

\bibitem{SamuelCahn1984}
Ester Samuel-Cahn.
\newblock Comparison of threshold stop rules and maximum for independent nonnegative random variables.
\newblock {\em The Annals of Probability}, 12(4):1213--1216, 1984.

\end{thebibliography}

\end{document}